\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,tabularx,geometry,graphicx}
\graphicspath{{figures/}}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Reader Edition - 2.6.44 - Pareto 80/20 Concentration in Pentomino Codes: Cyclic Rank Gaps and the Exact Lower Envelope over Alphabet Orders},
  pdfauthor={Alexei Lupanov},
  pdfsubject={2.6.44 - Reader Edition - Published predecessor 2.6.43 - DOI 10.5281/zenodo.25396035},
  pdfkeywords={pentomino tilings, Pareto 80/20, cyclic rank gaps, lexicographic ranking, computational certificates}
}
\title{Pareto 80/20 Concentration in Pentomino Codes\\[.35em]\large Cyclic Rank Gaps and the Exact Lower Envelope over Alphabet Orders}
\author{Alexei Lupanov}
\date{2.6.44 \textbar{} Reader Edition\\[.25em]\small\vphantom{Version 2.6.43}}
\usepackage{fancyhdr}
\newcommand{\revisionfooter}{\fancyhf{}\fancyfoot[L]{\scriptsize Pentomino Pareto \textbar{} Alexei Lupanov \textbar{} 2.6.44 \textbar{} Predecessor 2.6.43}\fancyfoot[R]{\scriptsize\thepage}\renewcommand{\headrulewidth}{0pt}}
\fancypagestyle{plain}{\revisionfooter}
\pdftrailerid{}
\begin{document}
\newcommand{\roomfor}[1]{\par\begingroup
\dimen0=#1\baselineskip%
\vskip0pt plus\dimen0\penalty-100\vskip0pt plus-\dimen0
\vskip\dimen0\penalty9999\vskip-\dimen0\vskip0pt\endgroup}
\maketitle

\par\smallskip\noindent\textbf{Published predecessor, version 2.6.43.} \href{https://doi.org/10.5281/zenodo.25396035}{DOI: 10.5281/zenodo.25396035}.\par
\pdfbookmark[0]{Overview and contents}{book-start}
\section*{The result in brief}
For 14,153 distinct codes the longest fifth of cyclic gaps covers at
least \(80.4431740520\%\) of the rank circle across all alphabets.
At the balance point the shares are approximately
\(19.795326\%\) and \(80.204674\%\). The first question fixes the
fraction of gaps. The second asks where that fraction and the
covered length add to one.

\medskip\noindent
The proof uses the ordinary first-visit code on four rectangles.
Changing the visit rule can alter concentration even for the same
tilings. The last chapters separate such controls from the theorem.
\section*{Contents}
\noindent\begin{tabularx}{\linewidth}{@{}lXr@{}}
\hline
\textbf{Range}&\textbf{Topic}&\textbf{Page}\\[2pt]\hline
1--2 & \hyperref[book:1]{Words, ranks and gaps} & \pageref{book:1}\\[3pt]
3--6 & \hyperref[book:3]{The minimum and its proof} & \pageref{book:3}\\[3pt]
7--10 & \hyperref[book:7]{Geometry and balance} & \pageref{book:7}\\[3pt]
11--19 & \hyperref[book:11]{Cells, intervals and projections} & \pageref{book:11}\\[3pt]
20--28 & \hyperref[book:20]{Transferring bounds} & \pageref{book:20}\\[3pt]
29--42 & \hyperref[book:29]{Families of orders and rearrangements} & \pageref{book:29}\\[3pt]
43--55 & \hyperref[book:43]{Geometric tests and thresholds} & \pageref{book:43}\\[3pt]
56--63 & \hyperref[book:56]{Concentration, counts and comparisons} & \pageref{book:56}\\[3pt]
64--69 & \hyperref[book:64]{Outer bounds and reflections} & \pageref{book:64}\\[3pt]
70--75 & \hyperref[book:70]{Trees, boards and reading directions} & \pageref{book:70}\\[3pt]
76--81 & \hyperref[book:76]{Empty runs and their ends} & \pageref{book:76}\\[3pt]
82--83 & \hyperref[book:82]{First visits, last visits and four bars} & \pageref{book:82}\\[3pt]
\hline
\end{tabularx}
\medskip\noindent\small Use the Evidence Companion for certificates and the separate Verification index for available checks.\normalsize
\clearpage

\pdfbookmark[0]{1. Problem and scope}{outline-sec-1}
\section*{1. Problem and scope}\label{book:1}

Take a rectangle tiled with the twelve pentominoes, one of each kind. Read its cells as you would read a page: left to right, row by row. The first time you meet a piece, write its label; every later cell of that piece is skipped. When you reach the bottom, you have a word of twelve different letters. Two tilings can give the same word. Our Pareto 80/20 question is whether the longest fifth of the cyclic gaps between their ranks must cover at least four fifths of the circle.

Figure~\ref{fig:roadmap} gives the four steps from the tilings to the concentration bound.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.99\linewidth]{00-study-roadmap.pdf}
\caption{Four rectangle sizes supply the distinct words. For each alphabet, rank them among all \(12!\) permutations and add the lengths of the largest fifth of the cyclic gaps. The last panel gives the rounded minimum share across all alphabets.}
\label{fig:roadmap}
\end{figure}

Figure~\ref{fig:first-visit} illustrates the scan on an archived tiling.
\begin{figure}[!htbp]
\centering
\includegraphics[width=.97\linewidth]{01-first-visit-tiling.pdf}
\caption{A real \(6\times10\) tiling. Read each row left to right and record each label only at its first visit.}
\label{fig:first-visit}
\end{figure}

Here is a small example of the ranking step. With three labels A \ensuremath{<}\allowbreak{} B \ensuremath{<}\allowbreak{} C, the full list is ABC, ACB, BAC, BCA, CAB, CBA, numbered 0 through 5. Suppose only ABC, ACB and CBA occur. Their ranks are 0, 1 and 5. Join the end of the list back to the beginning so we can measure the last-to-first gap as well. Moving from each occupied rank to the next takes 1, 4 and 1 steps; the final step goes from 5 back to 0. Change the alphabet to A \ensuremath{<}\allowbreak{} C \ensuremath{<}\allowbreak{} B and the same words occupy ranks 0, 1 and 3, with gap lengths 1, 2 and 3. The words have not changed, but the gaps have.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.97\linewidth]{03-three-letter-rank-circle.pdf}
\caption{The same three words under two alphabet orders. The longest gap drops from four to three rank steps.}
\label{fig:three-letter}
\end{figure}
Figure~\ref{fig:three-letter} shows the resulting rank circles.

In the first ordering, a single gap accounts for four of the six steps around the circle. In the second, the longest gap accounts for only three of the six. To measure this kind of concentration in the pentomino data, we add up the lengths of the longest 20\% of the gaps and divide by the length of the whole circle, which is 12! rank steps. The Pareto 80/\allowbreak{}20 question is whether that fifth of the gaps still accounts for about four fifths of the length even under the alphabet order that gives the smallest share. For this corpus and encoding, the exact minimum over all alphabet orders is 80.443\% when rounded to three decimal places.

We use the twelve free pentominoes, labelled 0, 1, \ldots{}, 9, a, b. Pieces may be rotated or reflected. The total area is 60 cells. The X pentomino rules out 1\ensuremath{\times}\allowbreak{}60 and 2\ensuremath{\times}\allowbreak{}30 because it needs three rows and three columns. The four remaining rectangle sizes are 3\ensuremath{\times}\allowbreak{}20, 4\ensuremath{\times}\allowbreak{}15, 5\ensuremath{\times}\allowbreak{}12 and 6\ensuremath{\times}\allowbreak{}10. We fix the indicated height and width rather than adding the quarter-turn as a separate board. Within a board we encode rotated and reflected tilings before removing duplicate words. Across all four boards this gives 14,153 distinct words, each counted once, however many tilings produce it. We use the union because the question is whether a word can occur when the rectangle size is unspecified; results for individual sizes address a different question.

Section 2 defines the ranking and explains how to take exactly a fifth when the number of gaps is not divisible by five. Section 3 states the result; Sections 4 and 5 explain how we reconstruct the codes and verify the minimum. Section 6 gives the separate geometric reconstruction, and Section 7 explains a relaxation. The evidence companion contains the comparisons for other scans and controls.

\pdfbookmark[0]{2. Rank, gap and concentration curve}{outline-sec-2}
\section*{2. Rank, gap and concentration curve}

Let W be the union of words, N=\allowbreak{}\textbar{}W\textbar{}, R=\allowbreak{}12!. For a linear ordering \ensuremath{\pi} on A, the rank r\ensuremath{\pi}(w) starts at zero and is counted among all R permutations, not among W. At position j, cross out the letters already used in positions 1 through j\ensuremath{-}\allowbreak{}1 of w. Let a\textsubscript{j} be the number of remaining letters that come before the jth letter of w in \ensuremath{\pi}. Then r\ensuremath{\pi}(w)=\allowbreak{}\ensuremath{\Sigma}\textsubscript{j} a\textsubscript{j}(12\ensuremath{-}\allowbreak{}j)!, where j ranges from 1 to 12. The string \ensuremath{\pi} lists the letters from least to greatest; it does not give an inverse permutation. For example, in \ensuremath{\pi}\textsubscript{0}=\allowbreak{}746b03a92518, the letter 7 precedes 4, and 8 is last. In contrast, the comparison of extreme letters to select the canonical representative (§5.2) is performed using the fixed labels 0123456789ab.

Let r\textsubscript{1}\ensuremath{<}\allowbreak{}\ensuremath{\cdots}\ensuremath{<}\allowbreak{}r\_N be the occupied ranks, listed in increasing order. The subscripts number the entries in this list; the rank values themselves start at zero. We consider the positive distances r\textsubscript{i+1}\ensuremath{-}\allowbreak{}r\textsubscript{i} and the closing distance R+r\textsubscript{1}\ensuremath{-}\allowbreak{}r\_N. Their sum is equal to R. Cyclic closure eliminates the arbitrary exclusion of one interval near the boundary of a linear list and preserves the full length of the rank space. It also makes the alphabet reversal a reflection of the same cycle. Using the number of unoccupied integer positions between ranks, that is, the distance minus one, would change the numerical standard and is not included in the definition. We denote distances in descending order by g\textsubscript{1}\ensuremath{\geq}\allowbreak{}\ensuremath{\cdots}\ensuremath{\geq}\allowbreak{}g\_N. For q=\allowbreak{}Np, k=\allowbreak{}\ensuremath{\lfloor}q\ensuremath{\rfloor}, we set T\ensuremath{\pi}(q)=\allowbreak{}\ensuremath{\Sigma}\textsubscript{i}\ensuremath{\leq}\allowbreak{}\textsubscript{k} g\textsubscript{i}+(q\ensuremath{-}\allowbreak{}k)g\textsubscript{k+1} and S\ensuremath{\pi}(p)=\allowbreak{}T\ensuremath{\pi}(Np)/\allowbreak{}R. When q=\allowbreak{}N, the full sum is taken.

The function T\ensuremath{\pi} is continuous, increasing, and concave; its slopes on unit intervals are equal to g\textsubscript{k+1}. Equalities between gaps do not require arbitrary choices: any permutation within a group of equal values yields the same sum and the same fractional contribution. In terms of the Lorenz curve for normalized lengths, S\ensuremath{\pi}(p)=\allowbreak{}1\ensuremath{-}\allowbreak{}L\ensuremath{\pi}(1\ensuremath{-}\allowbreak{}p). For circular intervals, this form with summation over the largest was used by Ramshaw; see Section~8 for references.

We define E(p)=\allowbreak{}min\ensuremath{\pi} S\ensuremath{\pi}(p). Reversing the order of the letters takes each rank r to R\ensuremath{-}\allowbreak{}1\ensuremath{-}\allowbreak{}r. This is a reflection of the cycle, so the set of gaps with multiplicities is preserved. To check all orders, one orientation of each of the 66 classes by an unordered pair of the first and last letters is sufficient. Each class contains 2 \ensuremath{\times}\allowbreak{} 10! =\allowbreak{} 7,257,600 orders; a total of 479001600.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.96\linewidth]{12-fractional-quota.pdf}
\caption{Taking a fractional quota means including a fraction of the next largest gap. The toy example is independent of the measured gaps.}
\label{fig:12-fractional-quota}
\end{figure}

\begin{figure}[!htbp]
\centering
\includegraphics[width=.95\linewidth]{20-factorial-rank.pdf}
\caption{A three-letter example of computing a factorial rank from the numbers of unused earlier letters.}
\label{fig:20-factorial-rank}
\end{figure}

\pdfbookmark[0]{3. Main result}{outline-sec-3}
\section*{3. Main result}\label{release:r-main}\label{book:3}

Theorem (computer-assisted result). For the described corpus N=\allowbreak{}14153. The order \ensuremath{\pi}\textsubscript{0}=\allowbreak{}746b03a92518 attains the minimum E(p)=\allowbreak{}min\ensuremath{\pi} S\ensuremath{\pi}(p) on the entire interval 2801\ensuremath{\leq}\allowbreak{}Np\ensuremath{\leq}\allowbreak{}2831. Section 5 shows why checking a finite set of inequalities suffices; Appendix~B.6 of the Evidence Companion states exactly what the verifier checks, and Appendix~C of the Evidence Companion summarizes the results. In particular:

(A) Fixed quota: E(1/\allowbreak{}5)=\allowbreak{}29191219/\allowbreak{}36288000 \ensuremath{\approx}\allowbreak{} 0.804431740520282.

(B) Balance point: the top fraction p\ensuremath{\bigstar} of the gaps covers the complementary fraction 1\ensuremath{-}\allowbreak{}p\ensuremath{\bigstar} of the circle in the minimizing order. In symbols, E(p\ensuremath{\bigstar})=\allowbreak{}1\ensuremath{-}\allowbreak{}p\ensuremath{\bigstar}, p\ensuremath{\bigstar}=\allowbreak{}206159606/\allowbreak{}1041455973 \ensuremath{\approx}\allowbreak{} 0.197953260958445.

1\ensuremath{-}\allowbreak{}p\ensuremath{\bigstar}=\allowbreak{}835~296~367/\allowbreak{}1~041~455~973 \ensuremath{\approx}\allowbreak{} 0.802046739041555.

Thus, even in the minimizing alphabet, the largest 20\% of the gaps account for 80.4431740520\% of the length. If we instead require that the length fraction be equal to the complement of the gap fraction, we get 19.7953260958\% and 80.2046739042\%. These quantities differ by approximately 0.2385001478 percentage points in length fraction. The minimizer at p=\allowbreak{}1/\allowbreak{}5 does not by itself certify the balance point: for each order, its own p\ensuremath{\pi} intersection can be determined, and the lower envelope intersection is found at max\ensuremath{\pi} p\ensuremath{\pi}. In this case, both quantities are justified by the same independently verifiable band 2801\ensuremath{\leq}\allowbreak{}Np\ensuremath{\leq}\allowbreak{}2831, which covers both quotas. Since E is non-decreasing and 1\ensuremath{-}\allowbreak{}p is strictly decreasing, the intersection found is unique on [0,1].

\begin{figure}[!htbp]
\centering
\includegraphics[width=.99\linewidth]{02-cyclic-gap-distribution.pdf}
\caption{Gap-length histogram and cumulative concentration curve for the minimizing alphabet. The histogram uses power-of-two bins; the line marks 39,178 ranks, the gap at the one-fifth cutoff. The gray diagonal in panel B is the reference for equal-length gaps.}
\label{fig:gap-distribution}
\end{figure}

\pdfbookmark[1]{3.1. Lower envelope outside the certified band}{outline-detail-3.1}
\subsection*{3.1. Lower envelope outside the certified band}

On the interval 2801\ensuremath{\leq}\allowbreak{}Np\ensuremath{\leq}\allowbreak{}2831, E(p) is calculated exactly (§5). On the left, the lower bound is given by the chord from (0,0) to the left end of the strip; on the right, by the chord from the right end to (1,1): each individual T\ensuremath{\pi} is concave. The upper bound on the entire [0,1] is the pointwise minimum over a sample of 4096 alphabets and \ensuremath{\pi}\textsubscript{0}. Outside the strip, it is not called the exact value of E(p).

\begin{table}[!htbp]
\centering
\small
\begin{tabular}{rccc}
\hline
Quota \(p\) (\%) & Lower bound on \(E(p)\) (\%) & Upper bound on \(E(p)\) (\%) & Sample median (\%)\\
\hline
0    & 0     & 0     & 0\\
1    & 4.05  & 29.19 & 30.10\\
5    & 20.26 & 50.38 & 51.36\\
10   & 40.52 & 64.32 & 65.43\\
15   & 60.78 & 73.65 & 74.73\\
17.5 & 70.91 & 77.31 & 78.28\\
20   & \(E(1/5)\) & \(E(1/5)\) & 81.29\\
25   & 81.66 & 85.41 & 86.15\\
40   & 85.33 & 94.41 & 94.74\\
50   & 87.77 & 97.43 & 97.60\\
65   & 91.44 & 99.40 & 99.47\\
80   & 95.11 & 99.95 & 99.96\\
100  & 100   & 100   & 100\\
\hline
\end{tabular}
\caption{Bounds and sample medians outside and at the main quota. The exact entry at \(20\%\) is \(E(1/5)=29\,191\,219/36\,288\,000\), or about \(80.443174\%\).}
\label{tab:envelope-quota-bounds}
\end{table}

In Table~\ref{tab:envelope-quota-bounds}, the estimated lower bounds are rounded down and the estimated upper bounds are rounded up. The upper bound is related to the usual Lorenz curve L by the formula S(p)=\allowbreak{}1\ensuremath{-}\allowbreak{}L(1\ensuremath{-}\allowbreak{}p); the Gini coefficient is 2\ensuremath{\int}\textsubscript{0}\textsuperscript{1}(S(p)\ensuremath{-}\allowbreak{}p)dp. Testing the point near 80/\allowbreak{}20 does not reveal a power-law tail.

\par\pagebreak[4]
\pdfbookmark[0]{4. Tiling geometry and independent reconstruction}{outline-sec-4}
\section*{4. Tiling geometry and independent reconstruction}

We checked the word list using a second solver. The first implementation represented each board's words with finite acyclic automata. The second solver built the five-cell pieces from scratch by adding one edge-adjacent cell at a time and identifying shapes related by rotations or reflections. We checked that both implementations assigned the same label to each piece.

In the exact-cover formulation, there is one column for each of the 60 board cells and one for each of the 12 piece types. Each allowed placement gives a row that marks the five cells it covers and the type of the piece. The solver selects an uncovered column with a small number of compatible rows and iterates through all such rows. Each exact cover contains exactly one compatible row in the selected column, so the branches together visit every solution exactly once. The code is calculated after constructing the complete cover using the minimum indices of the shape cells, not in the order in which the solver selects the rows.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.96\linewidth]{16-layouts-to-words.pdf}
\caption{A solver can find multiple tilings that encode to the same word. The union removes one additional repetition across boards.}
\label{fig:16-layouts-to-words}
\end{figure}

Results of an independent solver: 3\ensuremath{\times}\allowbreak{}20 --- 8 layouts and 8 words; 4\ensuremath{\times}\allowbreak{}15 --- 1472 and 1440; 5\ensuremath{\times}\allowbreak{}12 --- 4040 and 3887; 6\ensuremath{\times}\allowbreak{}10 --- 9356 and 8819. The symmetric difference with the archived language is zero for each board. The union yields 14153 words, not 14154: one repetition is eliminated between the languages of the boards. Direct recalculation of all cyclic distances on the reconstructed set reproduced both exact fractions for \ensuremath{\pi}\textsubscript{0}.

The exact-cover search tells us which tilings exist. Our question begins after that search: once the tilings have been turned into words, how much of the rank circle lies in the largest gaps? The code can forget geometric details, so a long gap between ranks need not mean that the tilings are far apart in any geometric sense.

\pdfbookmark[0]{5. Proof of the lower envelope}{outline-sec-5}
\section*{5. Proof of the lower envelope}\label{release:r-proof}

Pick the alphabet \ensuremath{\pi}\textsubscript{0} that will serve as the witness. We need to show that every other alphabet gives at least as much length in its longest gaps, at every quota in the interval from §3. Most orders can be checked using only gaps between occupied prefix blocks and only at the two ends of the interval. Lemmas 1 and 2 explain why. Lemma 3 lists the orders without omissions or overlaps. For the remaining orders we compare the sums directly at the 31 integer quotas. Appendix~B.6 of the Evidence Companion gives the checking procedure, and Appendix~C of the Evidence Companion records the results.

\pdfbookmark[1]{5.1. What the gaps between blocks can certify}{outline-detail-5.1}
\subsection*{5.1. What the gaps between blocks can certify}

Lemma 1. Fix an alphabet \ensuremath{\pi} and a level d. Let u\textsubscript{1},\ldots{},u\textsubscript{m} be all occupied prefixes of length d in rank order. Write a\textsubscript{i} and b\textsubscript{i} for the first and last occupied ranks in block u\textsubscript{i}. These are endpoints in the rank list, not piece labels. For i\ensuremath{<}\allowbreak{}m, set \ensuremath{\delta}\textsubscript{i}=\allowbreak{}a\textsubscript{i+1}\ensuremath{-}\allowbreak{}b\textsubscript{i}, for i=\allowbreak{}m, set \ensuremath{\delta}\textsubscript{m}=\allowbreak{}R+a\textsubscript{1}\ensuremath{-}\allowbreak{}b\textsubscript{m}. If 0\ensuremath{\leq}\allowbreak{}l\textsubscript{i}\ensuremath{\leq}\allowbreak{}\ensuremath{\delta}\textsubscript{i}, then the sum of the k largest l\textsubscript{i}, zero-padded to N elements, does not exceed T\ensuremath{\pi}(k) for every integer 0\ensuremath{\leq}\allowbreak{}k\ensuremath{\leq}\allowbreak{}N.

Proof. The ranks of the block u\textsubscript{i} are continuous among the ranks of all completions of the prefix; in the ordered list of occupied ranks, there is no occupied position between b\textsubscript{i} and a\textsubscript{i+1}, otherwise there would be an intermediate occupied block. The closing transition also connects neighbors in a cycle. The mapping i\ensuremath{\mapsto}\allowbreak{}(b\textsubscript{i},a\textsubscript{i+1}), where the index is taken along the cycle, is injective: the first elements of pairs are distinct since they belong to different blocks. The sum of the k largest lower bounds is at most the sum of the corresponding distinct true gaps, and the last one is at most the sum of the k largest true gaps. If there are fewer than k nonzero bounds, zero-padding preserves the inequality. Lower bounds are extracted according to B.2 separately for each \ensuremath{\pi} and each pair (d,e). This prevents double-counting of a single transition.

\pdfbookmark[1]{5.2. Why two endpoints can suffice, and how we cover all alphabets}{outline-detail-5.2}
\subsection*{5.2. Why two endpoints can suffice, and how we cover all alphabets}

Lemma 2 (chord). Let f be concave on [a,b], C be a chord of g on the same interval, and \ensuremath{\Delta}=\allowbreak{}max(g \ensuremath{-}\allowbreak{} C). If f(a) \ensuremath{\geq}\allowbreak{} g(a) + \ensuremath{\Delta} and f(b) \ensuremath{\geq}\allowbreak{} g(b) + \ensuremath{\Delta}, then f(q) \ensuremath{\geq}\allowbreak{} g(q) for all q \ensuremath{\in}\allowbreak{} [a,b]. Proof. For \ensuremath{\lambda} =\allowbreak{} (q \ensuremath{-}\allowbreak{} a) /\allowbreak{} (b \ensuremath{-}\allowbreak{} a), we have f(q) \ensuremath{\geq}\allowbreak{} (1 \ensuremath{-}\allowbreak{} \ensuremath{\lambda}) f(a) + \ensuremath{\lambda} f(b) \ensuremath{\geq}\allowbreak{} C(q) + \ensuremath{\Delta} \ensuremath{\geq}\allowbreak{} g(q). Here f =\allowbreak{} T\ensuremath{\pi}, g =\allowbreak{} T\ensuremath{\pi}\textsubscript{0}, a =\allowbreak{} 2801, b =\allowbreak{} 2831. For both functions, breaks are possible only at integer nodes. Therefore, the maximum of g \ensuremath{-}\allowbreak{} C is sought at 31 integer nodes. According to Appendix~B.5, it is achieved at q =\allowbreak{} 2815: the value of 30(g \ensuremath{-}\allowbreak{} C) is equal to 74802, from which \ensuremath{\Delta} =\allowbreak{} 12467/\allowbreak{}5 =\allowbreak{} 2493.4. The integer reserve of 2494 is sufficient. If f(j) \ensuremath{\geq}\allowbreak{} g(j) is checked directly on each integer j from a to b, the difference f \ensuremath{-}\allowbreak{} g is affine between adjacent nodes and is also non-negative there.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.96\linewidth]{13-endpoint-chord.pdf}
\caption{The competitor lies above its chord by concavity. Endpoint margins lift that chord above the witness. Curves are schematic; the endpoints are the actual quota indices.}
\label{fig:13-endpoint-chord}
\end{figure}

Lemma 3 (each canonical alphabet belongs to exactly one pattern). In a pair of \ensuremath{\pi} and its reversal, the outermost letters are interchanged and distinct; therefore, exactly one ordering has a first letter less than the last over the labels 0,\ldots{},9,a,b. For such an ordering, the outermost letters uniquely determine one of 66 classes. If the class is not \{7,8\}, we read its letters in positions 1 and 2; this uniquely reconstructs the usual pattern. For \{7,8\}, we read position j of the letter 2, and then the letter in position 2 for j\ensuremath{\neq}2 or in position 1 for j=\allowbreak{}2. The rule is defined for each ordering; the complementary position is always distinct from j. The resulting pattern contains the original ordering, and any ordering consistent with this pattern yields the same pattern by the inverse rule. Therefore, two different patterns cannot have the same completion, and every canonical ordering is accounted for. In each class, there are 10 options for the first choice and 9 for the second. The remaining eight positions can be filled with eight different letters, so the pattern contains exactly 8! orderings. The total number is 66 \ensuremath{\times}\allowbreak{} 90 \ensuremath{\times}\allowbreak{} 8! =\allowbreak{} 12!/\allowbreak{}2. The positions here are numbered starting from zero.

The recovery rule is easiest to see in two orders. Here `2' is a piece label, whereas slot 2 is the third position (slots begin at zero).

Example 1. In 746b03a92518, label `2' is in slot 8. Since slot 8 is not slot 2, the rule reads the second label from slot 2: it is `6'.

Example 2. Swap those two labels to obtain 742b03a96518. Now label `2' is in slot 2, so the rule reads the second label from slot 1: it is `4'.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.98\linewidth]{10-group-recovery.pdf}
\caption{The first and last labels determine which rule applies. The color highlights the two extra choices that finish the group identifier.}
\label{fig:group-recovery}
\end{figure}

This is why different patterns cannot overlap. If two patterns put label `2' in different slots, no order can match both. If the slot is the same, the recovery rule reads the second label from the same fixed slot, where two different labels cannot both occur. Every order with outer labels \{7,8\} determines one such pair of choices.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.98\linewidth]{06-certificate-checks.pdf}
\caption{The Isabelle/HOL companion checks reversal, unique group assignment, and the reconstructed group counts. An external bridge matches all 5,940 identifiers and counters against the Appendix~C log in the Evidence Companion. Numerical inequalities at the knots are checked separately.}
\label{fig:certificate}
\end{figure}

\pdfbookmark[1]{5.3. Putting the two checks together}{outline-detail-5.3}
\subsection*{5.3. Putting the two checks together}

Lemma 3 accounts for every canonical alphabet exactly once. Alphabet reversal then accounts for the other half. For 239,460,480 canonical orderings, interblock bounds are sufficient by Lemmas 1 and 2. For the remaining 40,320 orderings, the answer is given by exact comparisons at 31 nodes and piecewise affinity. Therefore, T\ensuremath{\pi}\ensuremath{\geq}\allowbreak{}T\ensuremath{\pi}\textsubscript{0} on the entire interval for each order \ensuremath{\pi}. The rules for the numerical verification are given in Appendix~B.6 of the Evidence Companion, with the full verification summary in its Appendix~C.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.95\linewidth]{21-two-proof-routes.pdf}
\caption{The chord branch and the exact branch exhaust the canonical orders. The checks concern the certified quota interval.}
\label{fig:21-two-proof-routes}
\end{figure}

Checking fractions. From Appendix~B.5: T\ensuremath{\pi}\textsubscript{0}(2801)=\allowbreak{}384156535; g\textsubscript{2802}=\allowbreak{}T\ensuremath{\pi}\textsubscript{0}(2802)\ensuremath{-}\allowbreak{}T\ensuremath{\pi}\textsubscript{0}(2801)=\allowbreak{}39741. Solving the balance equation on this linear piece gives p=\allowbreak{}(R\ensuremath{-}\allowbreak{}384156535+2801 \ensuremath{\times}\allowbreak{} 39741)/\allowbreak{}(R+N \ensuremath{\times}\allowbreak{} 39741). By direct substitution 2801\ensuremath{<}\allowbreak{}Np\ensuremath{<}\allowbreak{}2802. For q=\allowbreak{}N/\allowbreak{}5=\allowbreak{}2830.6 we take T\ensuremath{\pi}\textsubscript{0}(2830)=\allowbreak{}385300584 and 0.6 of g\textsubscript{2831}=\allowbreak{}39178. Fractional contributions were not rounded to the nearest whole quota.

\pdfbookmark[1]{5.4. Why only two alphabets attain the minimum}{outline-detail-5.4}
\subsection*{5.4. Why only two alphabets attain the minimum}

For every quota 2801\ensuremath{\leq}\allowbreak{}q\ensuremath{\leq}\allowbreak{}2831, exactly two orders attain the minimum: \ensuremath{\pi}\textsubscript{0}=\allowbreak{}746b03a92518 and its reverse, 81529a30b647. To prove uniqueness, we look at the margin T\ensuremath{\pi}(q)\ensuremath{-}\allowbreak{}T\ensuremath{\pi}\textsubscript{0}(q), in rank steps before dividing by R. A positive margin rules out a tie.

The original certificate guarantees at least 3/\allowbreak{}5 of a rank step for every other order. Two checks sharpen the margin for the orders handled by the chord test: the archived endpoint bounds guarantee 5096/\allowbreak{}5 rank steps (B.1, item 4), and the direct comparison gives an exact minimum of 16872 rank steps for that branch (B.1, item 6). These are progressively stronger checks, not three quantities to add together.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.95\linewidth]{22-margin-hierarchy.pdf}
\caption{Successively stronger uniqueness margins for the stated scopes. The second and third checks cover only the chord-certified branch.}
\label{fig:22-margin-hierarchy}
\end{figure}

The certificate rules out a tie by comparing each competing order with the witness. Appendix~B.8 of the Evidence Companion gives the block-gap bounds and the direct check for the final pattern.

\pdfbookmark[0]{6. Geometric reconstruction}{outline-sec-6}
\section*{6. Geometric reconstruction}\label{release:r-geometry}
\pdfbookmark[1]{6.1. Which sequences of six pieces can begin a tiling?}{outline-detail-6.1}
\subsection*{6.1. Which sequences of six pieces can begin a tiling?}

A geometric procedure. For each of the four rectangles, we start with an empty board and, at each of the six steps, place a new piece on the first uncovered cell of the row-by-row traversal. All permissible rotations, reflections, and positions of the new piece are considered, but only for the first six occurrences. This yields all permissible branches of any prefix: in a complete tiling, the tile of the first uncovered cell must be the next one in the first occurrence. A branch is eliminated if the area of at least one side-connected component of the remainder is not a multiple of five: no remaining connected piece can cover cells from two different components.

Lemma on Two Triples. After the first six figures, C has 30 cells. We partition the six remaining types into any disjoint triples A and B. For each triple, we construct a set of 15-cell masks obtained by combining three pairwise disjoint arrangements, one for each type. The remainder is attainable if and only if for some mask M\_B, there exists a mask M\_A=\allowbreak{}C\ensuremath{\setminus}M\_B. Necessity follows from the complete tiling constraint on A and B. For sufficiency, we choose one realization of each complementary mask; together they cover C without overlap and use all six types exactly once. Masks can be stored without multiplicities. The choice of partitioning, including the sizes of arrangement sets, does not affect the answer.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.95\linewidth]{28-two-triples.pdf}
\caption{The complement check accepts only masks realized by disjoint placements in the same remainder.}
\label{fig:28-two-triples}
\end{figure}

Matching complementary masks gives exactly 11,014 reachable six-letter starts. The geometric check is completed before comparing this set with the archived words; both the identities and the cardinality agree. Appendix~F of the Evidence Companion describes the filters.
\par\pagebreak[4]
\pdfbookmark[1]{6.2. A geometry-based reconstruction and the exact fixed-order balance}{outline-detail-6.2}
\subsection*{6.2. A geometry-based reconstruction and the exact fixed-order balance}
\label{sec:geometry-exact-balance}

Every code in the final list has an actual tiling. The geometric proof rules out every code outside that list. We then rank the list for one alphabet and compute the exact balance. Neither the published list nor its size is used as input.

\paragraph{Checking completeness from both directions.}
Start with a geometrically generated candidate set \(U\). Positive witnesses give actual tilings, whose row-wise scans can be checked against their words. This verifies \(14{,}153\) distinct words of \(U\). Separate geometric exclusions rule out the remaining \(26\) of its \(14{,}179\) candidates. Classifying \(U\) does not exclude a realizable word outside \(U\); a separate coverage check is needed.

Each first-visit word falls under exactly one ordered start of three distinct symbols. The verifier generates the \(12\cdot11=132\) two-symbol starts and their ten children, or \(1{,}320\) three-symbol starts, independently of the receipt list. Checking each start on the four boards makes \(5{,}280\) prefix--board pairs. Evidence for an impossible start counts as coverage: it must exclude the corresponding branch, not remove the key from the manifest. A fresh certificate tree or previously accepted geometric evidence gives the allowable outcomes for each branch. References to an enclosing certificate are recorded in the manifest. When extending a first-visit prefix, the next piece must cover the earliest uncovered cell in row-major order. To verify the rest of the board, a tree can branch on any uncovered cell or unused piece. The checker reconstructs every legal choice for that cell or piece. An early leaf is accepted only if all completions are excluded or their words are in the permitted set. The verifier checks that there are no gaps or double counts in the partition, and the geometric records certify that no branch supplies a word outside \(U\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
 block/.style={draw=teal!62!black, fill=teal!6, rounded corners=2pt,
   minimum height=12mm, text width=49mm, align=center, inner sep=3pt},
 arr/.style={->,thick,draw=teal!65!black}]
\node[block] (g) at (0,0) {\textbf{Geometric outcomes}\\132 starts of length 2\\1,320 starts of length 3};
\node[block] (u) at (5.85,0) {\textbf{Candidate list \(U\)}\\14,179 words\\classify each candidate};
\node[block] (c) at (0,-1.84) {\textbf{No outside words}\\5,280 prefix--board pairs\\across all four boards};
\node[block] (w) at (5.85,-1.84) {\textbf{14,153 valid words}\\tiling witnesses\\26 other candidates excluded};
\node[block,text width=62mm,fill=teal!12] (b) at (2.925,-3.76) {\textbf{Rank the complete list}\\one alphabet: \texttt{746b03a92518}};
\draw[arr] (g) -- (c);
\draw[arr] (u) -- (w);
\draw[arr] (c.south) -- (b.north west);
\draw[arr] (w.south) -- (b.north east);
\end{tikzpicture}
\caption{Two checks are needed to identify the complete list: classify the candidates in \(U\) and exclude omissions outside it. The ensuing balance calculation fixes a single alphabet order.}
\label{fig:geometry-completeness}
\end{figure}

\paragraph{Exact balance on one rank circle.}
Let \(N=14{,}153\), \(M=12!=479{,}001{,}600\), and let \(d_1\ge d_2\ge\cdots\ge d_N\) be the cyclic gap lengths in decreasing order. The ranks range from \(758{,}405\) to \(478{,}980{,}668\) for \texttt{746b03a92518}; the wraparound gap is \(779{,}337\). All gaps are positive and their sum is \(M\). At fractional quota \(pN=k+\theta\), the normalized sum of the longest gaps is
\[
 \frac{\sum_{i=1}^{k}d_i+\theta d_{k+1}}{M},\qquad 0\le\theta\le1 .
\]
At balance this sum equals \(1-p\). For \(k=2{,}801\), the first \(k\) gaps sum to \(A=384{,}156{,}535\) and the next gap is \(h=39{,}741\). Solving \(A+(pN-k)h=M(1-p)\) gives
\[
 p_*=\frac{M-A+kh}{M+Nh}=\frac{206159606}{1041455973},
 \qquad p_*N=2{,}801+\frac{658723345}{1041455973}.
\]
The fractional part is strictly between zero and one, so this calculation lies on the segment used in the equation. The interpolated gap sum rises with \(p\) and \(1-p\) falls, giving a unique crossing. The fractions \(p_*\) and \(1-p_*\) correspond to \(19.795326095844\%\) and \(80.204673904156\%\), respectively, as rounded.

\paragraph{Reproducibility and scope.}
The full geometric check and the separate balance calculation both passed from clean directories. Appendix~P of the Evidence Companion lists the separate inputs and replay steps. The exact balance calculated here is for one alphabet. It does not explain why the balance lies close to 80/20.

\pdfbookmark[0]{7. How much of the geometry is needed?}{outline-sec-7}
\section*{7. How much of the geometry is needed?}\label{book:7}
The full geometric witness lists every valid code. A much smaller input suffices for a different question: how small can the concentration be if the unfilled parts of the words can vary freely? Keep the \(8\,850\) occupied five-letter starts, the total count \(N=14\,153\), and the \(18\,056\) certified six-letter exclusions within those parents (distinct from the sharp \(15\,577\)-exclusion threshold in Appendix Q). Allow any distinct \(N\) ranks in the unbanned slots, with at least one rank per parent. The artificial sets in this relaxation need not represent tilings. The input does not specify which six-letter slots are occupied, how many ranks lie in any slot, or any exact endings.

For a fixed alphabet, order the occupied parents around the circle. Write \(L_i\) and \(R_i\) for the earliest and latest ranks permitted in parent \(i\). The seam into parent \(i+1\) lies between
\[
m_i=L_{i+1}-R_i,\qquad U_i=R_{i+1}-L_i,
\]
adding \(12!\) at the closing seam. Selecting the largest \(N/5\) values of \(m_i\), with a fractional last term, gives a lower bound on the selected gap sum. At \texttt{746b03a92518}, this yields \(5T\geq1\,916\,786\,633\).

Here this lower bound is attained. Let \(c\) be the \(2831\)st largest \(m_i\), and mark every seam with \(U_i\geq c\). For each marked seam, put its two extremal ranks \(R_i,L_{i+1}\) into the set. Include one rank for any parent that has not yet received one. This requires \(10\,165\) distinct ranks at the fixed alphabet, which is no more than \(N\); there are enough allowed ranks to fill the set to \(N\). These additions cannot move the already selected extremes. Every marked seam now has length \(m_i\), every other seam is strictly shorter than \(c=38\,161\), and every internal gap is at most \(5\,039\). Thus the selected sum is exactly the lower bound and the relaxed minimum is \(80.032577\%\) (rounded).

At \texttt{0123456789ab}, the same argument gives an exact relaxed minimum of \(80.160884\%\) (rounded). In a separate, fixed-seed sample of 64 alphabet orders, explicit artificial configurations fall below \(80\%\) in 63 of them. This does not contradict the all-alphabet result for actual tiling codes: it shows precisely where the weaker geometric input stops being sufficient. See the Evidence Companion for a summary of the experiments.

\paragraph{Which geometric restrictions matter at this order?}
Start with the $8{,}850$ occupied five-letter blocks and the known count $N=14{,}153$, and allow the ranks to move anywhere inside those blocks. At the minimizing alphabet, the weakest possible concentration of the longest fifth is then $77.658630\%$. If we rule out six-letter starts that fail a series of elementary placement tests, this rises to $77.710037\%$. The tests see order, area, and whether every remaining piece and every free cell has a possible placement. They do not require those placements to fit together.

There is a sharp threshold in this rank model: at least $15{,}577$ individual six-letter exclusions are needed to force $80\%$. A list of exactly that length works, and each of its exclusions can be checked against the four rectangles without generating the full list of tilings. The count assumes the occupied five-letter blocks and $N$; it does not explain why the actual balance lies so close to $80/20$. Appendix Q of the Evidence Companion gives the exact inequalities, the successive tests, and a board on which no remaining piece can cover one particular cell.

\paragraph{If we do not know which five-letter starts occur.}
One can run the geometry tests and keep all $8{,}856$ candidate starts, even though some remain undecided. An empty candidate can only split a guaranteed gap into shorter parts, so keeping it is conservative. At the minimizing order this gives $77.628116\%$ for the longest fifth at the known count. A lower count of $14{,}134$ distinct codes already gives $77.6\%$. Appendix R of the Evidence Companion gives the merging argument and the second alphabet calculation.

With the certified six-letter exclusions and eight targeted edge changes, the same calculation gives at least $80.000260\%$ for the longest fifth in this order, assuming at least $14{,}153$ distinct codes. Six unresolved five-letter candidates can remain in the calculation. Thus neither exact five-letter occupancy nor completeness of the positive witness list is needed for this one-alphabet bound. It does not determine the exact balance point.

\pdfbookmark[0]{8. Evidence and what remains open}{outline-sec-8}
\section*{8. Evidence and what remains open}
The main result is an exact, computer-assisted statement about the specified rectangles and the specified scan. Its alphabet certificate and the geometric reconstruction are separate checks. Appendix B.6 of the companion specifies the alphabet verifier; Appendix~C of the Evidence Companion records its coverage; Appendix P describes the geometric replay and the separate arithmetic verification. The published predecessor is \href{https://doi.org/10.5281/zenodo.25396035}{version 2.6.43 on Zenodo}. These PDFs include the mathematical proofs, including the X-sector comparison in Appendix~BS. The separate 2.6.44 Verification package indexes the claims and includes selected checks. Its coverage table distinguishes executable checks from external inputs. The release materials alone do not suffice to replay the alphabet checks in archives A--D or the local certificate tests in Appendices~R--T, BM and BP. Section~9 of the Companion identifies the external inputs.

These results establish how much of the observed concentration can be certified from restricted geometric information and where those restrictions cease to suffice. They do not derive \(80/20\) a priori from tile geometry, nor show that a different scan or a different class of objects has the same balance.

The rank-gap curve is a cumulative share in the sense of Lorenz, with interpolation of sorted circular gaps as in Ramshaw. It is not a fitted Pareto tail. See M.\ O.\ Lorenz (1905), \href{https://doi.org/10.2307/2276207}{doi:10.2307/2276207}, and L.\ Ramshaw (1978), \href{https://doi.org/10.1016/1385-7258(78)90070-7}{doi:10.1016/1385-7258(78)90070-7}. The Evidence Companion gives the related literature and implementation details.

\paragraph{Provenance.} AI tools assisted with exploring approaches, developing and testing the verification code, drafting, language editing, and editorial feedback. AI-generated feedback was not independent peer review. The mathematical claims rest on the stated arguments, certificates, and recorded computations.

\clearpage
\pdfbookmark[0]{9. How much information fixes the balance?}{outline-sec-9}
\section*{9. How much information fixes the balance?}
Keep the same four rectangles, but change the order in which the twelve letters are ranked. The first order below is the published minimizer. The second is a fixed comparison order. Write \(p_*\) for the fraction of largest gaps at which the share of the circle equals \(1-p_*\).
\begin{center}
\begin{tabular}{ll}
\textbf{Alphabet and input} & \textbf{Certified balance fraction}\\ \hline
\texttt{746b03a92518}: partial geometric evidence & \(19.75\% < p_* < 19.80\%\)\\
\texttt{746b089a5231}: same reduced evidence rearranged & \(18.7361\% < p_* < 22.8122\%\)\\
\texttt{746b089a5231}: near-complete position bounds & \(19.5037\% < p_* < 19.5274\%\)
\end{tabular}
\end{center}
All three bounds avoid assuming the exact number of words. In the second row, the same \(384\,222\,903\) empty ranks are present, but they form \(14\,093\) separate runs instead of \(2\,838\). Two artificial placements consistent with the transferred evidence put the balance on opposite sides of \(20\%\). The size of the empty region alone therefore does not explain the balance.

The lower side can be proved with fewer positions. At the second order, \(6\,027\) exhibited tilings, together with an upper bound of \(14\,179\) on the number of words, prove \(p_*>19.45\%\). No smaller subset of the specified witness pool passes this particular test. For \(p_*<19.55\%\), \(2\,760\) empty arcs suffice when the existing geometric covering set is used. Only \(596\) of these arcs are completely covered by the archived local exclusions used in the comparison. The missing lengths are small, but can interrupt otherwise long gaps. Appendix~S of the Evidence Companion gives the inequalities, checks, and the limits of this argument.

\roomfor{7}
\pdfbookmark[0]{10. A parity test for empty intervals}{outline-sec-10}
\section*{10. A parity test for empty intervals}
A true tiling covers every free cell once and uses each remaining piece once. Both counts are therefore odd. If no choice of placements can even meet these weaker parity requirements, the beginning of the word is impossible. This gives a geometric test without completing each partial tiling.

We tested it on two panels chosen from the local rank map, before looking up whether the selected words could occur. The first panel held \(12\) six-letter starts; parity ruled out nine and explicit tilings confirmed the other three. In the second, stratified panel, parity ruled out \(29\) of \(36\); explicit tilings confirmed the other seven. A survivor of the parity test alone is not evidence of a tiling. Ten of the twelve parent starts in the second panel begin with \texttt{70}, so the results should not be read as a representative sample.

\begin{center}
\begin{tabular}{lrrr}
\textbf{Test} & \textbf{Impossible} & \textbf{With a tiling} & \textbf{Gain in the gap sum}\\ \hline
First blind panel & \(9\) & \(3\) & \(5\,040\) ranks\\
Stratified blind panel & \(29\) & \(7\) & \(18\,720\) ranks
\end{tabular}
\end{center}

The added exclusions improve the local lower bound at \(p=19.55\%\) to about \(79.64127\%\) in the second alphabet, still short of the \(80.45\%\) needed at that point. A separate calculation explains why proving more two-sided links alone will not suffice: even if every remaining link of this kind in our candidate list were empty, the bound would remain short by about \(1.97\) million ranks. Appendix~T of the Evidence Companion separates the conditional calculation from the geometric exclusions. The open problem is to explain the long empty stretches at scale.

\roomfor{7}
\pdfbookmark[0]{11. Three marked cells and one long gap}{outline-sec-11}
\section*{11. Three marked cells and one long gap}\label{book:11}
A short coloring can explain why some partial tilings cannot be completed. Look at the three blue cells in this example. Every legal placement covers either zero or two of them. Adding any number of such placements still covers an even number of marks, so it cannot cover all three exactly once.
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=7mm,y=7mm]
 \foreach \x/\y in {0/1,1/1,3/0}{\fill[teal!65] (\x,\y) rectangle ++(1,1);}
 \draw[gray!65,step=1] (0,0) grid (4,2);
 \node[anchor=west,align=left] at (4.6,1) {Allowed placement: zero or two marks.\\Complete tiling: three marks.};
\end{tikzpicture}
\end{minipage}\end{center}
The same drawing, allowing moves and rotations or reflections, accounted for 13 residual configurations in the first blind panel. Adding the seven drawings that were fixed on that panel to two rounds of simple elimination excluded \(24\) of \(36\) starts in the second panel, versus \(16\) using simple elimination alone. A fresh panel outside the \texttt{70} family gave \(16\) exclusions out of \(24\) with these drawings, versus \(11\) with simple elimination and \(21\) with the full parity test. Three starts survived the full test, and each has a verified tiling.

Where an exclusion falls matters. In one of the fresh families, either of two exclusions removes \(720\) ranks. One adds \(1\,440\) to the sum of the largest gaps because it joins a short empty section to a long one; the other adds nothing on its own. Applying both adds \(2\,160\). Appendix~U of the Evidence Companion gives the exact comparison. These are concrete reasons why some geometric prohibitions matter more than others. A bound derived from such reasons alone has yet to reach the observed balance.

\roomfor{7}
\pdfbookmark[0]{12. When a long gap fails to form}{outline-sec-12}
\section*{12. When a long gap fails to form}
In Section 11, two narrow exclusions mattered because they joined empty
stretches. That suggested a way to find more: look for a long empty
stretch and ask whether excluding a few neighboring starts would extend it.
Four promising chains offered a combined gain of \(147\,423.38\) ranks if
every gap could be joined. Each chain instead contained a start with a
valid tiling. The six proven exclusions added \(6\,480\) ranks.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.9cm,y=.66cm]
 \fill[teal!48] (0,1.75) rectangle (4.4,2.45);
 \fill[orange!38] (4.4,1.75) rectangle (5.4,2.45);
 \fill[teal!48] (5.4,1.75) rectangle (6.6,2.45);
 \fill[orange!38] (6.6,1.75) rectangle (7.6,2.45);
 \draw (0,1.75) rectangle (7.6,2.45);
 \foreach \x in {4.4,5.4,6.6}{\draw (\x,1.75)--(\x,2.45);}
 \node at (2.2,2.1) {Long empty stretch};
 \node at (4.9,2.1) {?};
 \node at (6,2.1) {empty};
 \node at (7.1,2.1) {?};
 \draw[->] (4.9,.55)--(4.9,1.71);
 \node[align=center] at (4.6,.12) {If this start has a tiling, the empty stretch on the left\\cannot join either part on the right.};
\end{tikzpicture}
\end{minipage}\end{center}

On a fresh list of 156 chains, the weakest link turned out to be the one next to
the long stretch. Allow that link and the other exclusions contribute nothing to
the largest gaps. So a score based on the worst single failure assigned zero to
every chain. The two small sets actually tested added \(12\,960\) ranks together,
but the score itself gave no basis to prefer one chain over another.

Appendix~V of the Evidence Companion gives the exact rule for recalculating the
largest-gap sum after joining stretches. The next geometric question is which
first links can be ruled out cheaply. The results here concern one alphabet
order and do not yet account for the 80/20 balance.

\roomfor{7}
\pdfbookmark[0]{13. Six pieces can fit and still leave no solution}{outline-sec-13}
\section*{13. Six pieces can fit and still leave no solution}
All 102 starts in the five checked panels can place their first six
pieces in the required order. For 80 of these starts, no complete tiling
exists. The other 22 have explicit tilings.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.55cm,y=.55cm]
\foreach \row [count=\r from 0] in {{0,0,0,0,0,3,3,3,6,4,4,4,5,5,5},
 {7,7,X,X,X,X,3,3,6,4,X,4,X,X,5},
 {X,7,7,7,X,X,X,6,6,6,X,X,X,X,5},
 {X,X,X,X,X,X,X,X,X,X,X,X,X,X,X}}{
 \foreach \v [count=\c from 0] in \row{
  \ifnum\pdfstrcmp{\v}{X}=0
    \fill[gray!10] (\c,-\r) rectangle ++(1,-1);
  \else
    \ifcase\numexpr\v\relax \def\col{blue!25}\or \def\col{gray!10}
     \or\def\col{gray!10}\or\def\col{teal!36}\or\def\col{orange!40}
     \or\def\col{yellow!45}\or\def\col{violet!28}\or\def\col{red!30}\fi
    \fill[\col] (\c,-\r) rectangle ++(1,-1);
    \node at (\c+.5,-\r-.5) {\scriptsize\ttfamily \v};
  \fi
 }
}
\foreach \c in {0,...,15}{\draw[gray!65,thin] (\c,-4)--(\c,0);}
\foreach \r in {0,...,4}{\draw[gray!65,thin] (0,-\r)--(15,-\r);}
\draw[black] (0,-4) rectangle (15,0);
\foreach \x/\y/\m in {.5/-2.5/A,2.5/-1.5/B,8.5/-3.5/C}{
 \filldraw[fill=yellow!65,draw=black] (\x,\y) circle (.36);
 \node at (\x,\y) {\scriptsize\bfseries \m};
}
\end{tikzpicture}

\small A valid partial placement for \texttt{036457} on a \(4\times15\)
board. Gray cells and the three marked cells remain empty.
\end{minipage}\end{center}

The picture gives a simple reason why this position cannot be finished.
Only piece \texttt{1} can cover A. Only pieces \texttt{1} and \texttt{2} can
cover B or C. None of their placements covers two of the marks. Three
different pieces are needed, but only two are available. The three marks
rule out the pictured position; a separate check of all entrances rules
out the six-letter start itself.

The usual early checks leave every start in these panels open.
Even when each triple of remaining pieces can be placed together, the
pieces may be unable to cover three particular cells at once.
Appendix~W of the Evidence Companion gives the counts and the certificate.
These panels locate one source of forbidden starts. They do not explain why
the balance is close to 80/20.

\roomfor{7}
\pdfbookmark[0]{14. The piece that covers none of the marks}{outline-sec-14}
\section*{14. The piece that covers none of the marks}
Now mark four cells in an archived position for \texttt{769152}.
Only four of the six remaining pieces can cover any mark, and each of the
four can cover at most one. To cover all the marks, each must therefore
cover one.

Piece \texttt{a} has five possible placements, but only three touch a mark.
All three occupy the same unmarked square. Piece \texttt{b} cannot cover
any mark, yet it still has to be placed. Its only placement occupies that
same square.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.46cm,y=.46cm]
\foreach \offset/\positions in {0/{0/0,1/0,1/1,1/2,2/2},
5/{0/0,0/1,1/1,2/1,2/2},
10/{1/0,1/1,2/1,3/1,3/2},
16/{1/0,0/1,1/1,2/1,1/2}}{
 \begin{scope}[shift={(\offset,0)}]
 \foreach \i/\j in \positions {
   \ifnum\offset=16 \def\tone{orange!42}\else\def\tone{teal!37}\fi
   \fill[\tone] (\i,-\j) rectangle ++(1,-1);
 }
 \foreach \x in {0,...,4}{\draw[gray!66,thin] (\x,0)--(\x,-3);}
 \foreach \y in {0,...,3}{\draw[gray!66,thin] (0,-\y)--(4,-\y);}
 \fill[black] (1.5,-1.5) circle (.12);
 \end{scope}
}
\node[font=\small] at (7,-3.7) {Three choices for \texttt{a} that cover a mark};
\node[font=\small] at (18,-3.7) {Only choice for \texttt{b}};
\end{tikzpicture}

\small Crops of the same board (rows 2--4, columns 1--4). The black dot
marks the square occupied by both pieces in every allowed choice shown.
\end{minipage}\end{center}

The conflict is on a cell we did not mark. Counting only how many
marks each piece can cover misses it. Checking whether pieces can reach
those limits together catches two more saved positions. With the
simpler checks and the two-, three- and four-cell certificates, this
accounts for 43 of the 80 saved positions studied here.
Appendix~X of the Evidence Companion gives the exact counts and the
distinction between excluding a position and excluding a whole start.

\roomfor{7}
\pdfbookmark[0]{15. Which empty blocks stay together?}{outline-sec-15}
\section*{15. Which empty blocks stay together?}
A forbidden start removes an entire interval of ranks. Changing the alphabet moves the interval but does not change its length. What matters for Pareto concentration is which of these intervals still touch. The largest gaps can collect more of the same empty ranks when the intervals stay together.

Fix the first five alphabet symbols as \texttt{746b0}, and let the seven remaining symbols vary. Within the rank block for words starting with \texttt{a}, the intervals for \texttt{a6} and \texttt{ab} touch. They are followed by the block \texttt{a0}. Its first \(50\,400\) ranks are also forbidden, in three intervals of finer depths. The order of the seven remaining letters cannot interrupt this run.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.77cm,y=.8cm]
\foreach \lo/\hi/\lab in {0/3/a6,3/6/ab,6/8.7/a074,8.7/11/a0764,11/13.3/a076b}{
\draw[fill=teal!18] (\lo,0) rectangle (\hi,.74);
\node at ({(\lo+\hi)/2},.37) {\texttt{\lab}};
}
\draw[thick] (0,-.14)--(0,-.26)--(13.3,-.26)--(13.3,-.14);
\node[below] at (6.65,-.29) {\(7\,308\,000\) consecutive forbidden ranks};
\end{tikzpicture}

{\small Consecutive intervals under \texttt{a}, shown in order, not to scale.}
\end{minipage}\end{center}

At a quota of \(19.55\%\) of the gaps, keeping only same-level joins certifies \(53.7099\%\) of the circle. Joining intervals across levels certifies \(57.2149\%\). Dividing the family according to the first two of the seven free symbols gives a stronger common guarantee, \(63.5073\%\), without checking the \(5\,040\) full orders separately. Each of the 42 classes leaves five symbols free. The bounds use the same forbidden intervals and a lower bound on the number of distinct words.

These figures measure what this limited evidence certifies. They do not replace the published \(80.4432\%\) minimum at the one-fifth quota. Appendix~Y of the Evidence Companion gives the counting rule, exact fractions and limits of the argument.

\roomfor{7}
\pdfbookmark[0]{16. The same exclusions can have different effects}{outline-sec-16}
\section*{16. The same exclusions can have different effects}
Take two alphabet orders that begin with \texttt{746b0}. Keep the
same \(78\,396\) geometrically forbidden starts in both. The
empty ranks have the same total length, but the intervals sit
in different places. At a quota of \(19.55\%\), those intervals
alone certify \(79.9034\%\) in one order and \(75.3174\%\) in
the other. These are lower bounds from the specified intervals,
not measurements of the full curves.

What happens if we add the same four independently checked sets
of exclusions to both orders? They add \(514\,829\) empty ranks
in each. In the first order none of that changes the sum of the
largest intervals at this quota. In the second order that sum
increases by \(179\,202\) ranks. The example below shows one reason:
the new exclusions bridge two old empty intervals. A short old
interval can now count as part of one long gap.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.088cm,y=.72cm]
\draw[fill=teal!22] (0,0) rectangle (71.790,.68);
\draw[fill=orange!27] (71.790,0) rectangle (91.950,.68);
\draw[fill=teal!22] (91.950,0) rectangle (102.030,.68);
\draw[fill=orange!27] (102.030,0) rectangle (103.022,.68);
\node at (35.895,.34) {\(\,71\,790\)};
\node at (81.87,.34) {\(\,20\,160\)};
\node[above] at (96.99,.73) {\(\,10\,080\)};
\draw[thick] (0,-.13)--(0,-.28)--(103.022,-.28)--(103.022,-.13);
\node[below] at (51.511,-.29) {\(103\,022\) consecutive empty ranks};
\end{tikzpicture}

{\small Prefix \texttt{059}, second order. Teal shows the former intervals;
orange shows the new bridge and edge extension. A two-rank extension
at the left end is too small to distinguish at this scale.}
\end{minipage}\end{center}

A separate calculation takes the same original exclusions through
all \(5\,040\) orders with the fixed initial segment. It raises the
common guarantee in Section~15 from \(63.5073\%\) to \(64.1295\%\).
This comparison explains how the order changes the effect of specific
exclusions. It does not explain why the full tiling corpus has a
Pareto balance near \(80/20\). Details and the next controlled check
are in Appendix~Z of the Evidence Companion.

\roomfor{7}
\pdfbookmark[0]{17. One swap can split an empty interval}{outline-sec-17}
\section*{17. One swap can split an empty interval}
Keep the same geometric exclusions, and swap the last two symbols,
\texttt{1} and \texttt{8}, in the alphabet \texttt{746b03a92518}.
The set of excluded words is unchanged, but their ranks move.
One run of \(747\,226\) excluded ranks now contributes to three
separate empty intervals. Two of its larger pieces end up
on opposite sides of rank \(2\,999\,156\). That rank is occupied:
it is the code of the \(6\times10\) tiling shown below.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.55cm,y=.55cm]
\definecolor{cseven}{HTML}{AADCC8}
\definecolor{cfour}{HTML}{DAD0EF}
\definecolor{ceight}{HTML}{B4DCE9}
\definecolor{czero}{HTML}{FFD4AD}
\definecolor{ca}{HTML}{FFF0B0}
\definecolor{csix}{HTML}{B8DD94}
\definecolor{cnine}{HTML}{FFC7D0}
\definecolor{cone}{HTML}{BCD2F4}
\definecolor{cfive}{HTML}{D5E7B6}
\definecolor{cthree}{HTML}{F2C6F0}
\definecolor{cb}{HTML}{D7D7D7}
\definecolor{ctwo}{HTML}{EFE3A6}
\foreach \rowindex/\sequence in {
0/{7,4,4,4,8,0,0,0,0,0},
1/{7,4,a,4,8,8,8,6,6,6},
2/{7,7,a,a,a,8,9,9,6,1},
3/{5,7,3,3,a,9,9,b,6,1},
4/{5,3,3,3,2,9,b,b,b,1},
5/{5,5,5,2,2,2,2,b,1,1}} {
 \foreach \c [count=\columnindex from 0] in \sequence {
  \def\col{white}
  \edef\val{\c}
  \foreach \digit/\tone in {0/czero,1/cone,2/ctwo,3/cthree,4/cfour,5/cfive,6/csix,7/cseven,8/ceight,9/cnine,a/ca,b/cb}{
   \edef\match{\digit}
   \ifx\val\match \fill[\tone] (\columnindex,-\rowindex) rectangle ++(1,-1);\fi
  }
  \node[font=\scriptsize] at ({\columnindex+.5},{-\rowindex-.5}) {\texttt{\c}};
 }
}
\draw[gray!75,thin,step=1] (0,-6) grid (10,0);
\end{tikzpicture}

{\small The first visits give \texttt{7480a69153b2}. This verified
tiling makes the two large pieces of the old empty run impossible
to join in the new rank order.}
\end{minipage}\end{center}

Across the full set of certified intervals, the swap broke
\(7\,433\) old adjacencies and created \(5\,719\) new ones.
With the same \(19.55\%\) quota, the resulting lower bound went
from \(79.9034\%\) to \(78.8566\%\). A different geometric rule, applied uniformly to every five-letter
start, gave the opposite direction. The same swap raised that
weaker bound from \(48.7613\%\) to \(48.8465\%\). The two certificates
differ in strength and in how they were chosen. The swap shows how
a long empty interval can split, but neither certificate decides
the direction for the full tiling corpus.

\roomfor{7}
\pdfbookmark[0]{18. How many letters are enough?}{outline-sec-18}
\section*{18. How many letters are enough?}
The geometric audit gives an upper list \(U\) of \(14\,179\) codes:
it contains every code that can occur, but it may contain extras.
Keep only the first \(k\) letters of each word in \(U\). Any
start missing from that list is impossible, independently of
the alphabet used to rank the codes. Count only those empty
rank intervals and use the independently verified lower count
of \(14\,147\) distinct codes to set the quota.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=2.18cm,y=.64cm]
\draw[->] (0,0)--(3.53,0);
\draw[->] (0,0)--(0,5.44);
\foreach \h/\v in {0/77,1/78,2/79,3/80,4/81,5/82}{
 \draw[gray!35] (0,\h)--(3.3,\h);
 \node[left,font=\scriptsize] at (0,\h) {\(\v\%\)};
}
\draw[dashed,gray!82] (0,3)--(3.36,3);
\foreach \p/\l in {0/5,1/6,2/7,3/8}{\node[below,font=\scriptsize] at (\p,0) {\l};}
\foreach \c/\style/\series in {
 teal/solid/{(0,.6492) (1,3.02333) (2,3.36478) (3,3.41945)},
 blue/densely dotted/{(0,.74074) (1,3.13246) (2,3.47461) (3,3.52908)},
 orange!90!black/solid/{(0,1.23001) (1,3.59431) (2,3.93872) (3,3.99329)},
 violet/densely dotted/{(0,1.98022) (1,4.42523) (2,4.77726) (3,4.83265)}}{
 \draw[\c,\style,thick] plot[mark=*,mark size=1.15pt] coordinates {\series};
}
\node[below,font=\small] at (1.5,-.42) {Length of the retained start};
\end{tikzpicture}

{\small Lower bounds at the one-fifth quota. Teal: original order;
blue: adjacent swap; orange: second order; violet: numerical order.
The dashed line marks \(80\%\).}
\end{minipage}\end{center}

Five letters give less than \(80\%\) in all four tests. Six
letters give at least \(80.0233\%\) in each. Most of the gain
comes from extending the long empty intervals already present,
rather than changing which intervals enter the largest fifth.

For the second order, at the tighter quota of \(19.55\%\), seven
letters certify \(80.4321\%\) and eight certify \(80.4854\%\).
The latter clears the chosen \(80.45\%\) target for that order. A smaller certificate clears the same target by using only \(3\,564\) of the new eight-letter exclusions, on top of the full seven-letter support.
The weaker input is an audited upper list, not the exact corpus
or the published minimum. This comparison identifies a useful
depth of geometric information for these orders, not a proof
for all alphabets or an explanation of the near-\(80/20\) scale
from first principles. Exact values are in Appendix~AB.

\roomfor{7}
\pdfbookmark[0]{19. How much can the alphabet change?}{outline-sec-19}
\section*{19. How much can the alphabet change?}
The six-letter test in Section~18 used four orders. We now take two
of those orders and change them in three prescribed ways: swap neighboring letters,
swap non-neighboring letters, or make two neighboring swaps
with no positions in common. The geometric input is the same in every
test. Only the ranking of the blocks changes.

\begin{center}
\small
\begin{tabular}{lrr}
\hline
Alphabet changes & Orders above \(80\%\) & Smallest lower bound \\
\hline
One neighboring swap & \(22/22\) & \(80.0259\%\) \\
Two disjoint neighboring swaps & \(90/90\) & \(80.0938\%\) \\
One non-neighboring swap & \(110/110\) & \(80.1290\%\) \\
\hline
\end{tabular}
\end{center}

Thus six letters suffice for the Pareto \(80/20\) inequality
on these 222 changed orders. In each row the longest fifth of the
gaps covers more than \(80\%\) of the rank circle. The rows are different sets of alphabets; their minima do not show that
making more changes improves the bound. The last row includes
20 cases where the first letter changes.

The tighter test asks whether the longest \(19.55\%\) of the gaps
cover \(80.45\%\) of the circle. Of the eleven single-swap
neighbors of the second order, eight pass with eight letters.
One more passes with nine, at \(80.4543\%\).
For the remaining two, using every letter of the same geometric
upper list still leaves the lower bound below the target.
Those two computations show where this certificate runs out of
information. They do not tell us whether the gaps themselves miss
the target. See Appendix~AC for the exact values.

\roomfor{7}
\pdfbookmark[0]{20. The count need not be exact}{outline-sec-20}
\section*{20. The count need not be exact}\label{release:r-lower}\label{book:20}
The all-order certificate in Section~6.7 of the Evidence Companion used the exact count \(14\,153\)
to choose how many gaps to sum. The same certificate can be used with
the weaker statement that there are \emph{at least} \(14\,147\) codes.
In each alphabet, the largest fifth of the gaps then covers at least
\[
\frac{1\,916\,464\,320}{5\cdot12!}
= 80.0191197691\ldots\% .
\]

The reason is that reducing the quota by \(1.2\) gaps can hurt only
if the gaps being dropped are large. But if they are that large,
there are enough other large gaps to clear \(80\%\) directly.
The key extra ingredient is one empty sector of size \(11!\):
no code can begin with the X pentomino, because it cannot occupy
the first corner cell.

The old checks suffice for all but two classes at this
sharper threshold. Those two classes need only 48 representative
orders. The calculation still uses six-letter starts and never
uses the exact minimum for full codes. It explains why the \(80\%\) guarantee
survives a weaker count of codes; it does not derive the near-\(80/20\)
scale from geometry alone. Appendix~AD gives the two inequalities.

\roomfor{7}
\pdfbookmark[0]{21. Keeping one alphabet throughout the calculation}{outline-sec-21}
\section*{21. Keeping one alphabet throughout the calculation}
Suppose we place two letters in neighboring positions of an
alphabet but leave their order undecided. Every part of the
rank circle must use the same decision. If the parts are allowed
to choose separately, the resulting calculation can combine
choices that no actual alphabet makes.

We tested this on the family beginning \texttt{b746012}.
The five remaining letters can appear in any order, so the family
contains 120 alphabets. We fix the first of those five letters
and divide the other four into an ordered pair of pairs.
There are 30 groups. In each group, two common binary variables
keep track of the two orientations.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=3.0cm,y=.68cm]
  \foreach \x/\l in {0/79,1/80,2/81}{
    \draw[gray!40] (\x,-.28)--(\x,2.27);
    \node[below,font=\scriptsize] at (\x,-.31) {\(\l\%\)};
  }
  \draw[dashed,black!65] (1,-.28)--(1,2.27);
  \node[left,font=\small,align=right] at (-.06,1.68) {Independent local choices};
  \node[left,font=\small,align=right] at (-.06,.68) {Shared orientations};
  \draw[thick,orange!88!black] (.323743,1.47)--(.323743,1.9);
  \fill[orange!88!black] (.323743,1.68) circle(2.1pt);
  \node[right,font=\small] at (.36,1.68) {\(79.3237\%\)};
  \draw[thick,teal!80!black] (1.407678,.47)--(1.407678,.9);
  \fill[teal!80!black] (1.407678,.68) circle(2.1pt);
  \node[right,font=\small] at (1.44,.68) {\(80.4077\%\)};
\end{tikzpicture}

{\small Lowest certified shares at the one-fifth quota. The dashed
line is the target. The axis covers \(79\%\) to \(81\%\).}
\end{minipage}\end{center}

With independent local choices, no group clears \(80\%\).
With shared orientations, all 30 groups clear it. The lower
bound for the whole family is \(2674681/3326400\),
about \(80.4077\%\). The comparison uses the same six-letter
support, lower code count and quota in both calculations.
It does not use the all-order certificate in Section~6.7 of the Evidence Companion,
or build a separate full rank list for each of the 120 alphabets.

This test isolates a source of loss in a lower bound: forgetting
that the same alphabet applies throughout the tree. It does
not determine the exact minimum within the family or explain
the \(80/20\) scale for all alphabets. See Appendix~AE for the
calculation.

\medskip
The method also passed a separate test with six free letters:
we fixed the first pair to either \texttt{23} or \texttt{89}
and used every allowed choice of the next pair. All 12 groups
passed with three shared orientations, giving \(80.1776\%\)
for the 96 alphabets tested. The independent control passed
none. The other 624 alphabets in that family are outside this
test. See Appendix~AE.2.

\roomfor{7}
\pdfbookmark[0]{22. A complete family of 720 alphabets}{outline-sec-22}
\section*{22. A complete family of 720 alphabets}
For the alphabet starting \texttt{b74601}, the calculation now
covers all \(6!=720\) orders of the remaining letters.
Each six-letter tail has a unique description by three
successive pairs and a direction for each pair.
There are 90 choices of pairs and eight choices of directions
within each. The shared-orientation test passed all 90 groups
and certifies
\[
\text{share of the longest fifth of the gaps}
\ \ge \frac{380539}{475200}
=80.0797558922\ldots\%.
\]

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.73cm,y=.22cm]
\foreach \y in {0,5,10,15}{
  \draw[gray!40] (-.28,\y)--(14.38,\y);
  \node[left,font=\scriptsize] at (-.33,\y) {\y};
}
\draw[dashed,black!65] (-.28,5.908)--(14.38,5.908);
\foreach \x/\p/\v in {0/23/5.908,1/25/11.451,2/28/12.451,3/29/8.291,4/2a/7.063,5/35/9.551,6/38/11.268,7/39/10.031,8/3a/2.653,9/58/11.076,10/59/6.601,11/5a/9.246,12/89/8.886,13/8a/13.766,14/9a/6.511}{
 \node[below,font=\scriptsize] at (\x,-.24) {\texttt{\p}};
 \fill[teal!80!black] (\x,\v) circle(1.85pt);
}
\node[above,font=\small] at (7,15.35) {Margin above \(80\%\), in thousands of scaled units};
\end{tikzpicture}

{\small Each dot is the smallest certificate margin over the six groups
with that first pair, in the threshold window evaluated numerically.
The dashed line is the stricter target used for comparison;
the \(80\%\) target itself is at zero.}
\end{minipage}\end{center}

The two groups below the stricter target both begin with the
pair \texttt{3a} and still pass \(80\%\). This is useful because
it shows how much a small partial test can overstate the bound
for the rest of a family. The comparison keeps the same method for all 90 groups.

A separate check of only those two groups raises the family guarantee
to \(80.1776094276\ldots\%\). This sharper number uses direct ranking
of 16 orders on the geometric support; the first guarantee uses
the shared-orientation method throughout.

Both bounds use the geometric six-letter support and a lower
count of \(14\,147\) codes. They do not use the older all-order
numerical minimum. The guarantee covers this family; it does not explain
why the full pentomino problem is close to \(80/20\).

\roomfor{7}
\pdfbookmark[0]{23. What happens when X moves in the alphabet?}{outline-sec-23}
\section*{23. What happens when X moves in the alphabet?}
The preceding family starts with \texttt{b74601}.
Now move \texttt{b}, the X pentomino, from the first to the
fourth alphabet position to obtain \texttt{746b01}.
All other letters in the fixed part retain their relative order,
and the free letters are unchanged. The X sector remains empty,
but its position among the other sectors changes.

Using the same group test, we first passed 82 of the 90 groups.
The eight other groups did not meet the \(80\%\) target with
one affine bound for all their orientations. For each of them,
we fixed the orientation of the first pair in turn and kept
the other two orientations shared throughout the calculation.
That was enough to pass all eight.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=5.0cm,y=.60cm]
\foreach \x/\l in {0/79.85,.5/79.95,.75/80.00,1/80.05}{
 \draw[gray!40] (\x,-.27)--(\x,2.39);
 \node[below,font=\scriptsize] at (\x,-.29) {\(\l\%\)};
}
\draw[dashed,black!70] (.75,-.27)--(.75,2.39);
\node[left,font=\small,align=right] at (-.08,1.85) {One bound per group};
\node[left,font=\small,align=right] at (-.08,.68) {Split only the eight weak groups};
\fill[orange!88!black] (.220899,1.85) circle(2.1pt);
\node[right,font=\small] at (.248,1.85) {\(79.8942\%\)};
\fill[teal!80!black] (.770743,.68) circle(2.1pt);
\node[right,font=\small] at (.798,.68) {\(80.0041\%\)};
\end{tikzpicture}

{\small Family-wide lower bounds before and after the split.
The dashed line marks \(80\%\).}
\end{minipage}\end{center}

Both families now have a proof of the Pareto inequality for
all \(720\) of their orders. For the second family the guarantee
is \(443543/554400\), or \(80.0041486291\ldots\%\). No
separate rank list was needed for each of those orders. The
change in the bound measures the effect of keeping an extra
ordering decision in the proof. It does not tell us how the
true minimum changes between the two families.

\roomfor{7}
\pdfbookmark[0]{24. Which empty blocks carry the largest fifth?}{outline-sec-24}
\section*{24. Which empty blocks carry the largest fifth?}
Take two consecutive occupied five-letter blocks. Any completely
empty five-letter blocks between them contribute seven six-letter
slots apiece. There may be additional empty slots at the facing
edges of the two occupied blocks. We first count the completely
empty blocks alone, then restore the facing edges and recompute
the longest fifth. The calculation uses the same verified lower
code count and the same rank circle each time.

We did this in a matched panel of 16 orders and then in a
separate panel of 16 orders fixed before its calculation.
The first panel uses beginnings \texttt{b74601} and \texttt{746b01};
the second uses \texttt{012345} and \texttt{543210}.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=2.65cm,y=.62cm]
\foreach \x/\v in {.2/78,1.2/79,2.2/80,3.2/81}{
  \draw[gray!38] (\x,-.25)--(\x,2.78);
  \node[below,font=\scriptsize] at (\x,-.28) {\(\v\%\)};
}
\draw[dashed,black!70] (2.2,-.25)--(2.2,2.78);
\node[left,font=\small] at (-.02,2.1) {First panel};
\node[left,font=\small] at (-.02,.78) {Second panel};
\draw[line width=2pt,orange!90!black] (.182744,1.92)--(.569949,1.92);
\draw[line width=2pt,teal!80!black] (2.556331,2.28)--(2.934548,2.28);
\draw[line width=2pt,orange!90!black] (1.009764,.60)--(1.237037,.60);
\draw[line width=2pt,teal!80!black] (3.442905,.96)--(3.643813,.96);
\end{tikzpicture}

{\small Range of shares for the longest fifth in each panel.
Orange: completely empty five-letter blocks. Teal: with the
six-letter edges. Dashed line: \(80\%\).}
\end{minipage}\end{center}

In all 32 orders, the five-letter calculation stays below \(80\%\)
and the six-letter calculation exceeds it. The increment ranges
from about 2.33 to 2.44 percentage points. The dividing length
itself is not stable: for six-letter blocks it ranges from 51
to 54 slots, and the interval 53--55 holds in only eleven of
the 32 orders.

This separates two effects. The long runs of completely empty
five-letter blocks carry most of the length. The edges of
occupied blocks supply the smaller addition that crosses
\(80\%\) in these tests. Neither observation yet identifies an
order-independent reason for the precise \(80/20\) scale or
gives the gap distribution of the full corpus.

\roomfor{7}
\pdfbookmark[0]{25. When does rearranging the edges undo the crossing?}{outline-sec-25}
\section*{25. When does rearranging the edges undo the crossing?}
The two panels showed that the six-letter edges can carry the
longest fifth past \(80\%\). To see how much their precise positions
matter, take the first order from each panel. Keep the same occupied
five-letter blocks and the same number of occupied sixth-letter slots
in each block. A block's \emph{mask} is the pattern of those occupied
slots, read in alphabet order.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\hline
& \texttt{b7460159382a} & \texttt{012345687a9b}\\
\hline
Original six-letter share & \(80.63480\%\) & \(81.42854\%\)\\
Random redistribution: smallest observed & \(80.60738\%\) & \(81.34903\%\)\\
Same mask inventory: worst-case bounds & \(79.30141\)--\(79.31794\%\) & \(80.04350\)--\(80.05486\%\)\\
Arbitrary masks: exact minimum & \(79.28971\%\) & \(79.95996\%\)\\
\hline
\end{tabular}
\end{center}

In the random control, complete masks were exchanged only between
blocks with the same number of occupied slots. All 512 trials per
order stayed above \(80\%\). But the first order has a deliberate
exchange of the same masks that brings it down to \(79.31794\%\).
For the second order, the same exchanges \emph{cannot} bring the
share below \(80\%\): the lower bound is \(80.04350\%\).
Thus the inventory alone is enough for the second order but not the
first. If even the inventory is dropped and only the number of slots
per block is kept, neither order has an \(80\%\) guarantee.

These are synthetic rearrangements of the six-letter support,
not assertions about possible tilings. They mark a limit of the
explanation: the shapes of the edges matter, and in at least
one of these orders a proof also needs information about where
those shapes occur. The exact bounds and checks are given in
Appendix AI of the Evidence Companion.

\roomfor{7}
\pdfbookmark[0]{26. The neighbourhood restores the 80\% guarantee}{outline-sec-26}
\section*{26. The neighbourhood restores the \(80\%\) guarantee}
The previous section let a mask move to any occupied block of the
same size. Now it can move only to a block with the same kind of
neighbourhood. Count the completely empty five-letter blocks on
each side, and put each count in one of four classes:
\(0\)--\(5\), \(6\), \(7\), or \(8+\). A mask may move only when both
classes match in order and the number of occupied slots is unchanged.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.9cm,y=.85cm,every node/.style={font=\small}]
\draw[fill=orange!18,draw=orange!70!black] (0,0) rectangle (3,1);
\draw[fill=teal!20,draw=teal!75!black] (3,0) rectangle (8,1);
\draw[fill=orange!18,draw=orange!70!black] (8,0) rectangle (11,1);
\node at (1.5,.5) {Left: class \(6\)};
\node at (5.5,.5) {Occupied block: \(k\) slots};
\node at (9.5,.5) {Right: class \(8+\)};
\node[below,font=\scriptsize] at (5.5,-.12) {Move a mask only to another block with this same triple.};
\end{tikzpicture}
\end{minipage}\end{center}

This restriction is enough in both panels, even for the worst
permitted rearrangement. The smallest certified shares are
\(80.3192\%\) in the first panel and \(81.2181\%\) in the second.
In each of the 32 orders, the permitted rearrangements lie in
an interval less than \(0.084\) percentage points wide.
For \texttt{b7460159382a}, where the unrestricted exchange fell to
\(79.31794\%\), the new exact worst case is \(80.59713\%\).

The bound also holds for every suffix in the two complete families
starting \texttt{b74601} and \texttt{746b01}, 720 orders in each.
Their respective certified floors are \(80.3933\%\) and \(80.2272\%\).
The same four classes work without changing the grouping, but the
best cutoff for the lower bound is not always \(54\).

There is a simple reason the bound is tight in the two panels. At
cutoff \(54\), the first two classes make no contribution to the excess
length, and the longest class contributes linearly. The only class
where pairing the left and right edges can change that excess is
the one with exactly seven empty blocks. Even there, the separate
lists of left and right edge lengths are fixed. Pairing these lists
in sorted and reverse-sorted order bounds what can happen.

These are guarantees for synthetic exchanges on the stated
six-letter support. They explain which local information protects
the threshold in these panels. They do not yet derive the support
from geometry alone or establish the rule for all alphabets.
See Appendix AJ of the Evidence Companion.

\roomfor{7}
\pdfbookmark[0]{27. Proving that an edge is empty from the board}{outline-sec-27}
\section*{27. Proving that an edge is empty from the board}
A long run of empty five-letter blocks can be extended by one
six-letter slot if there is no tiling with that six-letter beginning.
We check the first still-unproved slot at an edge, rather than
looking farther along the edge and counting unproved space between.
For this check the five-letter support is the independently
constructed geometric superset of 8856 candidates, not the exact
list of occupied five-letter blocks.

The first pilot found eight such impossible beginnings, all
certified on each board. Both alphabet orders gained exactly
5760 ranks, eight one-slot increments of 720 ranks
each, distributed over their long gaps. The lower bounds after
this pilot are \(79.835558\%\) and \(79.853956\%\); this route
has not yet reached \(80\%\).

Here is one of the residual boards for the beginning
\texttt{5874a2}. Dark cells are already covered. The only remaining
placements touching the three marked cells cover either \(A,C\)
or \(B,C\), never a single marked cell. Covering three marked cells
by placements that each cover an even number is impossible.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.4cm,y=.4cm,every node/.style={font=\small}]
\foreach \row/\occupied in {0/{0,1,2,3,4,5,6,7,8,9,10,11},
1/{0,2,3,5,6,8,9,11},2/{0,3,5,6,8,9,11,12},3/{6,11}}{
 \foreach \col in \occupied {\fill[gray!68] (\col,-\row) rectangle ++(1,-1);}
}
\foreach \i in {0,...,15}{\draw[gray!65] (\i,0)--(\i,-4);}
\foreach \i in {0,...,4}{\draw[gray!65] (0,-\i)--(15,-\i);}
\foreach \x/\y/\k in {7/2/A,10/2/B,10/3/C}{
 \filldraw[fill=orange!35,draw=orange!75!black] (\x,-\y) rectangle ++(1,-1);
 \node at (\x+.5,-\y-.5) {\k};
}
\node[below,font=\scriptsize] at (7.5,-4.15) {One residual \(4\times15\) board after six pieces.};
\end{tikzpicture}
\end{minipage}\end{center}

The diagram rules out one residual board, not the whole beginning.
The complete check must rule out every residual board for that
beginning. Appendix AK of the Evidence Companion describes the
certificate and how the new empty slots enter the rank calculation.

The follow-up checked five immediate continuations and eight new
first slots common to the two orders. Twelve were ruled out, and
three already proven slots then joined newly extended edges.
Both orders gained another 10800 ranks. For example, the edge
after \texttt{76b03} grew from 77 to 79 empty slots when
\texttt{76b038} and then \texttt{76b035} were ruled out. The
next slot is still not counted. The new bounds are
\(79.837813\%\) and \(79.856211\%\), still short of \(80\%\).

\roomfor{7}
\pdfbookmark[0]{28. The gap to 80\% is now measured in hundreds of blocks}{outline-sec-28}
\section*{28. The gap to \(80\%\) is now measured in hundreds of blocks}
The same geometric check now runs in batches. An accepted
six-letter exclusion enlarges a long gap only if it touches
an already certified empty region. Sometimes one new exclusion
also connects a slot that was proven empty earlier but could not
yet be counted. We keep these two contributions separate.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.08cm,y=.0040cm,font=\small]
\foreach \y in {400,600,800,1000}
 {\draw[gray!32] (0,\y)--(8,\y);
  \node[left,font=\scriptsize] at (0,\y) {\y};}
\draw[gray] (0,320)--(8,320);
\foreach \i/\t in {0/Pilot 2,1/Batch 3,2/1,3/2,4/3,5/4,6/5,7/6}
 {\node[below,font=\scriptsize] at (\i,310) {\t};}
\draw[teal!75!black,thick,mark=*] plot coordinates
 {(0,1079)(1,984)(2,905)(3,826)(4,728)(5,644)(6,558)(7,494)};
\draw[orange!90!black,thick,mark=square*] plot coordinates
 {(0,957)(1,859)(2,779)(3,700)(4,602)(5,518)(6,428)(7,359)};
\draw[teal!75!black,thick] (.6,1210)--(1,1210);
\node[right,font=\scriptsize] at (1,1210) {First order};
\draw[orange!90!black,thick] (3.3,1210)--(3.7,1210);
\node[right,font=\scriptsize] at (3.7,1210) {Second order};
\node[below,font=\scriptsize] at (4.5,210) {Numbers 1--6 are checkpoints within batch 4};
\end{tikzpicture}

{\small Full-weight six-letter blocks still needed to reach \(80\%\).
The curves connect verified checkpoints, not projections.}
\end{minipage}\end{center}

Batches 3 and 4 certified 78 and 378 new exclusions, respectively.
The lower bounds after batch 4 are \(79.925746\%\) and
\(79.946098\%\). Both still use the independent five-letter
candidate superset. They do not assume the exact set of
occupied six-letter slots or the exact tiling corpus.

The remaining common frontier does not suffice by itself for the
first order. Even if all 335 shared first slots could be ruled out,
the corresponding gain is at most 400 blocks, leaving a shortfall
of 94. We therefore also need first-order-specific edges, suitably
connected further slots, or a stronger geometric rule. See Appendix AL
of the Evidence Companion.

\roomfor{7}
\pdfbookmark[0]{29. Two alphabet orders cross 80\% without the exact corpus}{outline-sec-29}
\section*{29. Two alphabet orders cross \(80\%\) without the exact corpus}\label{book:29}
The two orders studied in the frontier checks now have
geometry-based lower bounds above \(80\%\). The inputs are a
five-letter candidate superset, certified impossible six-letter
beginnings, and the independent lower count \(N\ge14147\).
We do not need to know which surviving slots actually occur in
tilings, or the exact number of tiling codes.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\hline
& \texttt{b746013a9258} & \texttt{746b013a9258}\\
\hline
Certified share (rounded) & \(80.000751563\%\) & \(80.000811688\%\)\\
Margin above \(80\%\), in ranks & \(3600\) & \(3888\)\\
\hline
\end{tabular}
\end{center}

The last batch knocked out 439 of its 448 tested beginnings.
Nine remained open and did not contribute. Combining the new
proofs with the earlier ones added 499 full-weight blocks in
the first order and 364 in the second. For the latter, some
of the proofs made only for the first order also affected
the same circle of possible prefixes once the common edges
were tracked and the intervals were rearranged.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.95cm,y=.0055cm,font=\small]
\foreach \y in {-500,-400,-300,-200,-100,0}
 {\draw[gray!30] (0,\y)--(7.6,\y);
  \node[left,font=\scriptsize] at (0,\y) {\y};}
\draw[dashed] (0,0)--(7.6,0);
\node[right,font=\scriptsize] at (7.6,0) {\(80\%\)};
\foreach \i in {0,...,7}{\node[below,font=\scriptsize] at (\i,-520) {\i};}
\draw[teal!75!black,thick,mark=*] plot coordinates
 {(0,-494)(1,-428)(2,-361)(3,-294)(4,-211)(5,-136)(6,-65)(7,5)};
\draw[orange!90!black,thick] plot coordinates
 {(0,-358.6)(1,-292.6)(2,-225.6)(3,-157.6)(4,-69.6)(5,-66.6)(6,-66.6)(7,5.4)};
\draw[teal!75!black,thick] (1,85)--(1.4,85);
\node[right,font=\scriptsize] at (1.4,85) {First order};
\draw[orange!90!black,thick] (4,85)--(4.4,85);
\node[right,font=\scriptsize] at (4.4,85) {Second order};
\end{tikzpicture}

{\small Signed margin from \(80\%\), in full-weight six-letter
blocks, at the start and after seven checks in batch 5.}
\end{minipage}\end{center}

For these two orders, a separate offline check reproduced the
entire geometric proof that the largest fifth of the gaps covers
more than \(80\%\) of the circle. Starting from the shapes and
the recorded proofs, the verifier rules out impossible beginnings
and checks \(14\,147\) distinct codes directly from tilings.
It needs no precomputed list of codes. Appendix~AM.1 of the
Evidence Companion gives the command for
\texttt{Choice3-Offline-v3.zip}.

The published minimum over all alphabet orders in version 2.6.42
is unchanged. Whether this geometric argument can establish the
\(80\%\) bound for every order, and why the exact minimum lies
so close to \(80\%\), remain open.

\roomfor{7}
\pdfbookmark[0]{30. One tiling keeps two empty runs apart}{outline-sec-30}
\section*{30. One tiling keeps two empty runs apart}

How far does the geometric proof travel if we change only the alphabet?
We kept the same evidence and moved up to two adjacent swaps away from
the two orders in Section~29. The bound clears \(80\%\) for both starting
orders, for 5 of their 22 immediate neighbours and for 16 of the 128
orders at distance two. That makes \textbf{23 of 152} in this neighbourhood.

\medskip
\noindent Consider the nearest miss, \texttt{7b4601a39258}. Its bound falls
short by \(6\,768\) ranks. Each six-letter beginning occupies a block of
\(720\) ranks. A single block between two empty runs looks like a promising
place to recover the missing length.

\begin{center}
\input{reader-bridge-29.tex}
\end{center}
\noindent Read the board from left to right, starting at the top, and
record each new label once. The first row gives \texttt{04835}.
The second row adds \texttt{b} in column three. This puts a real code
inside the narrow block, so the two runs must stay separate.

\medskip
\noindent Why would one block matter so much? Only the run of 57
already contributes to the largest fifth. A run of 77 would add
\(20\times720=14\,400\) ranks, enough to cover the shortfall.
The tiling rules out that shortcut. Appendix~AN of the Evidence Companion
checks how much room remains even if we remove every unconfirmed
block in the two sectors examined.

\medskip
\noindent The published lower bound of \(80.4431740520\%\), to the stated precision, still applies to every alphabet. The open
question is how to explain that minimum using the geometry alone.
\roomfor{7}
\pdfbookmark[0]{31. Three pairs take the bound past 80\%}{outline-sec-31}
\section*{31. Three pairs take the bound past \(80\%\)}

For the order \texttt{7b4601a39258}, the tiling in Section~30 blocks
one promising shortcut. We left both sectors \texttt{048} and
\texttt{382} untouched and looked elsewhere on the circle. In three
places we found two consecutive six-letter blocks separating short
and long empty runs. The geometry rules out all six beginnings.

\medskip
\noindent\textbf{Why six blocks can add ten.}
The first short run contains two blocks. Its neighbour contains
100. The cutoff for the largest fifth is 49 blocks, so only the long
run contributes at first. Proving that the two intervening blocks
are empty joins the runs into one of length \(2+2+100=104\).
The gain is four blocks, or \(4\times720=2\,880\) ranks. Two of
those blocks were already known to be empty.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{stepInk}{HTML}{19374A}
\definecolor{stepSea}{HTML}{116E6A}
\definecolor{stepLine}{HTML}{607B8A}
\definecolor{stepRust}{HTML}{A33D18}
\node[stepInk,anchor=west,font=\small\bfseries] at (0,0) {Margin in ranks};
\node[stepRust,font=\small\bfseries] at (11.552,0) {\(80\%\) target};
\draw[stepRust,dashed,thick] (11.552,-.26)--(11.552,-4.83);
\draw[stepLine,thick] (1.4,-1.98)--(1.4,-1.3);
\draw[stepLine,thick] (5.72,-1.98)--(5.72,-3.47);
\draw[stepLine,thick] (8.96,-3.47)--(8.96,-4.96);
\draw[stepLine,thick] (12.2,-4.96)--(12.2,-5.55);
\node[stepInk] at (1.4,-1.02) {Start \(-6\,768\)};
\fill[stepSea] (1.4,-1.64) rectangle (5.72,-2.32);
\fill[stepSea] (5.72,-3.13) rectangle (8.96,-3.81);
\fill[stepSea] (8.96,-4.62) rectangle (12.2,-5.30);
\draw[white,dashed,thick] (11.552,-4.62)--(11.552,-5.30);
\draw[stepRust,dashed,thick] (11.552,-5.30)--(11.552,-6.06);
\node[white] at (3.56,-1.98) {Pair 1 \enspace \(+2\,880\)};
\node[white] at (7.34,-3.47) {Pair 2 \enspace \(+2\,160\)};
\node[white] at (10.28,-4.96) {Pair 3 \enspace \(+2\,160\)};
\node[stepInk,anchor=west] at (5.89,-1.98) {\(-3\,888\)};
\node[stepInk,anchor=west] at (9.13,-3.47) {\(-1\,728\)};
\node[stepSea,anchor=west,font=\bfseries] at (11.97,-5.82) {\(\boldsymbol{+432}\)};
\draw[stepLine] (1.4,-6.28)--(12.2,-6.28);
\foreach \pos/\value in {2.552/-6000,5.552/-4000,8.552/-2000,11.552/0}{
 \draw[stepLine] (\pos,-6.22)--(\pos,-6.38);
 \node[stepInk,anchor=north] at (\pos,-6.41) {\(\value\)};
}
\end{tikzpicture}

{\small Each bar starts at the previous margin. The third crosses zero.}
\end{minipage}\end{center}

\noindent The other two joins each bring one previously short run
of length one into the count. Each adds three blocks. All told, the
three pairs recover \(4+3+3=10\) blocks, or \(7\,200\) ranks.
The original shortfall was \(6\,768\) ranks, leaving a margin of
\(\mathbf{432}\) ranks above the target. For this order we obtain
\[
 S_{\pi}(1/5)\ \ge\ \frac{2\,661\,123}{3\,326\,400}
 \ \approx\ 80.00009019\%.
\]

\noindent We chose the pairs for this particular order. On a separate
panel of 24 orders, the same six exclusions improved every bound,
but the same three orders exceeded \(80\%\) before and after the
change. Appendix~AO of the Evidence Companion gives the checks.
The exact minimum published in version 2.6.42 remains unchanged.
\roomfor{7}
\pdfbookmark[0]{32. How far do the six exclusions travel?}{outline-sec-32}
\section*{32. How far do the six exclusions travel?}

Each order puts the same blocks around the circle in a different
sequence. We tried the six exclusions from Section~31 on two families
of 120 orders each. We asked two questions. How much does the bound
improve? Does it clear \(80\%\)?

\medskip\noindent\textbf{Vary the first five letters.}
Shuffle \texttt{0127b} and keep \texttt{46a3958} at the end.
Every order gains at least \(3\,600\) ranks. Even the best resulting
bound falls short by \(605\,088\) ranks. The count above \(80\%\)
stays at \textbf{0 out of 120}.

\medskip\noindent\textbf{Vary the last five letters.}
Keep \texttt{b746013} at the front and shuffle \texttt{2589a}.
With the same six exclusions added to Choice3 v3, the bound clears
\(80\%\) in \textbf{26 out of 120} orders.

\begin{center}
\definecolor{clInk}{HTML}{19374A}
\definecolor{clSea}{HTML}{116E6A}
\definecolor{clRust}{HTML}{A33D18}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[clInk,rounded corners=3pt] (-4.0,0) rectangle (4.0,0.84);
\node[white] at (0,.42) {\textbf{Fixed beginning}\quad\texttt{b746013}\quad\(120\) orders};
\draw[clInk!55,line width=.8pt] (0,0)--(0,-.42) (-5.84,-.42)--(5.84,-.42);
\foreach \xx/\lett/\wins/\tone in {-5.84/2/6/clSea,-2.92/5/3/clSea,0/8/2/clRust,2.92/9/7/clSea,5.84/a/8/clSea}{
 \draw[clInk!55,line width=.8pt] (\xx,-.42)--(\xx,-.77);
 \filldraw[fill=\tone!6,draw=\tone!65,rounded corners=3pt] (\xx-1.3,-.77) rectangle (\xx+1.3,-2.78);
 \node[clInk] at (\xx,-1.14) {Next \texttt{\textbf{\lett}}};
 \node[\tone,font=\large\bfseries] at (\xx,-1.82) {\wins\ of 24};
 \fill[\tone!18] (\xx-1,-2.48) rectangle (\xx+1,-2.33);
 \fill[\tone] (\xx-1,-2.48) rectangle (\xx-1+\wins/12,-2.33);
}
\node[clInk] at (0,-3.24) {Orders above \(80\%\) in each branch. The lowest bound occurs in branch \texttt{8}.};
\end{tikzpicture}
\end{center}

\noindent\textbf{Why count the empty sector separately?}
All \(55\,440\) blocks beginning with \texttt{b} are empty.
On the circle they join the last sector to the first sector
with candidates. Shuffling the tail changes which letter comes last.
If we take the least contribution of each letter separately, each
can avoid being last. We could then lose the entire empty sector
from our estimate. We count it once and charge the cutoff once
on the run that crosses it.

\medskip\noindent\textbf{How much does the estimate lose?}
Within each branch we divide the other letters into two groups
and let each group choose its least favourable order. In the weakest
branch both groups choose the same order, \texttt{b746013852a9},
at the same cutoff of 49 blocks. The two choices fit together, so
the class minimum for this mask is exact. It is
\(2\,653\,048/3\,326\,400\), short by \(1\,162\,368\) ranks.

\medskip\noindent Appendix~AP gives the proof. These shortfalls concern
the empty blocks we can certify. The actual codes can leave longer
gaps. The published minimum in version 2.6.42 is unchanged.
How geometry alone explains that minimum remains open.

\roomfor{7}
\pdfbookmark[0]{33. How much can the edges explain?}{outline-sec-33}
\section*{33. How much can the edges explain?}

\noindent\textbf{One argument covers ten orders.}
Section~32 counted 26 orders whose geometric bounds exceeded
\(80\%\). Ten of them share a simple proof. We split the circle
into sectors according to the first letter of each code. Across
all ten orders, the same cutoff of 49 six-letter blocks picks out
the largest gaps. Even taking the least favourable contributions
from two groups of sectors separately, we can guarantee
\(2\,661\,218/3\,326\,400\), or \(14\,112\) ranks above the target.

\medskip\noindent\textbf{What happens in the weakest order?}
For \texttt{b746013852a9}, the same evidence falls short.
A tiling that starts with six particular letters protects the
block of 720 ranks sharing those letters. It may still leave empty
space at either end. The seventh letter splits the block into six
parts of 120 ranks each. We proved that four such parts are empty
on all four boards. They extend three gaps by \(120\), \(240\) and
\(120\) ranks. The gain is \textbf{480 ranks}, leaving a shortfall
of \(1\,161\,888\).

\begin{center}
\definecolor{ceilInk}{HTML}{19374A}
\definecolor{ceilTrue}{HTML}{116E6A}
\definecolor{ceilIf}{HTML}{963E18}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west,ceilInk,font=\small\bfseries] at (0,0.60) {One order on the full circle\quad\texttt{b746013852a9}};
\fill[ceilTrue!7,rounded corners=3pt] (0,.17) rectangle (14.95,-1.02);
\fill[ceilIf!6,rounded corners=3pt] (0,-1.18) rectangle (14.95,-3.61);
\foreach \xx in {4.05,6.05,8.05}{
 \draw[ceilInk!19] (\xx,.04)--(\xx,-3.78);
}
\foreach \yy in {-.44,-1.79,-2.99}{
 \draw[ceilInk!26,line width=.5pt] (4.05,\yy)--(11.05,\yy);
}
\draw[ceilInk,line width=1pt] (10.05,.14)--(10.05,-3.79);
\node[anchor=west,align=left,ceilTrue] at (.12,-.44) {\textbf{Proved bound}\\Four P7 exclusions};
\node[anchor=west,align=left,ceilIf] at (.12,-1.79) {\textbf{Hypothetical}\\All P7 edges};
\node[anchor=west,align=left,ceilIf] at (.12,-2.99) {\textbf{Hypothetical}\\All P7 and P8 edges};
\fill[ceilTrue] (5.1987,-.44) circle (3.7pt);
\foreach \xx/\yy in {9.5882/-1.79,10.3030/-2.99}{
 \draw[ceilIf,fill=white,line width=1.3pt] (\xx-.114,\yy-.114) rectangle (\xx+.114,\yy+.114);
}
\node[anchor=east,ceilTrue,font=\small\bfseries] at (14.83,-.44) {79.757435\%};
\node[anchor=east,ceilIf] at (14.83,-1.79) {79.976912\%};
\node[anchor=east,ceilIf] at (14.83,-2.99) {80.012649\%};
\foreach \xx/\vv in {4.05/79.7,6.05/79.8,8.05/79.9}{
 \node[ceilInk] at (\xx,-4.08) {\vv\%};
}
\node[ceilInk,font=\small\bfseries,anchor=west] at (9.58,-4.08) {80\% target};
\end{tikzpicture}
\end{center}

\noindent\textbf{How far could this idea go?}
Suppose we could clear every seven-letter block at the edges up
to the first and last known tilings in each protected block. Even
across the whole circle we would still need \(110\,592\) ranks.
If we also cleared the outer eight-letter blocks, each worth 24
ranks, the estimate could cross the line by \(60\,590.4\) ranks.
Both scenarios keep every known tiling in place. A missing witness
alone cannot establish that a block is empty.

\medskip\noindent Appendix~AQ gives the checks and counts the exclusions
each approach would need. The minimum of \(80.4431740520\%\)
reported in version 2.6.42 still holds over all alphabet orders.
The open question is why the geometry produces that scale.

\roomfor{7}
\pdfbookmark[0]{34. One proof for a whole interval}{outline-sec-34}
\section*{34. One proof for a whole interval}

\noindent\textbf{Why check the same seven moves four times?}
In the order \texttt{b746013852a9}, the codes beginning with
\texttt{92b4076} form a block of 120 ranks. Each choice of the
eighth letter takes up 24 consecutive ranks. To test several
neighbours, we record every way to place the first seven pieces
once. The graph branches when the eighth piece changes.

\begin{center}
\input{reader-interval-33.tex}
\end{center}

\noindent\textbf{Where the empty interval ends.}
Across the four rectangles, the first three branches have 106
possible positions after eight moves. Every one leads to a
contradiction. This extends a known gap by \(3\times24=72\) ranks.
The next branch contains the tiling shown above. Read its rows
from left to right, keeping each letter the first time it appears.
The code is \texttt{92b4076583a1}. It lies 15 ranks inside that next
block, so the proof stops at the block boundary.

\medskip\noindent\textbf{What sharing saves.}
In the first test, four empty neighbours extended a different gap
by 96 ranks. Sharing the first seven steps saved \textbf{64.9\%}
of the compressed proof size. In the second test, shown here, the
saving was \textbf{55.3\%}, including the positive branch in both
versions. Only this second test measured verification time. With
the records already in memory, the median fell from 19.774 to
12.654 milliseconds, a \textbf{36.0\%} reduction.

\medskip\noindent The two intervals add 168 ranks to the bound for
this one order. Including the separate earlier checks, the bound
reaches \(79.7574905804\%\). The published minimum of
\(80.4431740520\%\) over all alphabet orders remains unchanged.
Appendix~AR explains how the verifier checks every branch and why
a matching outline alone cannot justify reusing a proof.

\roomfor{7}
\pdfbookmark[0]{35. Which empty blocks make a difference?}{outline-sec-35}
\section*{35. Which empty blocks make a difference?}

\noindent Fifty-four new exclusions added 1\,296 empty ranks. They
added \textbf{zero} to the sum of the largest gaps in either of two
alphabet orders. Even after adjacent blocks joined, the longest
affected gap was only 120 ranks. The last gap to count was
35\,280 ranks long.

\medskip\noindent\textbf{One test for several neighbours.}
After seven pieces, the first empty cell tells us where the eighth
piece must go. Try a placement there. If it leaves even one cell
or piece with no compatible placement, discard it. Repeat this
check across all remaining placements. An eighth letter is ruled
out only when it disappears from every possible start on all four
boards. Surviving this test does not guarantee a tiling.

\medskip\noindent\textbf{Moving to a long gap.}
For \texttt{b746013852a9} alone, two exclusions at large gaps
added 48 ranks. The most promising apparent bridge was impossible
to remove. The tiling in Section~34 puts a real code there.
A separate test at \texttt{a925738} then gave the following result.

\begin{center}
\input{reader-neighbours-34.tex}
\end{center}

\noindent Read the two small blocks from left to right. Clearing
the left block alone creates a short gap. Clearing its neighbour
connects it to a gap that already counts in full. Together the
two exclusions add \textbf{another 48 ranks}. The verified tiling
at right shares the first six letters and takes a different seventh
step. It checks that the rule preserves a real solution.

\medskip\noindent The resulting lower bound for this order is
\(79.7575356742\%\). The exact minimum of \(80.4431740520\%\)
published in 2.6.42 stands. This example shows how location changes
the value of evidence. Why the concentration is near \(80\%\)
remains open. See Appendix~AS of the Evidence Companion.

\roomfor{7}
\pdfbookmark[0]{36. Why five blocks can add eight blocks' worth}{outline-sec-36}
\section*{36. Why five blocks can add eight blocks' worth}

\noindent The last pair in Section~35, tested on the same starting mask across orders, adds 48 ranks in
\emph{every} order starting with \texttt{b746013}. All 120 ways
of ordering the last five letters leave the pair beside a gap
that already counts. In a comparison chosen afterwards,
\texttt{b701463852a9}, the same pair sits between retained blocks.
Its gain falls to zero.

\medskip\noindent\textbf{Use real tilings as boundaries.}
Return to \texttt{b746013852a9}. Mark each six-letter block
containing a verified tiling and leave it in place. Between two
successive marks, look for a long stretch where a few more
exclusions could join empty pieces. In the first selected stretch,
three actual tilings guard the two ends.

\begin{center}
\definecolor{atink}{HTML}{18394E}
\definecolor{atgreen}{HTML}{09695E}
\definecolor{atlight}{HTML}{D9EEE8}
\definecolor{atwarm}{HTML}{F8E2C2}
\definecolor{atbrown}{HTML}{854012}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=atink]
\node[anchor=west,font=\small\bfseries] at (0,0) {Verified tilings on the two sides};
\node[anchor=east,font=\footnotesize] at (14.6,0) {Rank order, schematic widths};
\node[anchor=west,font=\small\ttfamily] at (0,-.56) {319a5b287640};
\node[anchor=east,font=\small\ttfamily] at (14.6,-.46) {38b67a491520};
\node[anchor=east,font=\small\ttfamily] at (14.6,-.90) {38b67a941520};
\foreach \xx in {0.2,14.4}{
 \draw[atink,thick] (\xx,-1.18)--(\xx,-4.08);
 \fill[atink] (\xx,-1.18) circle (2.5pt);}
\node[anchor=west,font=\footnotesize\bfseries] at (.32,-1.35) {Before};
\node[anchor=east,font=\footnotesize,text=atbrown] at (14.28,-1.35) {Five blocks to check, 720 ranks each};
\filldraw[fill=atlight,draw=atgreen] (.2,-2.32) rectangle (2.45,-1.68);
\node[text=atgreen] at (1.325,-2) {2\,160};
\foreach \xx/\lab in {2.45/0,3.35/8,4.25/2,12.6/5,13.5/2}{
 \filldraw[fill=atwarm,draw=atbrown] (\xx,-2.32) rectangle ++(.90,.64);
 \node[text=atbrown,font=\small\ttfamily] at (\xx+.45,-2) {\lab};}
\filldraw[fill=atlight,draw=atgreen] (5.15,-2.32) rectangle (12.6,-1.68);
\node[text=atgreen] at (8.875,-2) {87\,840 already counted};
\node[font=\footnotesize\ttfamily] at (3.8,-2.62) {319a5 + 0,8,2};
\node[font=\footnotesize\ttfamily] at (13.5,-2.62) {38b67 + 5,2};
\node[anchor=west,font=\footnotesize\bfseries] at (.32,-3.03) {After};
\fill[atgreen] (.2,-4.02) rectangle (14.4,-3.36);
\node[text=white,font=\small\bfseries] at (7.3,-3.69) {One gap of 93\,600 ranks \quad (+5\,760 counted)};
\node[anchor=west,font=\footnotesize] at (.18,-4.39) {261\,264\,240};
\node[anchor=east,font=\footnotesize] at (14.42,-4.39) {261\,357\,840 (excluded endpoint)};
\end{tikzpicture}
\end{center}

\noindent The long gap already counted. The short one fell below
the cutoff of 35\,280. Each numbered box gives the sixth letter to append to the five below it. The five boxes led to 333 distinct states after six pieces across the four boards. In 218 states a connected region had area indivisible by five. In the remaining 115, checking which placements could coexist left no way to cover every cell and use every piece. All three boundary tilings survived.

\medskip\noindent\textbf{Why the gain exceeds the new width.}
Now both gaps count together. The five blocks add
\(5\times720=3\,600\) new empty ranks and bring another 2\,160
into the sum. That makes \textbf{5\,760 ranks}, eight blocks'
worth. Testing the five additions separately against the same
starting point gives only 1\,440 in total.

\medskip\noindent\textbf{Three numbers answer different questions.}
For this order the verified lower bound reaches
\(79.7611431778\%\). Clearing all candidate stretches in the
same starting mask for this interval test would give a ceiling of \(80.687695\%\) for that
operation. Most of those exclusions remain hypothetical.
The exact minimum over alphabet orders published in 2.6.42
remains \(80.4431740520\%\). Appendix~AT of the Evidence Companion
gives the checks and the limits of the comparison.

\roomfor{7}
\pdfbookmark[0]{37. One block that always counts}{outline-sec-37}
\section*{37. One block that always counts}
\label{sec:au-reader}

\noindent How much of a gain survives when the letters move?
Keep \texttt{b746013} first and arrange \texttt{2, 5, 8, 9, a}
in any order. Two ways of choosing intervals led to 26 distinct
six-letter blocks proved empty. Together they add \textbf{at least
720 ranks} to the sum of the longest certified gaps in every one
of these 120 orders. One block explains the guarantee.

\medskip\noindent\textbf{Read the letters that are still available.}
After \texttt{406}, the next choices start with \texttt{b} and
\texttt{7}. The whole block \texttt{406b} is empty. Immediately
after it comes \texttt{4067b}. Its children start with \texttt{1},
already empty, and \texttt{3}, the new exclusion. Then come
the five letters we can rearrange. Among these five, only
\texttt{a} interrupts the empty stretch in the starting mask.

\begin{center}
\definecolor{auink}{HTML}{18394E}
\definecolor{ausea}{HTML}{07665F}
\definecolor{auice}{HTML}{DCF0EB}
\definecolor{auochre}{HTML}{88420C}
\definecolor{ausand}{HTML}{FCE3BF}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=auink]
\node[anchor=west,font=\small\bfseries] at (0,0) {The seven children of \texttt{4067b}};
\node[anchor=east,font=\footnotesize] at (14.65,0) {Each letter box spans 720 ranks};
\foreach \yy/\tailname/\gain/\cs/\stop in {0/a9258/720/{1,3,a,9,2,5,8}/2,2.16/852a9/{2\,880}/{1,3,8,5,2,a,9}/5}{
 \begin{scope}[yshift=-\yy cm]
 \node[anchor=west,font=\small] at (0,-.57) {Tail \texttt{\tailname}};
 \filldraw[fill=auice,draw=ausea] (.1,-1.5) rectangle (4.35,-.81);
 \node[text=ausea] at (2.225,-1.155) {Empty \texttt{406b}\quad $40\,320$};
 \foreach \cc [count=\i from 0] in \cs {
 \def\bgc{auice}\def\fgc{ausea}
 \ifnum\i=1 \def\bgc{ausand}\def\fgc{auochre}\fi
 \ifnum\i=\stop \def\bgc{auink}\def\fgc{white}\fi
 \filldraw[fill=\bgc,draw=auink,line width=.4pt] (4.35+\i*.99,-1.5) rectangle ++(.99,.69);
 \node[text=\fgc,font=\bfseries\ttfamily] at (4.845+\i*.99,-1.155) {\cc};
 }
 \draw[line width=1pt,auochre] (5.34,-1.60)--(5.34,-1.76)--(4.35+\stop*.99,-1.76)--(4.35+\stop*.99,-1.60);
 \node[anchor=east,font=\small\bfseries,text=auochre] at (14.6,-1.16) {$+\gain$ ranks};
 \end{scope}}
\foreach \xx/\col/\lab in {.1/auice/Already empty,4.72/ausand/New exclusion,9.18/auink/Retained block}{
 \filldraw[fill=\col,draw=auink] (\xx,-4.73) rectangle ++(.34,.34);
 \node[anchor=west,font=\footnotesize] at (\xx+.43,-4.56) {\lab};}
\node[anchor=west,font=\footnotesize] at (.02,-5.12) {The bracket marks the gain. The long block on the left is shortened for display.};
\end{tikzpicture}
\end{center}

\noindent\textbf{Why the bracket counts.}
The gap on the left already spans at least \(40\,320+720=41\,040\)
ranks. Counting gaps in ten groups of orders puts the cutoff
at or below 36\,000. The gap on the left therefore counts in full.
The short stretch before \texttt{a} used to count for nothing.
Excluding \texttt{4067b3} joins it to the long gap.

\medskip\noindent If \texttt{a} comes \(j\)-th in the tail, the
gain from this one exclusion is \(720j\). In the second row,
three old empty boxes join the new one, so four boxes count
for an extra 2\,880 ranks. In the first row
\texttt{a} comes first. Even all 26 exclusions together add only
720 there, so no larger gain holds throughout the class.

\medskip\noindent\textbf{A gain and a target are different.}
The lower bound reaches \(80\%\) in 27 of the 120 orders both
before and after the additions. Why the concentration is near
that scale remains open. Appendix~AU of the Evidence Companion
gives the certificate and its limits.

\roomfor{7}
\pdfbookmark[0]{38. Four extensions of the same guarantee}{outline-sec-38}
\section*{38. Four extensions of the same guarantee}
\label{sec:av-reader}

\noindent Start with the same map of empty ranks as in Section~37,
before either selection of blocks. Keep the first seven letters
\texttt{b746013} and rearrange \texttt{2589a}. In every one of the
120 orders, the 26 earlier exclusions and three more together add
\textbf{at least 2\,880 ranks} to the sum of the longest gaps.

\medskip\noindent\textbf{Why all three count.}
A gap longer than 36\,000 already counts in full. In each panel
below, the old gap \(L\) clears that cutoff even at its shortest
guaranteed length. The orange block extends the gap. A real tiling
earlier in the same two-letter sector keeps the gap from reaching
back into another panel.

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{center}
\definecolor{avink}{HTML}{18394E}
\definecolor{avsea}{HTML}{07665F}
\definecolor{avice}{HTML}{DCF0EB}
\definecolor{avochre}{HTML}{88420C}
\definecolor{avsand}{HTML}{FCE3BF}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=avink]
\foreach \xx/\yy/\id/\code/\guardcode/\ll/\endcode/\gg in {
0/0/A/4067b3/407196b58a32/{41\,040}/4067ba/{720j},
7.77/0/B/3407b6/34618b9a2570/{40\,320}/3407b1/720,
0/3.22/C/70346b/70126ba48953/{45\,360}/703461/720,
7.77/3.22/D/0a7436/0ab469128537/{56\,160}/0a7431/720}{
\begin{scope}[shift={(\xx,-\yy)}]
\draw[rounded corners=3pt,draw=avink!30,line width=.45pt] (0,0) rectangle (7.39,-2.97);
\node[anchor=west,font=\small\bfseries] at (.12,-.38) {\id\quad\texttt{\code}};
\node[anchor=east,text=avochre,font=\small\bfseries] at (7.25,-.38) {$+\gg$ ranks};
\fill[avink] (.28,-.99) circle (.085);
\node[anchor=west,font=\footnotesize] at (.43,-.99) {Earlier tiling \texttt{\guardcode}};
\filldraw[draw=avsea,fill=avice] (.23,-2.01) rectangle (3.08,-1.33);
\node[font=\small,text=avsea] at (1.655,-1.67) {$L\ge\ll$};
\filldraw[draw=avochre,fill=avsand] (3.08,-2.01) rectangle (5.24,-1.33);
\node[font=\small\ttfamily\bfseries,text=avochre] at (4.16,-1.67) {\code};
\fill[avink] (5.24,-2.01) rectangle (7.15,-1.33);
\node[font=\small\ttfamily,text=white] at (6.195,-1.67) {\endcode};
\def\firstpanel{A}
\ifx\id\firstpanel
\node[font=\footnotesize] at (3.69,-2.49) {Shown for $j=1$. Each extra box adds 720.};
\else
\node[font=\footnotesize] at (3.69,-2.49) {These two blocks stay adjacent in every order.};
\fi
\end{scope}}
\foreach \xx/\col/\lab in {.11/avice/Old gap,4.8/avsand/Excluded block,10.57/avink/Retained block}{
\filldraw[draw=avink,fill=\col] (\xx,-6.84) rectangle ++(.35,.35);
\node[anchor=west,font=\small] at (\xx+.47,-6.665) {\lab};}
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Four separate parts of the ring, drawn without
a common scale.} The dots identify earlier tilings, without locating
them on the strips. The 2\,880 minimum is attained and includes
the earlier 720. The count stays at 27/120 above \(80\%\).
The published minimum of \(80.4431740520\%\) in version 2.6.42
is unchanged.\par}
\end{minipage}\par\medskip

\medskip\noindent\textbf{How to read the first strip.}
Let \(j\) be the position of \texttt{a} in the five-letter tail.
In A, \(j-1\) already empty boxes lie between the orange block and
\texttt{4067ba}. They join the long gap, giving \(720j\) ranks.
In B, C and D the retained block always comes next. Each contributes
exactly 720 more. At the fixed quota \(q=14\,147/5\), the four strips
alone guarantee
\[
    720j+3\cdot720\ \ge\ 2\,880.
\]
\noindent For the tail \texttt{a9258}, the other exclusions add
nothing further. Appendix~AV of the Evidence Companion explains
why the strips cannot overlap and why the cutoff remains valid.

\roomfor{7}
\pdfbookmark[0]{39. When a swap costs two gains}{outline-sec-39}
\section*{39. When a swap costs two gains}
\label{sec:aw-neighbours}

\noindent Start with \texttt{b746013a9258} and swap two adjacent
letters. Four swaps stay inside the five-letter tail. The other
seven change the first seven letters, including the swap across
the boundary between \texttt{3} and \texttt{a}. What happens to
the three extra blocks from Section~38?

\medskip\noindent The same three blocks are empty in every order.
Each spans 720 ranks. Changing the alphabet moves a block relative
to the other empty stretches. That can change how much of its
length enters the sum of the longest gaps.

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{center}
\definecolor{awink}{HTML}{18394E}
\definecolor{awsea}{HTML}{06665E}
\definecolor{awice}{HTML}{DCF0EB}
\definecolor{awrust}{HTML}{8B410D}
\definecolor{awsand}{HTML}{FCE3BF}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=awink]
\fill[awsand!58,rounded corners=2pt] (5.99,-3.64) rectangle (7.71,.32);
\node[anchor=west,font=\small\bfseries] at (.04,0) {Swap};
\foreach \idx/\leftsymbolaw/\rightsymbolaw in {0/b/7,1/7/4,2/4/6,3/6/0,4/0/1,5/1/3,6/3/a}{
 \begin{scope}[shift={(3.33+1.76*\idx,0)}]
 \ifnum\idx=2\def\inkcol{awrust}\else\def\inkcol{awink}\fi
 \node[font=\small\bfseries,text=\inkcol] at (0,0) {\texttt{\leftsymbolaw}$\leftrightarrow$\texttt{\rightsymbolaw}};
 \foreach \awrownum in {1,2,3}{
  \def\bgc{awice}\def\fgc{awsea}\def\txtval{+720}
  \ifnum\idx=2\ifnum\awrownum>1\def\bgc{awsand}\def\fgc{awrust}\def\txtval{0}\fi\fi
  \fill[fill=\bgc,rounded corners=1.5pt] (-.815,-.79*\awrownum-.33) rectangle (.815,-.79*\awrownum+.33);
  \node[text=\fgc] at (0,-.79*\awrownum) {\txtval};
 }
 \node[font=\small\bfseries,text=\inkcol] at (0,-3.26) {\ifnum\idx=2 +720\else +2\,160\fi};
 \end{scope}
}
\foreach \n/\keyname in {1/3407b6,2/70346b,3/0a7436}{
 \node[anchor=west,font=\small\ttfamily] at (.04,-.79*\n) {\keyname};}
\draw[awink!45] (.14,-2.88)--(14.72,-2.88);
\node[anchor=west,font=\small\bfseries] at (.04,-3.26) {Together};
\draw[awrust,thick] (6.85,-3.65)--(6.85,-3.94);
\filldraw[fill=awsand!35,draw=awrust!45,rounded corners=3pt] (.14,-5.75) rectangle (14.72,-3.94);
\node[anchor=west,text=awrust,font=\small\bfseries] at (.34,-4.40) {Why two gains vanish};
\node[anchor=east,font=\small] at (14.48,-4.40) {Cutoff before and after the exclusions \(\mathbf{35\,280}\)};
\node at (3.78,-5.21) {\texttt{70346b}\quad $19\,440 \rightarrow 20\,160$};
\draw[awrust!35] (7.43,-4.89)--(7.43,-5.52);
\node at (11.07,-5.21) {\texttt{0a7436}\quad $20\,880 \rightarrow 21\,600$};
\end{tikzpicture}
\end{center}

\noindent{\small\textbf{All seven outside neighbours of one starting order.}
Each cell gives the gain in ranks from a single exclusion against
the same starting mask \(R\). The last row gives the gain with
all three exclusions in place. The columns cover this one
neighbourhood. They give no frequency estimate for other starting
orders.\par}
\end{minipage}\par\medskip

\medskip\noindent\textbf{What changes when 4 and 6 trade places?}
The gap just before \texttt{3407b6} is already 151\,200 ranks long.
Its extension counts in full. The other two gaps grow by the same
720 ranks each, but both still fall short of the cutoff. Their
right neighbours remain in place. The three extensions are
disjoint, and the cutoff itself stays fixed.

\medskip\noindent\textbf{Two starting points.}
Here we begin after the first 26 exclusions and measure just the
next three. Inside the original class of 120 orders, Section~38
begins before those 26 exclusions. Its four joins still guarantee
at least 2\,880 ranks in total. The published minimum of
\(80.4431740520\%\) in version 2.6.42 is unchanged.
Appendix~AW of the Evidence Companion gives all seven comparisons.

\roomfor{7}
\pdfbookmark[0]{40. One swap changes a whole family}{outline-sec-40}
\section*{40. One swap changes a whole family}
\label{sec:ax-pair}

\noindent The swap of \texttt{4} and \texttt{6} in Section~39 looked
exceptional. Does it still cost two gains when the last five
letters move? Keep the same three empty blocks and try every
arrangement of \texttt{2589a} after each of the two prefixes.
\textbf{The difference persists for every tail.}

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{center}
\definecolor{axink}{HTML}{18394E}
\definecolor{axsea}{HTML}{07665F}
\definecolor{axice}{HTML}{DCF0EB}
\definecolor{axrust}{HTML}{88420C}
\definecolor{axsand}{HTML}{FCE3BF}
\begin{tikzpicture}[x=1cm,y=1cm,text=axink,font=\small]
\node[anchor=west,font=\small\bfseries] at (.04,0) {Empty block};
\node[font=\large\ttfamily\bfseries] at (6.03,0) {b7{\color{axsea}46}013};
\node[font=\large\ttfamily\bfseries] at (11.96,0) {b7{\color{axrust}64}013};
\draw[->,thick,axink!65] (7.72,0)--(10.22,0);
\node[fill=white,inner sep=2pt,font=\footnotesize] at (8.94,0) {swap};
\foreach \y/\code/\leftfloor/\val in {1/3407b6/{40\,320}/{70\,560},2/70346b/{45\,360}/{30\,240},3/0a7436/{56\,160}/{33\,120}}{
 \begin{scope}[yshift=-\y cm]
 \node[anchor=west,font=\normalsize\ttfamily] at (.05,0) {\code};
 \fill[axice,rounded corners=2pt] (3.31,-.405) rectangle (8.75,.405);
 \node[anchor=west,text=axsea] at (3.47,0) {Before $\ge\leftfloor$};
 \node[anchor=east,text=axsea,font=\small\bfseries] at (8.58,0) {+720};
 \ifnum\y=1
 \fill[axice,rounded corners=2pt] (9.24,-.405) rectangle (14.68,.405);
 \node[anchor=west,text=axsea] at (9.4,0) {Before $\ge\val$};
 \node[anchor=east,text=axsea,font=\small\bfseries] at (14.51,0) {+720};
 \else
 \fill[axsand,rounded corners=2pt] (9.24,-.405) rectangle (14.68,.405);
 \node[anchor=west,text=axrust] at (9.4,0) {After $\le\val$};
 \node[anchor=east,text=axrust,font=\small\bfseries] at (14.51,0) {0};
 \fi
 \end{scope}}
\draw[axink!50] (.15,-3.61)--(14.68,-3.61);
\node[anchor=west,font=\small\bfseries] at (.04,-4.02) {Gain in ranks};
\node[text=axsea,font=\large\bfseries] at (6.03,-4.02) {+2\,160};
\node[text=axrust,font=\large\bfseries] at (11.96,-4.02) {+720};
\node[anchor=west] at (.04,-4.77) {Cutoff};
\node at (6.03,-4.77) {At most 36\,000};
\node at (11.96,-4.77) {33\,120 to 36\,000};
\node[anchor=west,font=\footnotesize] at (.04,-5.5) {Before and after give bounds on gap length before and after adding 720 ranks.};
\end{tikzpicture}
\end{center}

\noindent{\small\textbf{The same comparison in both columns.}
Each column covers 120 orders. The starting mask \(R\) already
includes the first 26 exclusions. The three additional exclusions
give \(Z\). The figures are gains in the sum of the longest gaps
at the fixed quota \(q=14\,147/5\).\par}
\end{minipage}\par\medskip

\medskip\noindent\textbf{Why the last two gains disappear.}
After the swap, the two shorter gaps end at or below the lower edge of
the cutoff window, even after extension. One can reach it exactly.
At that edge the gap contributes no excess over the cutoff.
The long gap already clears the upper edge before the extension,
so all 720 extra ranks count. This gain is the same at every
cutoff in the window. Appendix~AX shows why this also gives the
gain in the sum of the longest gaps.

\medskip\noindent\textbf{Where the earlier 2\,880 belongs.}
Section~38 starts one step earlier, at \(M\), before the first
26 exclusions. For \texttt{b746013}, one of those earlier joins
guarantees at least 720 ranks. Together with the three gains
above it guarantees at least 2\,880 from \(M\) to \(Z\).
The two columns compare only the last step. Neither column
estimates how often a gain survives outside these two families.

\medskip\noindent\textbf{What the external checks verified.}
The checker in \texttt{AV-offline-v1.zip} verified that the same three
blocks are empty on all four rectangles. This fact holds for both
columns. The alphabet determines where each block falls on the ring.

\smallskip\noindent For the right column, \texttt{AX-offline-v1.zip}
checked the 14,147 positive code witnesses, the three joins and the
cutoff bounds for all 120 tails. Appendix~AV explains the gain of
2,160 ranks on the left. Appendix~AX explains why only 720 count
on the right. Both arguments take the earlier empty blocks and
the finer cuts as given.

\roomfor{7}
\pdfbookmark[0]{41. Three families, the same three empty blocks}{outline-sec-41}
\section*{41. Three families, the same three empty blocks}
\label{sec:ay-three}

\noindent Now swap \texttt{0} and \texttt{1} in the second prefix of
Section~40. This changes the gap before \texttt{3407b6} again.
Will the extra 720 ranks still count? They do, for every arrangement
of the five remaining letters.

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{center}
\definecolor{ayblue}{HTML}{18394E}
\definecolor{aygreen}{HTML}{05635C}
\definecolor{aypale}{HTML}{DCF0EB}
\definecolor{ayamber}{HTML}{88420C}
\definecolor{aywarm}{HTML}{FCE3BF}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ayblue]
\node[anchor=west,font=\small\bfseries] at (0,0) {Prefix};
\node at (3.24,0) {Orders};
\node[font=\normalsize\ttfamily] at (5.46,0) {3407b6};
\node[font=\normalsize\ttfamily] at (8.14,0) {70346b};
\node[font=\normalsize\ttfamily] at (10.82,0) {0a7436};
\node[font=\small\bfseries] at (13.31,0) {Total};
\node at (14.94,0) {App.};
\draw[ayblue!45] (0,-.39)--(15.56,-.39);
\foreach \y/\head/\amt/\total/\app in {1/b746013/+720/{+2\,160}/AV,2/b764013/0/+720/AX,3/b764103/0/+720/AY}{
\begin{scope}[yshift=-\y cm]
\node[anchor=west,font=\normalsize\ttfamily] at (0,0) {\head};
\node at (3.24,0) {120};
\fill[aypale,rounded corners=2pt] (4.21,-.394) rectangle (6.71,.394);
\node[aygreen,font=\normalsize\bfseries] at (5.46,0) {\(+720\)};
\foreach \x in {8.14,10.82}{
\ifnum\y=1
\fill[aypale,rounded corners=2pt] (\x-1.25,-.394) rectangle (\x+1.25,.394);
\node[aygreen,font=\normalsize] at (\x,0) {\(\amt\)};
\else
\fill[aywarm,rounded corners=2pt] (\x-1.25,-.394) rectangle (\x+1.25,.394);
\node[ayamber,font=\normalsize] at (\x,0) {\(\amt\)};
\fi}
\node[font=\large\bfseries] at (13.31,0) {\total};
\node at (14.94,0) {\app};
\end{scope}}
\draw[ayblue!45] (0,-3.6)--(15.56,-3.6);
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Gain in the sum of the longest gaps, in ranks.}
Each row covers every permutation of \texttt{2589a} after the prefix
shown. Each column in the middle gives the contribution of one
720-rank block. The three extensions are disjoint. All rows use the
same starting mask \(R\), the same final mask \(Z\) and the same
quota \(q=14\,147/5\).\par}
\end{minipage}\par\medskip

\medskip\noindent\textbf{A different neighbour can leave the gain unchanged.}
For the third family the gap immediately before \texttt{3407b6}
ranges from \(40\,320\) to \(158\,400\) ranks. Even its shortest
length clears the upper cutoff bound of \(36\,000\). Its extension
therefore contributes all 720 ranks. The other two gaps reach at most
\(30\,240\) and \(33\,120\) after extension. Neither exceeds the
lower cutoff bound of \(33\,120\).

\medskip\noindent\textbf{What happens at the boundary?}
With the tail \texttt{5829a}, the gap before \texttt{0a7436} grows
from \(32\,400\) to \(33\,120\). One more gap now reaches the lower
bound. At that very cutoff its excess is still zero. This explains
why the count can rise while the total gain stays the same.

\medskip\noindent\textbf{What the comparison covers.}
The first two rows carry forward the results of Appendices AV and AX.
Appendix AY adds the third family, including two earlier pilot cases.
Together the rows cover 360 distinct orders. They measure a change in
a lower bound. They do not establish that every order reaches \(80\%\)
or explain the scale of the published minimum.

\medskip\noindent\textbf{What a reader can check.}
AV verifies that the three blocks are empty. For the third row,
an independent program rebuilt the gap counts from the two masks
for all 120 orders, including both pilot cases. Only then did it
compare them with the saved results. Every row and all ten group
bounds matched.

\medskip\noindent With the external \texttt{AY-offline-v1.zip} unpacked in its own
folder, run \texttt{python -I -B -S verify.py} there. Appendix AY
gives the archive fingerprint and the method. This check assumes
the earlier exclusions in \(R\), the finer P7 and P8 cuts and the
witnesses supporting the quota.

\roomfor{7}
\pdfbookmark[0]{42. Which gap gets the empty space?}{outline-sec-42}
\section*{42. Which gap gets the empty space?}\label{release:r-shifts}
\noindent For one alphabet chosen in advance, \texttt{746b03a92815},
the longest fifth of the gaps covers \(80.69\%\) of the circle.
Can the share fall below \(80\%\) if every five-letter block keeps
exactly the same amount of empty space?

\medskip\noindent Each five-letter block has seven slots of 720 ranks.
Slide its entire pattern of codes by whole slots, keeping it inside
the block. Every distance within the pattern stays the same. Moving
the pattern one slot to the right adds 720 ranks to the gap on the
left and takes 720 from the gap on the right.
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.02cm,y=1cm,font=\small]
\definecolor{deepAZ}{RGB}{18,77,96}
\definecolor{lightAZ}{RGB}{208,237,231}
\definecolor{sandAZ}{RGB}{255,231,194}
\node[font=\small\bfseries,text=deepAZ] at (3.5,1.05) {One five-letter block};
\node[font=\small\bfseries] at (-1.7,1.05) {Long gap};
\node[font=\small\bfseries] at (8.7,1.05) {Short gap};
\foreach \yy/\off/\lt/\rt in {0/1/{\(g\)}/{\(h\)},-1.35/2/{\(g+720\)}/{\(h-720\)}}{
\fill[lightAZ] (-2.85,\yy) rectangle (\off,\yy+.64);
\fill[sandAZ] (\off+3,\yy) rectangle (9.85,\yy+.64);
\fill[deepAZ] (\off,\yy) rectangle (\off+3,\yy+.64);
\foreach \i in {0,...,7} {\draw[white,line width=1.1pt] (\i,\yy)--(\i,\yy+.64);}
\draw[deepAZ] (0,\yy) rectangle (7,\yy+.64);
\foreach \dx in {.2,.44,1.23,2.83} {\fill[white] (\off+\dx,\yy+.32) circle (1.8pt);}
\node at (-1.7,\yy+.32) {\lt};
\node at (8.7,\yy+.32) {\rt};
}
\draw[->,very thick,deepAZ] (2.4,-.36)--(3.4,-.36);
\node[right,text=deepAZ,font=\footnotesize] at (3.48,-.36) {one slot};
\end{tikzpicture}

{\footnotesize White dots represent codes. The two outer gaps are schematic.}
\end{minipage}\end{center}
\noindent\textbf{Where a shift counts.}
We found 2,464 blocks with room to move between a gap guaranteed
to count in full and one guaranteed to contribute nothing.
In \(L\) we gave the spare room to the short gap. In \(H\) we gave
it to the long one. All other blocks stayed put.
The sum \(T\) includes the 2,830 longest gaps and three fifths of
the next one. Multiplying by five gives an exact integer.

\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lrr@{}}
\hline
Arrangement & Exact \(5T\) & Share of the circle\\ \hline
\(L\), space to short gaps & \(1\,907\,866\,269\) & \(79.6601209265\%\)\\
Original & \(1\,932\,551\,469\) & \(80.6908147697\%\)\\
\(H\), space to long gaps & \(1\,956\,286\,269\) & \(81.6818260732\%\)\\
Control, either extreme & \(1\,932\,551\,469\) & \(80.6908147697\%\)\\ \hline
\end{tabular}
\end{center}

\noindent The difference between \(H\) and \(L\) is \(9\,684\,000\) ranks,
or \textbf{2.0217051467 percentage points}. In the separate control,
3,787 blocks between two short gaps had even more room to move.
Neither extreme changed the longest fifth.

\medskip\noindent\textbf{Scope.}
All cases use 14,153 codes and the same fractional quota \(14\,153/5\).
These synthetic shifts need not give legal tilings. Appendix AZ proves
the effect of the shifts for this one alphabet. Why the geometric
minimum lies near \(80\%\) remains open.

\medskip\noindent\textbf{Inputs for the comparison.}
The checker requires the separate \texttt{AZ-portable-v1.zip}. The historical list comes
from \href{https://doi.org/10.5281/zenodo.25304024}{DOI 10.5281/zenodo.25304024}.
The original audit used this path.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Historical archive & \texttt{Pentomino\_Pareto\_2.6.41-Verification.zip}\\
Open inside it & \texttt{Audit-v171-review.zip}\\
Extract & \texttt{reference/verified-positive.txt}
\end{tabular}
\end{center}
\noindent Place the unchanged list beside the checker. Run\par
\noindent\texttt{python -I -B -S verify\_az.py verified-positive.txt}\par
\noindent Compare the output with \texttt{expected.json}.
The independent check reproduced all five sums for this alphabet.
Appendix AZ gives the method and file hashes.

\roomfor{7}
\pdfbookmark[0]{43. What the first six placements can rule out}{outline-sec-43}
\section*{43. What the first six placements can rule out}\label{book:43}

Place the pieces in first-appearance order, starting each piece at the
first uncovered cell. Stop as soon as six pieces have been placed. If
the remaining cells are ignored, the four boards together allow
\(558\,956\) of the \(665\,280\) possible six-letter starts. In particular,
\(106\,324\) starts can already be ruled out without solving a single
completion problem.

Is that enough to force Pareto \(80/20\)? Not from the set of allowed
starts alone.

\medskip\noindent\textbf{How far can the count alone take us?}
Each allowed start leaves \(720\) ways to order the last six letters.
Imagine numbering all \(402{,}448{,}320\) allowed ranks around the
circle. Take \(14{,}153\) points as evenly spaced as possible in
this list. Consecutive points are at least \(28{,}435\) rank steps
apart, even across the join. Counting the longer steps too, the
largest fifth of the gaps covers at most
\[
  \frac{785{,}221{,}108}{2{,}395{,}008{,}000}<33\%.
\]
This construction works for every alphabet order. It uses only the
permission to choose ranks within the allowed starts. It gives no
tilings for the chosen points.

Does a counterexample survive the component-area test as well?
A separate construction answers that question.
 For the alphabet \texttt{746b03a92518}, a set of
\(14\,153\) synthetic ranks uses only allowed starts, but its longest
fifth of gaps covers just \(77.6877903122\%\) of the circle. It even
survives the stronger requirement that every connected component of
the uncovered board have a multiple of five cells. The synthetic
ranks are not claimed to come from completed tilings.

Appendix~BA of the Evidence Companion gives the counts, the exact
gap sum and the comparison with the component-area test. The
\(80.4431740520\%\) minimum for the actual tiling codes is unchanged.
A next question is whether the shapes and available types of pieces,
rather than just the component sizes, account for the missing
restrictions.

\roomfor{7}
\pdfbookmark[1]{What does a neighbouring exclusion buy?}{rworking-paired}
\medskip\noindent\textbf{What does a neighbouring exclusion buy?}
A six-letter start occupies one slot of \(720\) ranks. Two different
starts using exactly the same six pieces are at least seven slots
apart on the circle. To extend a run by one adjacent slot, we must
therefore change the set of pieces.

In the order \texttt{746b03a92518}, we chose twelve five-letter
starts. For each we tested a neighbour of a known exclusion and
a more distant alternative. All twelve candidates on each side
were ruled out by the same local tests. Their positions made a
difference when we could count only \(277\) runs.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
Exclusions used & Slots counted & \(5T_q\) bound\\
\hline
Original list & 277 & \(383{,}777{,}747\)\\
With twelve neighbours & 289 & \(383{,}820{,}947\)\\
With twelve controls & 277 & \(383{,}777{,}747\)
\end{tabular}
\end{center}
Here \(q=14{,}147/5\). Each neighbour lengthened a run.
The controls created isolated slots. The gain of \(43{,}200\) in
the numerator concerns this certificate alone. The panel gives
no evidence of a higher rejection rate for neighbours. The exact
minimum for the tiling codes is unchanged.
Appendix~BA of the Evidence Companion gives the separation proof
and explains why the budget is \(277\) runs.

\roomfor{7}
\pdfbookmark[0]{44. Seven cells that the remaining pieces cannot cover}{outline-sec-44}
\section*{44. Seven cells that the remaining pieces cannot cover}
A piece can fit on the board, and every triple of remaining
pieces can have mutually compatible placements, without all six
remaining pieces being able to cover the board together.

On a particular \(5\times12\) partial board with prefix
\texttt{582167}, choose the free upper-right cell. Seven free cells
are within four steps of it along uncovered cells. The only remaining
piece that can cover the chosen cell is type \texttt{0}. Its placement
would fill five of the seven cells. Of the other five pieces, only
\texttt{4} can fill just one of the seven; every other nonzero
contribution uses at least three. The required contribution of two
is impossible, even without asking for the proposed placements to
be disjoint.

Of a targeted panel of 19 partial boards for this prefix, 12
passed both earlier archive tests (SUPPORT and TRIPLE) but failed
the new distance-profile test. That shows something the earlier
tests miss on these states. It does not rule out the prefix: other
partial boards for \texttt{582167} remain. See Appendix~BB of the
Evidence Companion for the board and exact placement counts.

\roomfor{7}
\pdfbookmark[0]{45. Where the profile test transfers}{outline-sec-45}
\section*{45. Where the profile test transfers}
In a small panel fixed before measuring the new test, we checked
one previously surviving partial board for each of 16 distinct
six-letter prefixes. The profile test rejected six partial boards:
two on \(3\times20\) and four on \(4\times15\). Three of the rejected
boards had just one connected free region. Thus the test can add
information even when all the remaining pieces must go into a
single region.

For one of those prefixes, \texttt{67215a}, we then checked
\emph{every} legal entrance on all four rectangles. The 728 paths
give 724 distinct partial boards, counting each board separately.
The earlier checks left 20. The profile test ruled out 11 more
and left nine. On \(6\times10\), it ruled out none of the five states
left by the earlier checks.

The first comparison is about transfer between single entrances;
the second is exhaustive for one chosen prefix. Neither establishes
how often the test helps across the corpus. The nine survivors mean
we cannot ban \texttt{67215a} by this route. Appendix~BC of the
Evidence Companion gives the full counts.

\roomfor{7}
\pdfbookmark[0]{46. Two roots close a six-letter prefix}{outline-sec-46}
\section*{46. Two roots close a six-letter prefix}

The nine partial boards left for \texttt{67215a} each pass all
single-root profiles. A completion would need to satisfy the
distance counts for two chosen roots \emph{using the same placements}.
So we group the free cells by both distances at once, capping the
distances to keep the number of groups small. In each of the nine
states, at least one pair of roots gives group counts that the
remaining pieces cannot supply.

This rules out the entire prefix on the four boards, without
searching for a completion. For the last state in Appendix~BD of the
Evidence Companion, only three of 435 pairs can see the contradiction,
even though all 30 single-root tests pass. That is a concrete
separation between the two tests on a genuine partial board.

The prefix was already known to be absent from the complete corpus.
The new result is a different proof of its absence. Its \(720\)-rank
block is not counted a second time, and the exact Pareto minimum
does not change.

\roomfor{7}
\pdfbookmark[0]{47. A third root finds what every pair misses}{outline-sec-47}
\section*{47. A third root finds what every pair misses}
We fixed two more prefixes from the transfer panel and checked all
their legal entrances on the four rectangles. The paired test
closed \texttt{508369}, ruling out all six states left by single-root
profiles. For \texttt{a53674}, the paired test ruled out eight of nine.
Its last state, on \(6\times10\), passed all \(435\) pairs.

For that last state, three roots together do what no pair could.
The joint partition has 16 groups, and the six remaining pieces
cannot match its group sizes. Dropping \emph{any one} of the three
distance coordinates makes the counts compatible again. In the
simpler tests, the placements which satisfy one set of counts need
not satisfy the others. The joint test requires the same placements
to satisfy all three.

This closes \texttt{a53674} without looking for a completed tiling.
The two prefixes were already known to be absent, so these results
add alternative proofs, not new empty ranks. Appendix~BE of the
Evidence Companion gives the full state counts and the exact
comparison of the joint test with its three projections.

\roomfor{7}
\pdfbookmark[0]{48. How 59 exclusions extend 39 gaps}{outline-sec-48}
\section*{48. How 59 exclusions extend 39 gaps}\label{rev:six}

Fix the alphabet \texttt{746b03a92518}. Suppose we know which \(8{,}850\)
five-letter blocks contain codes, but only that there are \emph{at least}
\(14{,}147\) distinct codes. We can safely count the longest \(2{,}829\)
gaps and two fifths of the next. With this smaller quota, the \(15{,}577\)
exclusions in Appendix~Q guarantee about \(79.99121\%\) of the circle.

An excluded sixth letter removes a block of \(6!=720\) possible ranks.
At the edge of an occupied five-letter block, this can push the nearest
possible code farther from its neighbour. The same gap can grow at both
ends. We found 59 previously verified exclusions that extend just 39 gaps.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{bfblue}{HTML}{254866}
\definecolor{bfgreen}{HTML}{09766B}
\foreach \yy/\lbl/\res in {1.05/{20 gaps}/{36,721},0/{19 gaps}/{36,001}}{
  \node[anchor=east] at (2.05,\yy) {\lbl};
  \fill[bfblue] (3.55,\yy-.26) rectangle (9.45,\yy+.26);
  \node[white] at (6.5,\yy) {35,281};
  \fill[bfgreen] (2.25,\yy-.26) rectangle (3.51,\yy+.26);
  \node[white] at (2.88,\yy) {+720};
  \node[anchor=west,bfblue] at (11,\yy) {\(\longrightarrow\)\enspace\textbf{\res}};
}
\fill[bfgreen] (9.49,.79) rectangle (10.75,1.31);
\node[white] at (10.12,1.05) {+720};
\end{tikzpicture}

{\footnotesize Guaranteed gap lengths in ranks. The extensions are enlarged for clarity.}
\end{minipage}\end{center}

Why do all 59 extensions count? Only \(2{,}787\) gaps were strictly
longer than \(35{,}281\). The quota had room for \(42.4\) more at that
length. All 39 extended gaps fit, so the gain is exactly
\(59\times720=42{,}480\) ranks. The resulting guarantee is
\[
  \frac{1\,916\,008\,307}{2\,395\,008\,000}>80\% .
\]
The margin is \(381.4\) ranks. Appendix~BF gives the list and explains
why adding up individual gains can fail when more gaps compete for the
same places. This is a sufficient list for one order. Its construction
uses the occupied five-letter blocks as an input.

\roomfor{7}
\pdfbookmark[0]{49. When one exclusion moves an edge twice as far}{outline-sec-49}
\section*{49. When one exclusion moves an edge twice as far}\label{rev:seven}

How many more six-letter blocks must we rule out to force \(80\%\)?
Keep the occupied five-letter blocks, the Edge15577 exclusions and
the lower count of \(14{,}147\) codes from \hyperref[rev:six]{Section~48}.
In the \emph{rank model} we may remove any whole slot as long as each
occupied block keeps at least one. A \emph{geometric certificate} must
also show why no tiling on any of the four boards can use a removed slot.

For \texttt{746b03a92518}, the model needs exactly \textbf{59} more
exclusions. The allowed slots in each block are consecutive. Each
removal can add at most 720 ranks on average, even when several
removals expose an edge together. With 58 removals we would still
be short by \(338.6\) ranks. The 59 in Section~48 are all certified.

We tested the same list after each of the eleven possible adjacent
swaps. Only the exchange of \texttt{6} and \texttt{b} brings the
guarantee above \(80\%\). In the resulting order \texttt{74b603a92518},
an old exclusion can sit between two allowed slots.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{bgink}{HTML}{244867}
\definecolor{bgteal}{HTML}{006F64}
\definecolor{bgmuted}{HTML}{DFE7ED}
\definecolor{bgamber}{HTML}{994515}
\node[anchor=east,bgink] at (2.55,1.68) {\texttt{80715}};
\foreach \pos/\letter in {2.8/4,5.8/b,8.8/6}{
 \node[bgink] at (\pos+1.47,1.68) {\texttt{\letter}};
}
\foreach \y/\lab in {1/Before,0/After}{
 \node[anchor=east] at (2.55,\y) {\lab};
 \fill[bgmuted] (5.8,\y-.34) rectangle (8.74,\y+.34);
 \node[bgink] at (7.27,\y) {already empty};
 \fill[bgteal] (8.8,\y-.34) rectangle (11.74,\y+.34);
 \node[white] at (10.27,\y) {allowed};
}
\fill[bgteal] (2.8,.66) rectangle (5.74,1.34);
\node[white] at (4.27,1) {allowed};
\fill[bgamber] (2.8,-.34) rectangle (5.74,.34);
\node[white] at (4.27,0) {newly excluded};
\draw[bgink,thick,->] (2.8,-.65) -- (8.8,-.65);
\draw[bgink,thick] (2.8,-.49) -- (2.8,-.81);
\node[bgink] at (5.8,-1.02) {first allowed rank moves by \(2\times720\)};
\end{tikzpicture}

{\footnotesize The first three slots of \texttt{80715}, in rank order.
The new exclusion is \texttt{807154}.}
\end{minipage}\end{center}

\noindent\textbf{What the model permits.}
For this neighbour, \textbf{24} removals are necessary and sufficient.
Our 24 each move an edge by \(1{,}440\) ranks. Every one of those
slots contains a known code, so this construction cannot describe
the actual geometry.

\medskip\noindent\textbf{What the geometry supports.}
A different list of \textbf{46} verified exclusions suffices. One
gives the double step above and 45 give ordinary steps. The gain is
\(33{,}840\) ranks. Appendix~BG gives the two lists and the full
panel. Whether fewer verified exclusions suffice remains open.

\roomfor{7}
\pdfbookmark[0]{50. What one extra block changes}{outline-sec-50}
\section*{50. What one extra block changes}\label{rev:eight}

Section~48 used the exact list of 8,850 occupied five-letter blocks.
What if we knew only that these blocks were occupied and allowed one
more? Keep the order \texttt{746b03a92518}, all \(15{,}577+59\)
exclusions and exactly \(14{,}147\) distinct ranks.

Move rank \(758{,}161\) to \(15{,}120\), the first rank of
\texttt{746b9}. Its old neighbours are one step away on either side,
so the old block stays occupied. At the new position the gap through
rank zero splits in two.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{bhi}{HTML}{244867}
\definecolor{bht}{HTML}{006F64}
\definecolor{bha}{HTML}{984315}
\node[anchor=east] at (1.7,1.1) {Before};
\node[anchor=east] at (1.7,.28) {After};
\fill[bhi] (1.9,.8) rectangle (12,1.4);
\fill[bha] (1.9,-.02) rectangle (5,.58);
\fill[bht] (5.04,-.02) rectangle (12,.58);
\node[white] at (6.95,1.1) {779,041};
\node[white] at (3.45,.28) {36,001};
\node[white] at (8.52,.28) {743,040};
\draw[bha,thick,<-] (5.02,-.06) -- (5.02,-.45)
 node[below] {new rank \(15{,}120\)};
\node[bhi,anchor=west] at (1.9,1.72) {\(478{,}980{,}719\)};
\node[bhi,anchor=east] at (12,1.72) {\(758{,}160\)};
\node[anchor=east,font=\footnotesize] at (12,-.58) {Schematic lengths};
\end{tikzpicture}
\end{minipage}\end{center}

Both parts exceed the cutoff of \(35{,}281\). They keep their combined
length but take up one more place in the longest fifth. That displaces
one cutoff length. The share falls from \(80.0000796240\%\) to
\(\mathbf{79.9927140953\%}\). This is a synthetic set of ranks.
The first six placements of the new word are possible. We did not
check six placements for every other rank.

\medskip\noindent\textbf{How geometry rules out an extra block.}
A separate example from the panel starts with \texttt{a6}.
Only one arrangement of these two pieces fits the reading order.
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\definecolor{bhi}{HTML}{244867}
\definecolor{bht}{HTML}{006F64}
\definecolor{bha}{HTML}{984315}
\foreach \x/\y in {0/2,1/2,1/1,1/0,2/0}{
 \fill[bht] (\x,\y) rectangle ++(1,1);
 \node[white] at (\x+.5,\y+.5) {\texttt{a}};}
\foreach \x/\y in {2/2,3/2,4/2,3/1,3/0}{
 \fill[bhi] (\x,\y) rectangle ++(1,1);
 \node[white] at (\x+.5,\y+.5) {\texttt{6}};}
\fill[bha!13] (2,1) rectangle (3,2);
\draw[step=.62cm,gray!65,thin] (0,0) grid (6,3);
\draw[bha,thick] (2.21,1.21)--(2.79,1.79) (2.21,1.79)--(2.79,1.21);
\node[anchor=west,align=left,text width=8cm] at (6.65,1.5) {
The cross marks row 2, column 3. All four neighbours
are occupied. No connected piece of five cells can cover it.
This rules out every continuation of \texttt{a6}, including
\texttt{a6054}.};
\end{tikzpicture}
\end{minipage}\end{center}

For \texttt{746b9}, three of five states fail the area test.
In each of the other two, count cells by their distances from two
chosen cells. The seven remaining pieces can match either distance
count separately, but no sum matches the joint counts.
Appendix~BH gives the certificates. In a separate panel, the first
checks excluded three of four high-risk blocks. The 29 states still
open at that stage were all excluded later, giving four out of four
(\hyperref[rev:nine]{Section~51}).

\clearpage
\pdfbookmark[1]{Two forced placements of the only L}{rworking-doubleL}
\medskip\noindent\textbf{One piece would have to be used twice.}
The first five pieces in the order \texttt{746b9} can be placed
in one way on \(3\times20\), two on \(4\times15\), two on
\(5\times12\) and none on \(6\times10\). None of the five
positions can be completed. One of the two \(5\times12\)
positions gives a particularly short explanation.

\par\medskip\noindent\begin{minipage}{\linewidth}
\par\begingroup
\definecolor{LLused}{HTML}{BBC0C4}
\definecolor{LLgrid}{HTML}{505B63}
\definecolor{LLink}{HTML}{192630}
\definecolor{LLten}{HTML}{153F64}
\definecolor{LLtenbg}{HTML}{E1EFF8}
\definecolor{LLthirtysix}{HTML}{843B18}
\definecolor{LLthirtysixbg}{HTML}{FFF0DB}
\newcommand{\LLrising}{%
  \fill[LLtenbg] (0,0) rectangle (1,1);
  \draw[LLten,line width=.65pt]
    (0,.75)--(.25,1) (0,.5)--(.5,1) (0,.25)--(.75,1) (0,0)--(1,1)
    (.25,0)--(1,.75) (.5,0)--(1,.5) (.75,0)--(1,.25);}
\newcommand{\LLfalling}{%
  \fill[LLthirtysixbg] (0,0) rectangle (1,1);
  \draw[LLthirtysix,line width=.65pt]
    (0,.25)--(.25,0) (0,.5)--(.5,0) (0,.75)--(.75,0) (0,1)--(1,0)
    (.25,1)--(1,.25) (.5,1)--(1,.5) (.75,1)--(1,.75);}
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=.07125\linewidth,y=.07125\linewidth,line join=round,
  LLmark/.style={circle,draw=white,line width=1pt,text=white,
    font=\sffamily\bfseries\small,minimum size=8mm,inner sep=0pt},
  LLkey/.style={anchor=west,inner sep=0pt,font=\sffamily\small,text=LLink}]
  \fill[white] (0,0) rectangle (12,5);
  \foreach \cx/\cy in {0/4,1/4,2/4,3/4,4/4,5/4,6/4,7/4,8/4,9/4,
    0/3,1/3,3/3,5/3,6/3,7/3,8/3,9/3,10/3,0/2,1/2,5/2,7/2,10/2,1/1}{
    \fill[LLused] (\cx,\cy) rectangle ++(1,1);
  }
  \foreach \cx/\cy in {10/4,11/4,11/3,11/2,11/1}{
    \begin{scope}[shift={(\cx,\cy)}]\LLrising\end{scope}
  }
  \foreach \cx/\cy in {0/1,0/0,1/0,2/0,3/0}{
    \begin{scope}[shift={(\cx,\cy)}]\LLfalling\end{scope}
  }
  \foreach \cx in {1,...,11}{\draw[LLgrid,line width=.55pt] (\cx,0)--(\cx,5);}
  \foreach \cy in {1,...,4}{\draw[LLgrid,line width=.55pt] (0,\cy)--(12,\cy);}
  \draw[LLink,line width=1.2pt] (0,0) rectangle (12,5);
  \draw[LLten,line width=1.8pt] (10,5)--(12,5)--(12,1)--(11,1)--(11,4)--(10,4)--cycle;
  \draw[LLthirtysix,line width=1.8pt] (0,2)--(1,2)--(1,1)--(4,1)--(4,0)--(0,0)--cycle;
  \node[LLmark,fill=LLten] at (10.5,4.5) {10};
  \node[LLmark,fill=LLthirtysix] at (0.5,1.5) {36};
  \filldraw[fill=LLused,draw=LLgrid] (0,-.8) rectangle (.46,-.34);
  \node[LLkey] at (.64,-.57) {Occupied};
  \filldraw[fill=white,draw=LLgrid] (3,-.8) rectangle (3.46,-.34);
  \node[LLkey] at (3.64,-.57) {Free};
  \begin{scope}[shift={(5.25,-.8)},scale=.46]
    \LLrising
    \draw[LLten,line width=.8pt] (0,0) rectangle (1,1);
  \end{scope}
  \node[LLkey] at (5.89,-.57) {L for cell 10};
  \begin{scope}[shift={(8.85,-.8)},scale=.46]
    \LLfalling
    \draw[LLthirtysix,line width=.8pt] (0,0) rectangle (1,1);
  \end{scope}
  \node[LLkey] at (9.49,-.57) {L for cell 36};
\end{tikzpicture}%
}\par\nobreak\smallskip
\endgroup
\smallskip\noindent{\small
On the \(5\times12\) board, number the cells from zero in row-major
order. Cell \(10\) forces one placement of the L pentomino and
cell \(36\) forces another. The two placements are disjoint,
but both require the same unique L.}
\end{minipage}\par\medskip

\smallskip\noindent
Appendix~BH.2 of the Evidence Companion lists all five residual
boards and explains why the fifth piece cannot be placed on
\(6\times10\).

\roomfor{7}
\pdfbookmark[0]{51. Which insertions can break the bound?}{outline-sec-51}
\section*{51. Which insertions can break the bound?}\label{rev:nine}

A five-letter start can fit the board and still leave no way to use
the remaining pieces. In one state of \texttt{41697} on the
\(5\times12\) board, every free cell initially had a possible cover.
We removed placements that left a required cell or piece without
a compatible choice. After four rounds, the free cell in row 2,
column 6 had lost every cover. The same test ruled out all 29
pending states of \texttt{41697}. This closes the fourth high-risk
block in the first panel.

\medskip\noindent\textbf{Where would one extra rank matter?}
Return to the synthetic example in Section~50. Keep its exact list of
8,850 occupied blocks, its exclusions and its order. Remove rank
\(758{,}161\) as before and insert one rank in a new block.
The original margin over \(80\%\) is only \(381.4\) ranks of the
longest fifth. The cutoff stays at \(35{,}281\).
For the share to fall below \(80\%\), the gap must be at least
\(\mathbf{35{,}663}\) ranks long and the insertion must be
\textbf{at least 382 ranks from each end}.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{biink}{HTML}{244867}
\definecolor{bihot}{HTML}{984315}
\definecolor{bilight}{HTML}{DFE7ED}
\fill[bilight] (0,0) rectangle (12,.72);
\fill[bihot] (2.2,0) rectangle (9.8,.72);
\node[white] at (6,.36) {Insertion takes the share below \(80\%\)};
\foreach \x/\lab in {0/a,2.2/{a+382},9.8/{b-382},12/b}{
 \draw[biink,thick] (\x,-.1)--(\x,.82);
 \node[biink,above] at (\x,.85) {\(\lab\)};}
\node[biink] at (1.1,.36) {near end};
\node[biink] at (10.9,.36) {near end};
\node[font=\footnotesize] at (6,-.45)
 {Gap from \(a\) to \(b\). Both inner boundaries count. End regions enlarged.};
\end{tikzpicture}
\end{minipage}\end{center}

\noindent A block is at risk if it contains even one such insertion.
We counted starts outside the observed list, first requiring five
legal placements, then six for the inserted rank alone.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
Requirement & Eligible blocks & At risk & At risk at every allowed rank\\\hline
Five placements & 71,281 & 58,889 & 57,873\\
Six placements & 71,275 & 58,886 & 57,870
\end{tabular}
\end{center}

\noindent\textbf{A second panel.}
From each quarter of the rank circle we picked one block permitting
the largest loss and one permitting a smaller loss. None reused a
gap or two-letter start from the first panel.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
Quarter & I & II & III & IV\\\hline
Loss \(35{,}281\)& \texttt{71892}&\texttt{364a0}&\texttt{98402}&\texttt{82975}\\
Smaller loss &\texttt{6841b}&\texttt{35b68}&\texttt{915b2}&\texttt{18b3a}
\end{tabular}
\end{center}
All eight were excluded. Local tests settled 535 of 537 states.
Two paired distance profiles settled the last two, both under
\texttt{82975}. Appendix~BI gives the proof and selection rule.
The two panels do not establish a rate for all 58,886 blocks.

\roomfor{7}
\pdfbookmark[0]{52. When is a whole gap protected?}{outline-sec-52}
\section*{52. When is a whole gap protected?}\label{rev:ten}

One unresolved start can keep a whole gap in doubt. In the first
gap below, the initial checks ruled out 15 of the 16 five-letter
starts that could put the share below \(80\%\). The last start,
\texttt{68a07}, still had one possible arrangement of the first
five pieces on a \(6\times10\) board.

We sorted the 35 free cells into 12 groups by their distances from
three cells. Each placement of a remaining piece contributes a count
to each group. Three of the pieces gave 86 possible count vectors.
The other four left 190 possible demands for those three pieces.
No vector met a demand. That ruled out the last arrangement and
protected all \textbf{79,920} positions at risk in this gap.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{bjink}{HTML}{214963}
\definecolor{bjopen}{HTML}{994218}
\definecolor{bjdone}{HTML}{006B64}
\node[anchor=west,bjink] at (0,0) {Gap};
\node[bjink] at (4.38,0) {First checks};
\node[bjink] at (8.45,0) {After profiles};
\node[anchor=east,bjink] at (12.8,0) {Positions protected};
\foreach \s/\y/\n/\total in {I/1/15/{79,920},II/2/14/{80,259},III/3/10/{80,640},IV/4/15/{79,920}}{
 \node[anchor=west] at (0,-.59*\y) {\s};
 \foreach \i in {1,...,16}{
  \ifnum\i>\n
    \draw[bjopen,thick] ({1.1+.33*\i},-.59*\y) circle (.112);
  \else
    \fill[bjdone] ({1.1+.33*\i},-.59*\y) circle (.112);
  \fi
 }
 \node[anchor=west,bjink] at (6.7,-.59*\y) {\(\n/16\)};
 \node[bjdone] at (8.55,-.59*\y) {\(16/16\)};
 \node[anchor=east] at (12.8,-.59*\y) {\total};
}
\draw[bjink] (0,-2.73)--(12.8,-2.73);
\node[anchor=west] at (0,-3.08) {\textbf{Prefixes excluded}};
\node at (5.3,-3.08) {\(\mathbf{54/64}\)};
\node at (8.55,-3.08) {\(\mathbf{64/64}\)};
\node[anchor=west] at (0,-3.59) {\textbf{Whole gaps protected}};
\node at (5.3,-3.59) {\(\mathbf{0/4}\)};
\node at (8.55,-3.59) {\(\mathbf{4/4}\)};
\node[anchor=east,bjdone] at (12.8,-3.59) {\textbf{320,739}};
\end{tikzpicture}

{\small Each dot represents one start. Hollow dots mark unresolved starts.\\
Dots are grouped by outcome. They do not show rank order.}
\end{minipage}\end{center}

\noindent\textbf{What protection means.}
Keep the artificial set of 14,147 ranks in Section~50, remove
\(758{,}161\) and insert one rank in a new five-letter block.
Only the insertion must admit six legal first placements (RawP6).
In these four gaps every such rank that would push the share below
\(80\%\) begins with a prefix that no tiling can realize.
A single rank outside that dangerous range cannot do so by Section~51.

Appendix~BJ accounts for all 446 six-letter blocks involved,
including one with only 339 dangerous positions. The four gaps
were chosen to share early prefixes. The result depends on the
observed five-letter support and gives no success rate for the
58,886 candidates.

\roomfor{7}
\pdfbookmark[0]{53. How much of the circle has been checked?}{outline-sec-53}
\section*{53. How much of the circle has been checked?}\label{rev:eleven}

A gap can contain several stretches where inserting a rank would
bring the share below \(80\%\). Some positions in between may have
no legal first six placements. That is why counting whole gap widths
would overstate the result.

Across four panels, the geometric checks ruled out every dangerous
new start in \textbf{50 initial gaps}. Their 705 five-letter prefixes
account for \textbf{3,534,651 possible insertion positions} in 82
disjoint stretches. Each position counts once.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{bjink}{HTML}{214963}
\definecolor{bjdone}{HTML}{006B64}
\node[anchor=west,bjink] at (0,0) {\textbf{Scope of the check}};
\node[anchor=east,bjink] at (12.8,0) {\textbf{Insertion positions}};
\draw[bjink] (0,-.27)--(12.8,-.27);
\foreach \i in {0,...,53}{
  \fill[bjink] (.18+.233*\i,-.65) circle (.077);
}
\node[anchor=west] at (0,-1.09) {Local replay of all 54 selected gaps};
\node[anchor=east] at (12.8,-1.09) {\textbf{3,794,190}};
\foreach \i in {0,...,3}{
  \fill[bjdone] (.18+.233*\i,-1.69) circle (.077);
}
\node[anchor=west] at (0,-2.13) {Standalone replay of the four gaps in Section~52};
\node[anchor=east,bjdone] at (12.8,-2.13) {\textbf{320,739}};
\draw[bjink] (0,-2.43)--(12.8,-2.43);
\end{tikzpicture}

{\small One dot represents one gap, regardless of width or location.\\
The four gaps in the second row are included in the first.}
\end{minipage}\end{center}

\noindent\textbf{What can be checked separately?}
The four gaps in Section~52 provided the first test. A local
check then covered the original 50 gaps and four further gaps.
The full tally is \textbf{54 gaps}, 757 five-letter prefixes and
5,275 six-letter slots. The 89 disjoint stretches contain
\textbf{3,794,190 positions}. Appendix~BK explains how the
certificates were checked. These internal files are not included.

\medskip\noindent\textbf{Which experiment does this cover?}
Keep the same 14,147 artificial ranks and the same letter order
as in Section~50. Replace rank \(758{,}161\) by one rank in a new
five-letter block. Require six legal first placements for the
insertion. The occupied five-letter blocks and the original
six-letter exclusions are supplied as inputs. The experiment
does not estimate how often a gap chosen elsewhere would be protected.

\roomfor{7}
\pdfbookmark[0]{54. What if some blocks are missing?}{outline-sec-54}
\section*{54. What if some blocks are missing?}\label{rev:outer}

Suppose we can name a list of blocks large enough to contain all
real codes, without proving that each listed block actually occurs.
An empty stretch between two such blocks is still empty if one
block disappears. Several stretches can then belong to a single
longer gap. Counting their lengths separately gives a conservative
lower bound on the share in the largest fifth.

Here the list consists of the 8,850 five-letter prefixes used earlier
and one additional possibility, \texttt{27630}. We give up the entire
stretch that this extra prefix could interrupt. We allow any number
of ranks there. The remaining calculation needs two further inputs.

\begin{itemize}
\item The positive witnesses in version 2.6.41 supply at least 14,153
distinct codes. The calculation uses only their existence.
\item The six-letter exclusions used in each row must be valid on
all four boards. Edge denotes the original 15,577 exclusions.
\end{itemize}

\noindent\textbf{Three conditional bounds.}
Divide each numerator by \(2{,}395{,}008{,}000\).
The \(80\%\) threshold is \(1{,}916{,}006{,}400\) in these units.
\begin{center}
\small
\begin{tabular}{@{}cllr@{}}
 & Alphabet order & Exclusions & Numerator\\\hline
A & \texttt{746b03a92518} & Edge & \(1{,}916{,}007{,}593\)\\
B & \texttt{74b603a92518} & Edge & \(1{,}916{,}050{,}793\)\\
C & \texttt{746b0a392518} & Edge \(+110+28\) & \(1{,}916{,}007{,}593\)
\end{tabular}
\end{center}

With Edge alone, just one of the eleven orders obtained by swapping
adjacent letters of A reaches the threshold by this test. That order
is B. For C the displayed arithmetic was checked with the added
exclusions. The geometric evidence for the final 28 remains an
external condition. Appendix~BL explains how the calculation treats
the circular seam and what depends on earlier certificates.

\roomfor{7}
\pdfbookmark[1]{What the two Edge bounds assume}{rworking-assume}
\medskip\noindent\textbf{What the two Edge bounds assume.}
For A and B assume \(n\ge14{,}153\). The tiling witnesses described
in Section~6.9 and Appendix~P of the Evidence Companion establish
this lower count. We use only their existence and distinctness.
We also require the outer list of five-letter starts to cover all
real codes and all \(15{,}577\) Edge exclusions to hold on the
four boards. Under those assumptions, the numerators
\(1{,}916{,}007{,}593\) and \(1{,}916{,}050{,}793\) exceed
\(1{,}916{,}006{,}400\) by \(1{,}193\) and \(44{,}393\).

\smallskip\noindent
In a separate rank experiment with exactly \(14{,}153\) points
and Edge alone, allow the additional start \texttt{746b9}.
One rank exchange in each order gives about \(79.992684\%\)
for A and \(79.994488\%\) for B. These synthetic sets carry no
claim of legal six-piece starts. The obstruction in \hyperref[rev:eight]{Section~50}
rules out this particular way of crossing the threshold.

\smallskip\noindent
For the count sensitivity check, see Appendix~BL.2 of the Evidence
Companion. The all-order result in \hyperref[release:r-lower]{Section~20}
uses different support information and a lower count of \(14{,}147\).

\roomfor{7}
\pdfbookmark[0]{55. How many six-letter blocks are needed?}{outline-sec-55}
\section*{55. How many six-letter blocks are needed?}\label{rev:blocks}

How far can the first six placements take us? Fix the alphabet order
\(A=\texttt{746b03a92518}\) and choose exactly \(n=14{,}153\) distinct
ranks on the circle of \(N=12!\) permutations. Keep the fractional
quota \(q=n/5\). Write \(T_q\) for the total length of the largest
\(2{,}830\) gaps and three fifths of the next gap.

Each six-letter prefix occupies a block of \(720\) consecutive ranks.
Let \(K\) count the blocks touched by the chosen ranks. We ask for
the least \(K\) that allows \(T_q/N<80\%\). Within a permitted block
we are free to choose any ranks. They need not come from tilings.

\medskip\noindent\textbf{Two tests of permission.}
At depth \(j\), RawP\(j\) asks whether the first \(j\) letters can
be placed in order on at least one of the four rectangles. Each piece
must cover the first free cell in the scan. All later letters are free.
At depth six we can also inspect the cells left uncovered. The L1
test checks component areas, individual pieces and cells, pairs and
triples of pieces, then removes unsupported placements in rounds.
A single surviving start on any rectangle keeps the block available.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\hline
Permission & Least \(K\) for a share below \(80\%\) & Status\\
\hline
RawP3 & \(3{,}661\) & Exact\\
RawP4 & \(3{,}663\) & Exact\\
RawP5 & \(3{,}663\) & Exact\\
RawP6 & \(3{,}663\) & Exact\\
L1 after six & At least \(3{,}665\) & Lower bound\\
\hline
\end{tabular}
\end{center}

\noindent\textbf{What changes at the sixth placement?}
A RawP6 example misses \(80\%\) by just \(5{,}287\) units in
\(5T_q\). In six selected strips, all \(98\) newly tested prefixes
reach the sixth placement on the \(3\times20\) board. Across all
four rectangles every one of their starts fails L1. Adding those
exclusions to the earlier ones puts \(5T_q\) at least \(5{,}513\)
units above the threshold for \emph{every} choice of at most
\(3{,}664\) blocks. Appendix~BM gives the calculation.
Whether \(3{,}665\) blocks suffice remains open.

\roomfor{7}
\pdfbookmark[1]{55.1. What changes inside the same five-letter blocks?}{outline-sec-55-1}
\subsection*{55.1. What changes inside the same five-letter blocks?}\label{rev:project}
Two lists of \(14{,}153\) ranks occupy exactly the same \(8{,}850\)
five-letter blocks. One comes from the tilings. The other is the
synthetic example from Appendix~Q.2. Each of its six-letter prefixes
has a legal start leaving components of area divisible by five.
Its ranks need not come from tilings.
What remains of the difference if we forget the last six letters?

\medskip\noindent\textbf{Keep one point per six-letter block.}
Fix alphabet \(A=\mathtt{746b03a92518}\). Each six-letter prefix
occupies a slot of \(720\) consecutive ranks. Replace all ranks in a
used slot by its start, counted once. Keep the original quota:
take the longest \(2{,}830\) cyclic gaps and three fifths of the next,
even after the list shrinks. Divide by \(12!\) as before.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
List & Original ranks & Slot starts\\
\hline
Synthetic example & \(77.6877903122\%\) & \(78.1126743627\%\)\\
Tiling codes in \(A\) & \(\ge 80.4431740520\%\) & \(\ge 80.01830808\%\)\\
\hline
\end{tabular}
\end{center}

\noindent The synthetic list uses \(11{,}092\) slots. The first lower
bound for the tilings comes from the published minimum over all
alphabet orders in version 2.6.42. The second follows from a bound
on how far any gap can move when we keep only slot starts.
Appendix~BN gives the exact arithmetic.

\medskip\noindent\textbf{Why the comparison works.}
A gap between two occupied slots can change by at most \(719\) ranks:
each endpoint moves back by between \(0\) and \(719\). Gaps inside a
slot disappear, and each of those was at most \(719\) ranks long.
Even if different gaps enter the longest fifth, the sum can move
by at most \(719\) times the fixed quota.

\medskip\noindent\textbf{At least \(1.9056337181\) percentage points remain.}
This much separation is already visible in the choice of sixth
letters within the same five-letter blocks. We know which level
distinguishes the lists. We do not know how much comes from the
number of sixth letters per block and how much from their positions.
The comparison supplies no geometric rule that forces those choices.

\medskip\noindent A restriction confined to any \(27\) three-letter
blocks still leaves a synthetic example below \(80\%\), provided the
surviving ranks can be filled back to \(14{,}153\) under all the
restrictions, including the common five-letter support. The small tests in Appendix~BN did not establish a
restriction of sufficient scope.

\roomfor{7}
\pdfbookmark[1]{55.2. Two tests of the Pareto 80/20 threshold}{outline-sec-55-2}
\subsection*{55.2. Two tests of the Pareto 80/20 threshold}\label{rev:twotests}

\noindent\textbf{How much can the sixth letter change?}
Keep the same \(8{,}850\) five-letter prefixes, the alphabet
\(A=\mathtt{746b03a92518}\) and the quota \(q=2{,}830.6\).
Section~6.7 of the published Evidence Companion gives the exact
sum for the tiling codes after projection onto six-letter slot starts.
We can now replace the lower bound in \hyperref[rev:project]{Section~55.1}
by a direct comparison.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
Projected list & Occupied slots & Longest-fifth sum at fixed \(q\)\\
\hline
Synthetic example in Q.2 & \(11{,}092\) & \(374{,}160{,}960\)\\
Tiling codes in \(A\) & \(11{,}014\) & \(385{,}396{,}848\)\\
Synthetic example after moving slots & \(11{,}092\) & \(392{,}298{,}912\)\\
\hline
\end{tabular}
\end{center}

The first two sums differ by exactly \(11{,}235{,}888\) ranks, or
\(2.3456890332\) percentage points after rounding. The earlier lower
bound of \(1.9056337181\) points still holds.

For the third row, imagine seven places in each five-letter block,
one for each possible sixth letter. In every block we kept the number
of occupied places in the first row and moved them together to one
end. Choosing the ends jointly gave a projected share of
\(81.8992905243\%\). Moving slots alone can therefore more than span
the observed difference in this arithmetic model. The construction
does not tell us why actual tilings occupy particular slots or how
much of their concentration comes from the number of choices.

\medskip\noindent\textbf{Do the additional exclusions force \(80\%\)?}
Return to the original example in Q.2. Each prefix of length six must
occur in order on a board and leave every free component divisible
by five in area. We also forbid a specific list of \(2{,}638\)
six-letter prefixes. Removing the affected \(102\) ranks emptied
\(44\) five-letter blocks. Each had a replacement slot with a
separately checked six-piece placement. We restored \(102\) ranks
in those slots and recovered exactly the original set of parents.

\[
 \frac{T_q(\text{restored ranks})}{12!}
 =\frac{1{,}861{,}226{,}253}{2{,}395{,}008{,}000}
 \simeq 77.7127363666\%.
\]
This share uses all \(14{,}153\) ranks before projection. These
conditions still permit a value below \(80\%\). The remaining letters
are free in this model. The example makes no claim about complete
tilings or the full L1 test. Appendices~BO and BP give the checks.

\roomfor{7}
\pdfbookmark[0]{56. Where the longest fifth gets its length}{outline-sec-56}
\section*{56. Where the longest fifth gets its length}\label{rev:parts}\label{book:56}
\noindent\textbf{The tiling codes.}
For \(A=\mathtt{746b03a92518}\), mark the \(11{,}880\) blocks
defined by the first four letters (P4). Each has width \(8!=40{,}320\).
The longest gap within an occupied block is \(38{,}805\).
The gap at the one-fifth cutoff is \(39{,}178\). Consequently every
selected gap crosses a boundary, and every wholly empty block lies
inside a fully selected gap. The table uses the longest \(2{,}830\)
gaps plus three fifths of the next, including the circular join.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
Part of the selected gaps & Length in ranks & Percentage points\\
\hline
\(7{,}082\) whole empty P4 blocks & \(285{,}546{,}240\) & \(59.6127946128\)\\
Ends inside occupied P4 blocks & \(99{,}777{,}850.8\) & \(20.8303794392\)\\
Gaps wholly inside one block & \(0\) & \(0\)\\
\hline
Total at exactly \(20\%\) & \(385{,}324{,}090.8\) & \(80.4431740520\)\\
\hline
\end{tabular}
\end{center}

This is an accounting of the published minimum in version 2.6.42.
Section~6 of the Companion also gives the split at the balance point,
where the quota is slightly smaller.

\medskip\noindent\textbf{Does it matter which ends meet the empty stretches?}
Keep the lengths of the empty stretches and the list of paired end
lengths, including repetitions. Match the largest empty stretches to
the smallest end contributions. The published totals suffice to show
that this arithmetic reassignment gives a share below \(78.15\%\)
(Appendix~BQ). An alphabet need not realize the reassignment.

\medskip\noindent\textbf{What if the ranks in a block must move together?}
Slide each occupied pattern by an integer, keeping every rank inside
its original P4 block. This preserves all internal spacings but can
change the list of paired end lengths. The two rules impose different
constraints. We assume no general inclusion in either direction.

For example, take five blocks of width ten on a circle. Put points at
\(0,9,20+x,40,49\), where \(0\le x\le9\) is integral. The two long
gaps sum to \(31\), so the longest gap is at least \(16\), attained
at \(x=4\) or \(5\). Free reassignment at \(x=0\) can instead give
\(11,11,10,9,9\). Its longest fifth covers \(11/50\) against \(16/50\).

\medskip\noindent\textbf{A separate synthetic test.}
For the original artificial list in Q.2, the exact minimum under
integer slides is \(74.1278418694\%\) (rounded), down from
\(77.6877903122\%\). Appendix~BR certifies the minimum. These slides
need not preserve legal placements. The test measures sensitivity to
position and leaves the geometric origin of the Pareto split open.

\roomfor{23}
\pdfbookmark[0]{57. What one empty sector changes}{outline-sec-57}
\section*{57. What one empty sector changes}\label{rev:xonly}
\noindent\textbf{Why X?}
The X pentomino cannot cover a corner of a rectangle. The first
piece must cover the top left cell, so all \(11!\) ranks beginning
with X are absent. In the order \(\mathtt{746b03a92518}\), X is
labelled \texttt{b}. Its sector occupies \(990\) consecutive
four-letter blocks. How much can clustering alone matter if the
amount of empty space stays fixed?

\medskip\noindent\textbf{Two controls on the same circle.}
Choose \(4{,}798\) occupied blocks uniformly among \(11{,}880\).
In the second control make the same choice conditional on the
specified X sector being empty. Both leave \(7{,}082\) empty blocks.
In each control, pair the observed end contributions from
\hyperref[rev:parts]{Section 56} uniformly at random with the stretches
between successive occupied blocks, including stretches of length
zero. Keep the internal gaps unchanged.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.60cm,y=.75cm,font=\small]
\foreach \y in {0,1}{
  \foreach \i in {0,...,15}
   {\draw[black!55] (\i,\y-.28) rectangle (\i+1,\y+.28);}
}
\foreach \i in {0,2,5,7,9,12,15}
 {\fill[blue!40!black] (\i+.08,1-.21) rectangle (\i+.92,1+.21);}
\foreach \i in {0,2,4,9,11,12,15}
 {\fill[blue!40!black] (\i+.08,-.21) rectangle (\i+.92,.21);}
\draw[thick,black] (5,-.34) rectangle (9,.34);
\node[anchor=east] at (-.25,1) {Uniform};
\node[anchor=east] at (-.25,0) {Fixed window};
\node[anchor=north,font=\footnotesize] at (7,-.36) {forced empty};
\end{tikzpicture}\par
{\footnotesize Toy circles with seven occupied blocks each. The ends of each row meet.}
\end{minipage}\end{center}

\noindent\textbf{Result.}
In each draw, sort all gaps afresh. Sum the longest \(2{,}830\)
and three fifths of the next. With the fixed empty sector, the
mean share of the circle covered by this sum increases by
\textbf{more than \(0.41\) percentage points}.

\medskip\noindent\textbf{Why the difference survives sorting.}
Putting all \(990\) blocks into one gap makes almost their full
length count. Spreading them can open gaps at short joins where
some of the added length is spent just reaching the cutoff.
Appendix~BS of the Companion bounds that cost while allowing
the selected gaps and the cutoff to change.

\medskip\noindent\textbf{Scope.}
Appendix~K removes the sector and shortens the circle. Here both
circles retain all \(12!\) ranks. Random pairing need not describe
any tiling. The comparison leaves open how other geometric
constraints interact and why the observed share lies near \(80\%\).

\clearpage
\pdfbookmark[0]{58. When concentrating the addition gives a strict gain}{r44-strict}
\section*{58. When concentrating the addition gives a strict gain}\label{v44:rstrict}

\noindent\textbf{What changes since Section 57?}
Start with an arrangement of empty stretches. The ends of occupied blocks
can now depend on this initial arrangement. Once chosen, they must stay
the same in both comparisons. They cannot anticipate where the final
empty blocks will go.

\medskip\noindent\textbf{One destination or several.}
Suppose \(B\) equal blocks remain to be added. In the first experiment,
choose one destination and send all \(B\) there. In the second, spread
them by the urn rule of Appendix BS.2. Choose the probabilities in the
first experiment to match the expected fractions in the second.
Every allocation of the \(B\) blocks has positive probability.

\medskip\noindent The longest fifth can change its membership when we move
length. A selection gives weight one to each whole gap counted, the
remaining fraction to a boundary gap and zero elsewhere. Within a tie,
we may share the weight in any way that gives the same total.

\begin{quote}
\textbf{The exact test.} The mean gain is strict precisely when we can
find at most \(B\) single destinations for which no one set of weights
is optimal in all the corresponding outcomes.
\end{quote}

\noindent\textbf{Why two destinations can be too few.}
Take twelve gaps. Nine have length one. The remaining three start at
nine each. Add three blocks of length six. We must count \(2.4\) gaps.

\begin{center}
\begin{tikzpicture}[x=.29cm,y=.81cm,font=\small]
\foreach \y/\a/\b/\c/\lab in {3/27/9/9/A,2/9/27/9/B,1/9/9/27/C,0/15/15/15/{One each}}{
\node[anchor=east] at (-.55,\y){\lab};
\fill[teal!77!black] (0,\y-.29) rectangle (\a,\y+.29);
\fill[blue!55!black] (\a,\y-.29) rectangle ({\a+\b},\y+.29);
\fill[orange!75!black] ({\a+\b},\y-.29) rectangle (45,\y+.29);
\node[white] at ({\a/2},\y){\a};
\node[white] at ({\a+\b/2},\y){\b};
\node[white] at ({45-\c/2},\y){\c};
}
\end{tikzpicture}\par
{\small Each colour tracks one gap. The nine unit gaps are omitted.}
\end{center}

\noindent Any two of the first three rows admit unit weights on their
two longest positions and weight \(0.4\) on the third. All three rows
together would require three unit weights. Each of these rows scores
\(27+9+0.4(9)=39.6\). The last scores \(2.4(15)=36\).

\medskip\noindent Appendix BT proves strictness also for the parameters of
Section 57 under this timing rule. The earlier numerical bound of
\(0.41\) percentage points uses additional randomness. No size of the
gain is claimed here for the more general rule.

\clearpage
\pdfbookmark[0]{59. How a bound can improve from four to five}{r44-arcs}
\section*{59. How a bound can improve from four to five}\label{v44:rarcs}
\noindent Suppose we know how many marks can lie inside a stretch,
even if we do not know their exact positions. Two overlapping stretches
can both help us bound the longest fifth. We must avoid counting the
same length twice.

\medskip\noindent\textbf{A circle you can check by hand.}
Take thirteen steps around a circle. Mark \(0\) and every integer
from \(4\) to \(12\). The ten gaps have lengths \(4,1,1,1,1,1,1,1,1,1\).
The two longest therefore cover five steps. Now try to prove that
using just the following two facts.

\begin{center}
\begin{tikzpicture}[x=.96cm,y=.8cm,font=\small]
\draw[black!45,thick] (0,0)--(13,0);
\foreach \x in {0,...,13}{
 \draw[black!55] (\x,-.08)--(\x,.08);
 \node[below,font=\scriptsize] at (\x,-.1) {\x};}
\foreach \x in {0,4,5,6,7,8,9,10,11,12,13}
 \fill[blue!55!black] (\x,0) circle (2.4pt);
\draw[teal!75!black,line width=2pt] (0,.52)--(4,.52);
\draw[orange!80!black,line width=2pt] (0,1.15)--(6,1.15);
\node[anchor=west] at (4.2,.52){No mark inside};
\node[anchor=west] at (6.2,1.15){At most two marks inside};
\end{tikzpicture}\par
{\small Ranks 0 and 13 denote the same point. Endpoints do not count as interior marks.}
\end{center}

\noindent The shorter stretch gives four steps in one gap. The longer
one gives six steps in at most three pieces, so the largest two pieces
cover at least four steps. With either fact alone this method guarantees
only four.

\medskip\noindent\textbf{Change the choice with the cutoff.}
For a trial cutoff \(u\), count only the excess above \(u\) in each
gap. Add \(2u\). The minimum over cutoffs gives the two longest gaps.
The short stretch guarantees excess of at least \(4-u\). The long
one guarantees at least \(6-3u\). Use the larger guarantee at each
cutoff, never their sum.
\[
 \begin{array}{c|c|c}
 \text{Cutoff}&\text{Stretch used}&\text{Guaranteed total}\\ \hline
 0\le u\le1&[0,6]&2u+6-3u=6-u\ge5\\
 u\ge1 &[0,4]&2u+4-u=4+u\ge5
 \end{array}
\]
\noindent Both guarantees meet at \(u=1\). This raises the lower
bound from four to five, a \(25\%\) relative gain. On a circle of
length thirteen the increase is \(100/13\) percentage points.
Appendix BU proves the general rule. These figures describe the
small example only.

\clearpage
\pdfbookmark[0]{60. Removing the X sector in every alphabet}{r44-contract}
\section*{60. Removing the X sector in every alphabet}\label{v44:rcontract}
\noindent\textbf{A different comparison.}
The X pentomino cannot cover the top left corner. All codes starting
with X therefore occupy one uninterrupted empty sector, wherever X
stands in the alphabet. Remove those \(11!\) positions and close
the circle. Keep the same words in their original cyclic order.

\begin{center}
\begin{tikzpicture}[x=.97cm,y=1cm,font=\small]
\fill[teal!76!black] (0,.25) rectangle (12,.75);
\fill[orange!85!black] (4,.25) rectangle (5,.75);
\node[above] at (4.5,.8) {X first};
\draw[orange!70!black] (4,.19)--(4,-.35) (5,.19)--(4,-.35);
\fill[teal!76!black] (0,-.94) rectangle (11,-.44);
\draw[white,very thick] (4,-.94)--(4,-.44);
\node[right] at (12,.5){\(12!\)};
\node[right] at (11,-.69){\(11\cdot11!\)};
\end{tikzpicture}\par
{\small Each unit represents all words with one specified first letter.}
\end{center}

\noindent Appendix K bounds the minimum over alphabets after contraction.
Here we compare each alphabet with itself. Let \(T\) and \(T'\) be
the lengths covered by the longest fifth before and after contraction.
Both use exactly \(2{,}830.6\) gaps. The denominators differ.

\begin{quote}
\textbf{Every alphabet loses more than \(0.26\) percentage points}
of concentration when the X-first sector is removed, given the
published count of \(8{,}850\) occupied five-letter blocks.
\end{quote}

\noindent\textbf{Why the count matters.}
Remove the \(2{,}831\) longest open gaps from the original circle.
The remaining chains still contain every mark. At most two of the
five-letter blocks met by each chain can be cut short at its ends.
So the chains retain at least \(8{,}850-2(2{,}831)=3{,}188\) full
blocks of length \(5{,}040\) each.

\medskip\noindent Shortening the X gap can promote another gap into the
top fifth. Appendix BV bounds this replacement even at the fractional
boundary. The retained length is enough to prove a decrease after
normalizing by the shorter circumference.

\medskip\noindent\textbf{What the two comparisons measure.}
Section 58 keeps the circumference fixed and compares random
allocations. This section changes the rank space and uses one
observed count. Neither argument predicts that count from early
placements.

\clearpage
\pdfbookmark[0]{61. What the six-letter counts determine}{v44-61}
\section*{61. What the six-letter counts determine}\label{v44:r61}
Keep the published alphabet \texttt{746b03a92518}. Suppose we know
where each occupied six-letter prefix (P6) sits and how many distinct
codes it contains. Hide the last six letters of every code. How far
could the longest fifth move?

\medskip\noindent
Each P6 has \(6!=720\) positions. We may choose any distinct
positions inside it, keeping its count. This gives a precise range for
the \(14{,}153\) marks in \(11{,}014\) occupied blocks.

\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lr@{}}
\hline
Quantity in the fixed alphabet & Share of the circle\\ \hline
Smallest share with the stated inputs & \(80.1577053187\%\)\\
Published value for the actual tilings & \(80.4431740520\%\)\\
Largest share with the stated inputs & \(80.7336599293\%\)\\ \hline
\end{tabular}
\end{center}

\noindent\textbf{Why the upper end changes.}
Replacing each occupied block by its start gives a convenient estimate.
Allowing every large gap to grow by 719 steps overlooks a constraint.
A block between two such gaps cannot move both ways at once.
Moving its marks right helps the incoming gap but shortens the outgoing
one. Packing several marks together still takes at least one step per
extra mark.

\definecolor{markTeal}{HTML}{096963}
\definecolor{markNavy}{HTML}{18344C}
\begin{center}
\begin{tikzpicture}[x=1.13cm,y=1cm,font=\small\sffamily]
\fill[markTeal!7] (0.5,-.48) rectangle (7.5,1.98);
\foreach \y/\a/\b in {1.45/1/2,0/6/7}{
 \draw[markNavy!45] (0,\y)--(8,\y);
 \foreach \i in {1,...,7}{\fill[markNavy!35] (\i,\y) circle (2pt);}
 \foreach \i in {0,8}{\fill[markNavy] (\i,\y) circle (3.5pt);}
 \foreach \i in {\a,\b}{\fill[markTeal] (\i,\y) circle (4pt);}
}
\node[above] at (0.5,1.5) {1};
\node[above] at (5,1.5) {6 steps};
\node[above] at (3,0.05) {6 steps};
\node[above] at (7.5,0.05) {1};
\node[right,markNavy] at (8.35,1.45) {Packed left};
\node[right,markNavy] at (8.35,0) {Packed right};
\end{tikzpicture}

\small Two movable marks in seven slots. The dark neighbours stay
fixed. The two outside distances always sum to seven when the
movable marks are adjacent.
\end{center}

\medskip\noindent
Appendix BW accounts for both neighbours, including the join at the
end of the circle. The exact maximum lowers the projection-based
upper bound of Section 6.7 by \(0.1495875170\) percentage points
(rounded). The minimum transfers from Section 10.18 of the Evidence
Companion. Both extremes have witnesses in the rank model.

\medskip\noindent\textbf{Where the information comes from.}
The occupied addresses and counts are observations from completed
tilings. Moving marks within a block can produce words with no known
tiling. This calculation bounds the uncertainty left by hiding the
suffixes. The published minimum over alphabets stays unchanged.

\clearpage
\pdfbookmark[0]{62. Can four early pieces predict the share?}{v44-62}
\section*{62. Can four early pieces predict the share?}\label{v44:r62}
We counted every legal way to place the first four pieces, always
covering the first free cell in reading order. A path counted even
if the rest of the board could never be filled. Giving each path the
same probability favours four-letter blocks (P4) with many paths.

\medskip\noindent\textbf{The prediction fails a one-point tolerance.}
Choose a block according to these frequencies and draw a rank
uniformly inside it. Repeat independently and keep the first
\(14{,}153\) distinct ranks. For every alphabet the \emph{mean} share
of the longest fifth has an upper bound of \(78.404338683382\%\)
(rounded). This is at least \(2.0388\) percentage points short of the
published minimum. Flattening the positive frequencies by raising
them to any power from zero to one cannot rescue the model.

\medskip\noindent\textbf{What changes when the fifth letter matters?}
Keep every P4 probability. Within each block allocate it among the
eight possible next letters in proportion to the five-piece path
counts. In the same fixed alphabet as Section 61 we measured the
expected fraction of empty windows of length \(8!\) after the first
\(14{,}153\) draws, still allowing repeats.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrr@{}}
\hline
Within a P4 & Empty windows & Mean share cap\\ \hline
Uniform & \(52.9182\)--\(52.9605\%\) & \(76.787023\%\)\\
Five-piece weights & \(52.8176\)--\(52.8777\%\) & \(76.704275\%\)\\ \hline
\end{tabular}
\end{center}

\noindent The window intervals are rounded outwards. The last
column bounds the mean after drawing until the target number of
distinct ranks is reached. Subtracting the two caps would not measure
a change in that mean.

\medskip\noindent
The next diagram shows one window crossing a block boundary.
\begin{center}
\begin{tikzpicture}[x=.76cm,y=1cm,font=\small\sffamily]
\fill[markTeal!18] (3,0) rectangle (8,.8);
\fill[orange!25] (8,0) rectangle (11,.8);
\foreach \i in {0,...,15}{\draw[markNavy!45] (\i,0) rectangle ++(1,.8);}
\draw[very thick,markNavy] (8,-.07)--(8,.87);
\node at (4,1.2) {First P4};
\node at (12,1.2) {Next P4};
\draw[very thick,markTeal] (3,-.12)--(3,-.27)--(11,-.27)--(11,-.12);
\node[below,markTeal] at (7,-.32) {Five children plus three children};
\end{tikzpicture}

\small Each cell represents one P5. Moving the window changes
which children supply its probability mass.
\end{center}
\noindent Empty windows become less frequent in this particular order.
Randomly rotating the eight weights independently in each block
would instead raise their average frequency over the uniform case.
A window can straddle two neighbours, so the order of the weights
matters. Appendix BX proves both the bound and the rotation comparison.

\clearpage
\pdfbookmark[0]{63. A comparison with a different family of words}{v44-63}
\section*{63. A comparison with a different family of words}\label{v44:r63}
Start with the numbers 1 to 12 in order. Cut the list into runs
wherever you like and reverse each run separately. For example,
a cut after 3, 5 and 9 produces the following word.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily]
\foreach \i/\j in {0/3,3/5,5/9,9/12}{
 \fill[markNavy!7] (\i+.05,1.3) rectangle (\j-.05,2);
 \fill[markTeal!14] (\i+.05,0) rectangle (\j-.05,.7);
 \draw[->,markTeal,thick] ({(\i+\j)/2},1.24)--({(\i+\j)/2},.76);
}
\foreach \v [count=\pos] in {3,2,1,5,4,9,8,7,6,12,11,10}{
 \node[markNavy] at (\pos-.5,1.65) {\pos};
 \node[markTeal] at (\pos-.5,.35) {\textbf{\v}};
}
\end{tikzpicture}
\end{center}
\noindent There are eleven independent
places to cut, hence \(2{,}048\) different words.

\medskip\noindent\textbf{A concentration we can predict.}
The first number tells us exactly where the first run ended.
Similar restrictions continue through the word. Just \(384\)
seven-letter prefixes cover all the marks, each in a block of
\(120\) positions. The longest fifth can include every gap between
blocks. Within the blocks at most \(384\cdot119\) steps remain,
so the longest fifth covers more than \(99.9904\%\) in every
alphabet. The balance share of gaps is below \(0.642\%\)
(Appendix BY).

\medskip\noindent\textbf{What happened with pentominoes?}
Two checks looked for comparable restrictions. After three early
placements, none of \(1{,}133\) prefixes admitting a fourth piece
had just one choice across the four boards. Every such prefix
admitted at least seven different fourth pieces.

\medskip\noindent
A separate test asked whether an occupied six-letter block could be
proved to contain at most one code. The relaxed test allowed two
different endings in each of six cases. With only two candidates
left, the target of three certificates out of eight was unreachable.
A second allowed ending in this test need not be a real tiling.

\medskip\noindent
These checks limit the two proposed shortcuts. The example with
reversed runs has a different number of words and a different
construction. Its extreme concentration helps explain why sparse
prefixes alone cannot predict a specific Pareto split.

\clearpage
\pdfbookmark[0]{64. How many gaps cover all the empty blocks?}{v44-64}
\section*{64. How many gaps cover all the empty blocks?}\label{v44:r64}\label{book:64}
The four-letter prefix of a code locates it in one of \(11{,}880\)
equal blocks. Take the observed list of \(4{,}798\) occupied blocks
as given. The other \(7{,}082\) blocks are empty in every alphabet.
Their total length stays the same when the alphabet changes.
The question is how many separate gaps we need to cover them.

\medskip\noindent\textbf{Count locally, choose the alphabet globally.}
Every three-letter prefix has nine possible fourth letters. Read
those nine blocks from left to right. Start a new run whenever an
empty block comes first or follows an occupied one.

\begin{center}
\begin{tikzpicture}[x=.695cm,y=.87cm,font=\small\sffamily]
\foreach \i in {0,...,17}{
 \fill[markTeal!14] (\i+.035,0) rectangle (\i+.965,.76);
}
\foreach \i in {0,3,4,6,10,12,13,17}{
 \fill[markNavy] (\i+.035,0) rectangle (\i+.965,.76);
}
\foreach \i in {1,5,7,9,11,14}{
 \node[markTeal] at (\i+.5,.38) {\textbf{+}};
}
\draw[markNavy,thick] (9,-.1)--(9,.92);
\node at (4.5,1.2) {One prefix};
\node at (13.5,1.2) {Next prefix};
\draw[thick,orange!85!black] (7,-.1)--(7,-.32)--(10,-.32)--(10,-.1);
\node[below] at (8.5,-.36) {One continuous empty stretch};
\end{tikzpicture}

\small In this illustration the dark blocks are occupied. Six local
starts (plus signs) give five runs after joining the two rows of
nine blocks at their common boundary.
\end{center}

\noindent The same alphabet controls all \(1{,}320\) rows. When we
append a letter, we need only the previous four letters to find the
most recent one outside any three-letter prefix. This lets us
compare orders without listing all \(12!\) permutations.

\medskip\noindent\textbf{The exact maximum is 2,740 local runs.}
The order \texttt{b76a15803249} attains it. Every local run lies
inside a gap. A gap can contain several runs, including across the
join of the circle. Hence at most \(2{,}740\) gaps suffice, below
the quota \(2{,}830.6\). The longest fifth must cover at least
\[
 \frac{7{,}082\cdot40{,}320}{12!}
 = 59.6127946128\%\quad\text{(rounded)}.
\]
The longest fifth can cover as much distance by selecting different
gaps. The argument guarantees the length of a cover, without
requiring those particular gaps to win the ranking.

\medskip\noindent Appendix BZ traces the increase from \(55.2912\%\).
The earlier four-placement test alone certifies only \(15.1768\%\)
by this empty-block argument. Which blocks survive to complete
tilings remains an essential input.

\clearpage
\pdfbookmark[0]{65. Adding the 6 x 10 board at a fixed quota}{v44-65}
\section*{65. Adding the \(6\times10\) board at a fixed quota}\label{v44:r65}
Keep the alphabet \texttt{746b03a92518} and the same rank circle.
The other three boards together give \(5{,}335\) distinct words.
Adding the \(6\times10\) board brings the union to \(14{,}153\).
A repeated word contributes one mark. New marks can split long
gaps, but they also increase the number of gaps in a fifth.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrr@{}}
\hline
Which words count? & Quota & Share of circle\\ \hline
Three boards, own fifth & \(1{,}067\) & \(82.9098\%\)\\
Three boards, larger quota & \(2{,}830.6\) & \(>89.9716\%\)\\
Four boards, own fifth & \(2{,}830.6\) & \(80.4431740520\%\)\\ \hline
\end{tabular}

\small The middle row is a lower bound. The other rows show
published values rounded to the displayed precision.
\end{center}

\noindent\textbf{How to read the middle row.}
Once the first \(1{,}067\) gaps have been selected on the three
boards, \(4{,}268\) remain. The longest \(1{,}763.6\) of those
carry at least the corresponding fraction of the remaining length.
Appendix CA uses this observation with conservative rounding.

\medskip\noindent
Comparing the first and last rows gives the familiar decrease of
about \(2.4666\) percentage points. Comparing the middle and last
rows holds the number of selected gaps fixed. The decrease then
exceeds \(\mathbf{9.5285}\) percentage points. The larger quota
offsets part of the loss from splitting gaps. This bound says
nothing about how unusual the positions of the new words are under
a random reassignment of board labels.

\medskip\noindent\textbf{A separate test that stopped.}
Swapping the first two letters of this alphabet raised the score
of the projected six-letter block starts. With the ends hidden, the
lower bound on the change was still negative. The test failed to
certify the prespecified gain of \(0.10\) percentage points. It
does not establish a decrease either.

\clearpage
\pdfbookmark[0]{66. Empty space just inside an occupied block}{v44-66}
\section*{66. Empty space just inside an occupied block}\label{v44:r66}
An occupied block can begin with a stretch of empty space.
If it follows a completely empty block, the same gap crosses both
stretches. How much extra distance does this guarantee when one
alphabet orders all the blocks?

\begin{center}
\begin{tikzpicture}[x=.67cm,y=.64cm]
\definecolor{inkcb}{RGB}{27,53,75}
\definecolor{tealcb}{RGB}{10,110,102}
\fill[tealcb!16] (0,0) rectangle (8,1);
\fill[orange!45] (8,0) rectangle (9,1);
\fill[inkcb!13] (9,0) rectangle (16,1);
\foreach \x in {0,...,16} {\draw[white,line width=.8pt] (\x,0)--(\x,1);}
\draw[inkcb] (8,-.10)--(8,1.10);
\node[font=\small] at (4,1.54) {Empty P4};
\node[font=\small] at (12,1.54) {Occupied P4};
\node[font=\small] at (4,.50) {8 empty P5 blocks};
\node[font=\small] at (8.5,.5) {$+$};
\foreach \x in {9.5,12.5,14.5} {\fill[inkcb] (\x,.5) circle (2.2pt);}
\draw[tealcb,thick] (0,-.14)--(0,-.43)--(9,-.43)--(9,-.14);
\node[font=\small,text=tealcb] at (4.5,-.96) {9 empty blocks in one gap};
\end{tikzpicture}

{\small Illustrative positions. Each small box spans \(7!=5{,}040\) ranks.}
\end{center}
\noindent\textbf{A rule that works in every order.}
Write P4 and P5 for the blocks with four and five initial letters.
Let \(f\) be the first letter of the alphabet. Take a three-letter
prefix \(p\) omitting \(f\). If an empty \(px\) is immediately
followed within this row by an occupied \(py\), then \(y\ne f\).
So \(pyf\) is the first P5 in \(py\). If empty, it adds one box
to the gap covering \(px\). Reading the alphabet backwards gives
the corresponding rule at the other end.

\medskip\noindent\textbf{How much this adds.}
We use the observed lists of occupied P4 and P5 blocks. For each
choice of first and last letters, minimize the left count and the
right count separately. The smallest sum of those bounds is
\(843+836=1{,}679\). The two optimizing orders can differ. Every
order therefore gives at least this many extra boxes, with no
claim that one order attains equality.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\hline
Empty stretches counted & Ranks guaranteed & Share of circle\\ \hline
Whole P4 blocks & \(285{,}546{,}240\) & \(59.6127946128\%\)\\
Whole P4 plus adjacent P5 & \(294{,}008{,}400\) & \(61.3794191919\%\)\\ \hline
\end{tabular}
\end{center}
\noindent The cover in \hyperref[v44:r64]{Section 64} still uses
at most \(2{,}740\) gaps. The longest fifth covers at least this
distance even if it selects different gaps. Appendix CB of the
Evidence Companion gives the table and the checks.

\medskip
\clearpage
\pdfbookmark[0]{67. What early geometry alone can rule out}{v44-67}
\section*{67. What early geometry alone can rule out}\label{v44:r67}
How far can we get before we know which prefixes occur in completed
tilings? An early placement test rules out some starts on all four
boards. Supply one further fact independently, namely a count of at least
\(14{,}147\) distinct codes. Then in \emph{every} alphabet order
the longest fifth covers at least
\[
 \boxed{\displaystyle\frac{36{,}151}{95{,}040}
              \simeq 38.0376683502\% .}
\]
\noindent\textbf{Count in small blocks.}
A five-letter block (P5) contains \(5{,}040\) ranks. Eight of them
make one four-letter block (P4). Mark a P5 empty only if every
way to place the first five pieces fails necessary tests on every
board. We leave open the possibility that a surviving P5 is empty.

\medskip\noindent\textbf{Start with whole blocks.}
All eight children fail in \(3{,}849\) P4 blocks. Across all orders
these blocks form at most \(1{,}644\) runs when counted separately
inside three-letter rows. At least 711 additional empty P5 blocks
touch those runs from outside. No extra gap is needed to include them.
Set aside every P4 containing one of the 711 selected additions.

\medskip\noindent\textbf{Spend the remaining quota.}
We can count \(2{,}829\) whole gaps, leaving \(1{,}185\).
Among \(1{,}804\) P4 blocks with seven excluded children, at least
\(1{,}804-711=1{,}093\) remain available. The one undecided child
splits the seven empty children into two sides. The longer side
always gives at least four. Counting both gives seven, even when
the split is \(7+0\). Use both sides in 92 blocks.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\hline
Part of the cover & Gaps at most & P5 units\\ \hline
Whole blocks and touching ends & \(1{,}644\) & \(3{,}849\cdot8+711=31{,}503\)\\
Longer side in \(1{,}001\) blocks & \(1{,}001\) & \(4{,}004\)\\
Both sides in 92 blocks & 184 & 644\\ \hline
Total & \(2{,}829\) & \(36{,}151\)\\ \hline
\end{tabular}
\end{center}
With \(14{,}153\) codes one more whole gap fits. Using both sides
in 93 blocks gives \(36{,}154/95{,}040\simeq38.0408249158\%\).
Appendix CC in the Evidence Companion details the checks.

\clearpage
\pdfbookmark[0]{68. Which way does a block face?}{v44-68}
\section*{68. Which way does a block face?}\label{v44:r68}
How much of the Pareto result survives if we keep the position of
every occupied five-letter block (P5) and the distances inside it,
but forget which end faces its next neighbour?

Fix the alphabet \texttt{746b03a92518}. Each P5 contains seven
six-letter slots (P6), numbered 0 through 6. Put one mark at the
start of every occupied slot. These \(11{,}014\) marks form the
\emph{projection}. Keep the original quota of \(2{,}830.6\) gaps
throughout, even though the projection has fewer marks than the
\(14{,}153\) codes.

\medskip\noindent\textbf{One switch per occupied block.}
Keep the slots in their original positions or reflect each position
\(s\) to \(6-s\). The internal distances stay the same in reverse
order. Distances between slot centres equal those between their
starts. A reflection can change both gaps to neighbouring blocks.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\hline
Example in slot units & Left gap & Internal gap & Right gap\\ \hline
Marks at \(0,2\) & 1 & 2 & 9\\
Reflected marks at \(4,6\) & 5 & 2 & 5\\ \hline
\end{tabular}
\end{center}
Here the fixed neighbouring marks are at \(-1\) and \(11\).
Both rows span 12 units. The longest of these three gaps falls
from nine to five.

\medskip\noindent\textbf{Exact result for the projection.}
A cyclic calculation links the \(8{,}850\) occupied blocks, including
the last and first. One minimizing pattern reflects \(1{,}550\) blocks.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\hline
Projection & Sum in ranks & Share of \(12!\)\\ \hline
Original & \(385{,}396{,}848\) & \(80.4583633959\%\)\\
Minimum over reflections & \(381{,}456{,}576\) & \(79.6357623858\%\)\\ \hline
\end{tabular}
\end{center}
The drop is \(0.8226010101\) percentage points. Move each slot's
code count with it and fill the slot starting at its mark. Adding
points only splits gaps. Thus a synthetic full set preserving every
P5 count exists at or below the second value. The calculation used
only slot addresses. Appendix CD gives the proof and two checks.

\medskip\noindent\textbf{A separate control.}
With only the early P5 exclusions in \hyperref[v44:r67]{Section 67}
and the exact count, a synthetic set gives \(52.4417108419\%\).
It need not retain the original occupied blocks. See Appendix CE.

\clearpage
\pdfbookmark[0]{69. Chosen reflections and fair coins}{v44-69}
\section*{69. Chosen reflections and fair coins}\label{v44:r69}
Can the projected share fall below \(80\%\) if nobody chooses which
blocks to reverse? Keep the alphabet \(\mathtt{746b03a92518}\), the
known occupied P6 slots and the quota \(q=2{,}830.6\) from
\hyperref[v44:r68]{Section 68}. The comparisons below concern the same
\(11{,}014\) projected marks. Each of the \(8{,}850\) occupied P5
blocks has two orientations.

\medskip\noindent\textbf{Deliberate choices.}
A reflection moves the two outer marks of a block by the same amount.
One gap grows while the other shrinks. If the shrinking gap stays
above a cutoff and the growing gap stays below it, we know exactly
how much excess length disappears. At a cutoff of 53 slots we can
rank these savings and take the largest first.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\hline
Choice of orientations & Projected share of the circle\\ \hline
Original & \(80.4584\%\)\\
586 selected reflections & \(79.9954\%\)\\
Minimum over all orientations & \(79.6358\%\)\\ \hline
\end{tabular}
\end{center}
Any crossing below \(80\%\) requires at least 509 reflections.
The exact fewest lies between 509 and 586. The count 586 is minimal
for this particular cutoff test restricted to stable transitions.

\medskip\noindent\textbf{Independent choices.}
Toss one fair coin per block. The probability of falling below
\(80\%\) is less than \(10^{-58}\). This bound covers the actual
longest-gap sum in the projection, even when its cutoff changes.
Only thirteen cutoffs are possible. At each one, the mean excess
plus the quota term lies well above the target, and any one coin
can change that sum by at most six slots. Appendix CF of the
Evidence Companion gives the thirteen means and the proof.

\medskip\noindent\textbf{What the average tells us.}
At the original cutoff of 54 slots the mean threshold score falls
by \(0.01905\) percentage points. It bounds the mean projected
share from above. A small decrease in the average is consistent
with an extremely small probability of crossing \(80\%\).

\clearpage
\pdfbookmark[0]{70. When does an earlier restriction matter?}{v44-70}
\section*{70. When does an earlier restriction matter?}\label{v44:r70}\label{book:70}
Imagine listing all words in dictionary order and marking those
that survive a rule. Each choice of the next letter opens a block
of consecutive ranks. Earlier choices usually open larger blocks.
Does it matter where a rule removes the same fraction of choices?

\medskip\noindent\textbf{One restricted level.}
At one position keep the same fraction of the available letters
after every prefix. The letters themselves can vary with the prefix.
All other positions allow every choice. Moving this restriction
earlier can only increase or preserve the share covered by the
longest gaps, for \emph{every} chosen fraction of gaps. The two
levels can have different numbers of choices. Appendix CG proves
the comparison for any two levels in such a tree.

\medskip\noindent\textbf{When the share stops depending on position.}
Suppose \(N\) marks occupy a fraction \(s=N/R\) of the ranks.
Every gap uses at least one step. Once the longest \(pN\) gaps
include every gap longer than one step, they cover all \(R-N\)
extra steps. Their share is then \(1-s+sp\). Below that point
some extra length is missed.

For example, list all permutations of twelve letters. When four
letters remain, keep just one of the four choices after each
prefix. Each choice leaves six consecutive permutations. At most
one gap per six marks is longer than one step, so a fifth of the
gaps suffices. Here \(s=1/4\) and the share is exactly
\(3/4+(1/5)/4=4/5\).

\medskip\noindent\textbf{What changes with two restrictions?}
Consider five binary digits. Fix the first at zero. Let the third
either invert or copy the second. Both rules leave eight marks
among 32 ranks. Count the longest gap and \(60\%\) of the next.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\hline
Third digit & Marked ranks & Top length & Share\\ \hline
Invert & \(4\text{--}11\) & \(25+0.6(1)\) & \(80\%\)\\
Copy & \(0\text{--}3,\ 12\text{--}15\) & \(17+0.6(9)\) & \(70\%\)\\ \hline
\end{tabular}
\end{center}
Even the direction of the earlier-level comparison can reverse
with a second rule. Appendix CG.3 gives an eight-rank example.

\clearpage
\pdfbookmark[0]{71. A board on which L cannot come last}{v44-71}
\section*{71. A board on which L cannot come last}\label{v44:r71}
Does reading a tiling in order of first appearance always produce
something close to Pareto 80/20? A board with two rows and four
columns gives a small test. Use a straight tromino I, a bent
tromino L and a domino D. Read each row from left to right.
Each colour below represents one piece. The word under each board
records the first appearance of each letter.
\begin{center}
\begin{tikzpicture}[x=.48cm,y=.48cm]
\definecolor{tileI}{HTML}{B4DDD5}
\definecolor{tileL}{HTML}{F2D0A5}
\definecolor{tileD}{HTML}{C6DAEF}
\foreach \xx/\word/\cells in {
 0/ILD/{I,I,I,L,D,D,L,L},
 6/DLI/{D,D,L,L,I,I,I,L},
 12/LDI/{L,L,D,D,L,I,I,I},
 18/LID/{L,I,I,I,L,L,D,D}}{
 \foreach \letter [count=\k from 0] in \cells {
  \pgfmathtruncatemacro{\cx}{\xx+mod(\k,4)}
  \pgfmathtruncatemacro{\cy}{1-int(\k/4)}
  \filldraw[draw=white,fill=tile\letter] (\cx,\cy) rectangle ++(1,1);
  \node[font=\small\ttfamily] at (\cx+.5,\cy+.5) {\letter};
 }
 \node[font=\small\bfseries] at (\xx+2,-.55) {\word};
}
\end{tikzpicture}
\end{center}
\noindent\textbf{Why only four words?}
If I comes first, it covers the first three cells in the top row.
Putting D second forces it down the last column, leaving three
cells in a straight line. L cannot fill them. If D comes first
and lies horizontally, there is too little room for I to come
second in the top row. A vertical D followed by I again leaves
three cells in a line. This rules out both IDL and DIL.

\medskip\noindent\textbf{One fifth of four gaps.}
In the alphabet D, I, L the six ranks in order are
\[
 \underbrace{\mathtt{DIL}}_{\rm absent},\
 \mathtt{DLI},\
 \underbrace{\mathtt{IDL}}_{\rm absent},\
 \mathtt{ILD},\ \mathtt{LDI},\ \mathtt{LID}.
\]
The marked ranks are \(1,3,4,5\). The gaps are \(2,1,1,2\),
including two steps back to rank 1. Every alphabet gives the same
four lengths. A fifth of four is \(0.8\), so the share is
\(0.8\cdot2/6=4/15\), about \(26.67\%\). The balance point is
\(3/7\) of the gaps covering \(4/7\) of the circle.

\medskip\noindent\textbf{From the board to permutations.}
In a list of all permutations, forbid one letter at one position.
Moving that ban later cannot increase coverage at any quota.
Unlike the rule in \hyperref[v44:r70]{Section 70}, the ban leaves
some prefixes unrestricted because they already contain the letter.
With two forbidden letters the share can rise from \(32.5\%\) to
\(36.67\%\). Appendix CH proves the comparison and its limit.

\clearpage
\pdfbookmark[0]{72. Why V cannot be second through fifth}{v44-72}
\section*{72. Why V cannot be second through fifth}\label{v44:r72}
On the \(3\times20\) board, the shape of one pentomino rules out
four positions in every first-visit word. We can prove this
without using the list of words. Number the columns from 0 to 19.

\medskip\noindent\textbf{A wall across three rows.}
The V fills one column and extends two cells sideways along the
top or bottom. Reflect the board for the placement test so the
extension points right along the top. A V in column \(c\) leaves
\(3c\) cells to its left. Each remaining piece stays on one side
and covers five cells. Thus the only interior candidates are
\(c=5,10,15\).
\begin{center}
\begin{tikzpicture}[x=.52cm,y=.52cm]
\definecolor{barV}{HTML}{086963}
\fill[blue!10] (0,0) rectangle (5,3);
\fill[orange!14] (5,0) rectangle (20,3);
\fill[barV] (5,0) rectangle (6,3);
\fill[barV] (6,2) rectangle (8,3);
\draw[step=.52cm,white,thin] (0,0) grid (20,3);
\foreach \x/\y in {5/0,5/1,5/2,6/2,7/2}{
 \node[white,font=\small\bfseries] at (\x+.5,\y+.5) {V};}
\node[font=\small\bfseries] at (2.5,1.5) {15};
\node[font=\small\bfseries] at (13,1.5) {40};
\foreach \x in {0,5,10,15,19}{\node[font=\scriptsize] at (\x+.5,3.4) {\x};}
\end{tikzpicture}\\[-1pt]
{\small A candidate at column 5 leaves 15 cells on the left and 40 on the right.}
\end{center}
\noindent\textbf{Why area alone is insufficient.}
At column 5, four different sets of three pieces tile the left
rectangle. In every case the eight pieces left over fail to tile
the right side. The same test rules out columns 10 and 15.
A second search generated the shapes independently and tried to
cover all 55 free cells at once. It also found zero completions
at each interior column. Appendix CI gives both checks.

\medskip\noindent\textbf{Read the original board.}
A V on the left covers the first cell. A V on the right first
appears at column 17 or 19. Only I can cover five cells of a row.
Four cells must be consecutive because a single cell outside the
row cannot connect two separate runs. Attaching that cell at an
end gives L and attaching it inside gives Y. Four distinct pieces
can therefore cover at most \(5+4+4+3=16\) cells in the row.
At least five letters precede a right-hand V.
\[
 \boxed{\text{On }3\times20,\quad\operatorname{pos}(V)=1
 \quad\text{or}\quad\operatorname{pos}(V)\ge 6.}
\]
\noindent\textbf{Does a change of shape have a fixed effect?}
In a separate four-piece check, both \(2\times6\) and \(3\times4\)
give eight words, four shared. With alphabet DIOL the longer board
has greater coverage of the longest fifth. With DILO the comparison
reverses. Appendix CI.3 gives both lists.

\clearpage
\pdfbookmark[0]{73. Eight tilings in two alphabets}{v44-73}
\section*{73. Eight tilings in two alphabets}\label{v44:r73}
An interior wall is possible on the \(4\times15\) board. Fix L
in column 5, counting from zero, with its fifth cell one step
right in the top row. This leaves room for four pieces on the
left and seven on the right.
\begin{center}
\begin{tikzpicture}[x=.55cm,y=.55cm]
\definecolor{wallL}{HTML}{096963}
\definecolor{leftA}{HTML}{DCEBF6}
\definecolor{rightB}{HTML}{F7E6CE}
\foreach \row [count=\y from 0] in {
 {N,N,V,V,V,L,L,F,F,X,I,I,I,I,I},
 {T,N,N,N,V,L,F,F,X,X,X,W,Z,Z,P},
 {T,T,T,Y,V,L,U,F,U,X,W,W,Z,P,P},
 {T,Y,Y,Y,Y,L,U,U,U,W,W,Z,Z,P,P}}{
 \foreach \piece [count=\x from 0] in \row {
  \ifnum\x<5 \def\shadecell{leftA}\else\def\shadecell{rightB}\fi
  \def\inkcell{black}
  \if L\piece \def\shadecell{wallL}\def\inkcell{white}\fi
  \filldraw[fill=\shadecell,draw=white] (\x,-\y) rectangle ++(1,-1);
  \node[font=\small\bfseries,text=\inkcell] at (\x+.5,-\y-.5) {\piece};
 }}
\end{tikzpicture}\\[-2pt]
{\small Read each row from the left. The first visits spell \texttt{NVLFXITWZPYU}.}
\end{center}
\noindent\textbf{What the board forces.}
Only one division of the eleven remaining pieces works. N, T, V
and Y tile the left side in four ways. The other seven pieces
tile the right side in two ways. The left side determines the
first two letters, either NV, VN, TY or YT. The next letter
is always L. The right side then contributes FX or XF.
Each of the eight tilings therefore gives a different word.

\medskip\noindent\textbf{A prediction from two letters.}
Each possible first letter has a sector of \(11!\) consecutive
ranks. Put the four occupied sectors a quarter of a turn apart.
Even the largest gap is shorter than four sectors. Put those
same sectors next to one another and a single gap crosses all
eight empty sectors. The second letters locate the marks more
precisely inside each occupied sector.

\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\hline
Alphabet & Bound from prefixes & Longest fifth, rounded\\ \hline
\texttt{NFIVLPTUWYXZ} & \(<8/15\) & \(45.2318474510\%\)\\
\texttt{NVTYFILPUWXZ} & \(>43/55\) & \(79.3333233125\%\)\\ \hline
\end{tabular}
\end{center}
The two orders were fixed before ranking. With eight marks we
take the largest gap and \(60\%\) of the next. The difference is
\(34.1014758615\) percentage points. Appendix CJ gives the boards,
the prefix bounds and the individual ranks. Neither order was
optimized.
\clearpage
\pdfbookmark[0]{74. Reading the same board in different directions}{v44-74}
\section*{74. Reading the same board in different directions}\label{v44:r74}

A row can be read from either end. Keep the rows in top-to-bottom
order and record a piece only on its first visit. What changes if we
turn around at the end of a row?

\medskip\noindent\textbf{Reverse a group of letters.}
Group the letters by the row in which they first appear. Two pieces
making their first appearance together have disjoint left-to-right
spans on that row. Alternation would force their paths to cross.
Nesting would force a U around a single trapped cell, too small for
the inner piece. Thus changing direction reverses exactly the group
of new letters. In the first example of \hyperref[v44:r73]{Section 73},
the groups are
\[
 \mathtt{NVLFXI}\mid\mathtt{TWZP}\mid\mathtt{YU}\mid\varnothing.
\]
A snake scan changes only the second group, to \(\mathtt{PZWT}\).
All eight words change, but the first six letters of each survive.
For the two alphabets in Section 73 the changes in coverage are
less than \(0.00005\) percentage points.

\medskip\noindent\textbf{Why include the mirror images?}
Reverse just the top row instead. All eight words now start with I.
They lie in one twelfth of the circle, so a single gap covers more
than eleven twelfths. This family fixes L on one side of the board.
Add each mirror image and the result changes sharply.
Reflecting left to right and switching every row direction cancel
each other. On this enlarged family, reversing the top alone gives
the same set of words as reversing every row below it. The latter
keeps all six initial letters. Each reading has sixteen distinct words.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\hline
Alphabet on the 16 grids & Ordinary & Top row reversed\\ \hline
\texttt{NFIVLPTUWYXZ} & \(79.63636034\%\)&\(79.63636693\%\)\\
\texttt{NVTYFILPUWXZ} & \(81.42836057\%\)&\(81.42833594\%\)\\ \hline
\end{tabular}
\end{center}

\noindent\textbf{The part that always survives.}
On each complete board family we can therefore take the top row
to run left to right. Even the two longest pieces in a row cover
at most nine cells. Every board is at least ten cells wide. So the
first three letters always come from the top. For 928 of the 1,320
possible three-letter beginnings, a fourth piece must also appear
there whenever the beginning occurs. This fixes which four-letter
prefixes occur under those parents. Counts of distinct suffixes can
still change. See Evidence CK and CK.1 for the geometric test.

\clearpage
\pdfbookmark[0]{75. A common guarantee and a four-reading test}{v44-75}
\section*{75. A common guarantee and a four-reading test}\label{v44:r75}

\noindent\textbf{All alphabets, separate directions for each board.}
A P4 block consists of all words with the same first four letters.
Under ordinary reading, \(4{,}798\) of \(11{,}880\) such blocks are
occupied. Keep the four-letter detail for the 928 parents from
\hyperref[v44:r74]{Section 74}. For each of the other 392 parents,
allow all nine children whenever any one is occupied. This costs
at most eight extra blocks per parent. We obtain a common empty share
\[
 M=\frac{11{,}880-4{,}798-8\cdot392}{11{,}880}
 =\frac{3{,}946}{11{,}880}\simeq33.2155\%.
\]
Within each parent we kept all its empty runs or discarded them
all. The \hyperref[v44:r64]{earlier bound of 2,740 runs} still applies.
Thus at most 2,740 gaps suffice to cover these empty blocks.
The longest 2,740 have at least that total length.

The \href{https://puzzler.sourceforge.net/docs/pentominoes.html}{public grids collected by David Goodger}
give at least 14,140 distinct words for each of 1,024 choices of row
directions after symmetry reduction. Fix one choice per board size
for every tiling of that size. The longest fifth then takes at least
2,828 gaps. Even if the remaining length were shared evenly, the
extra 88 gaps raise the guarantee to
\[
 C(1/5)\ \ge\ M+(1-M)\frac{88}{14{,}140-2{,}740}
 =\frac{1{,}427{,}581}{4{,}232{,}250}\simeq33.7310\%.
\]

\noindent\textbf{One alphabet, four readings.}
At the published minimizing order \texttt{NUTXIPZWYVLF}, use the
first fifth of the gaps sorted from longest to shortest, including
the fractional last gap. The mask convention is given in Evidence CK.3.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\hline
Reading & Distinct words & Coverage\\ \hline
Ordinary &14,153&\(80.4431740520\%\)\\
Snake &14,165&\(80.6094411793\%\)\\
Common \texttt{001110} &14,142&\(80.4323156332\%\)\\
Separate \((0,4,2,28)\)&14,140&\(80.2867387082\%\)\\ \hline
\end{tabular}
\end{center}
At the same quota of 2,828, the last reading still loses more than
\(0.10055\) percentage points against ordinary reading.
\clearpage
\pdfbookmark[0]{76. What can blank sectors explain?}{v44-r76}
\section*{76. What can blank sectors explain?}\label{v44:r76}\label{book:76}
The minimum coverage proved across all alphabets for the four
rectangles remains \(80.4431740520\%\). Which geometric facts could
force a value as high as \(80\%\)? One way to test a proposed
explanation is to keep just its restrictions and try to spread the
points out.

\medskip\noindent\textbf{Close the holes, then reopen them.}
Fix an alphabet. Delete the \(F\) forbidden ranks from the circle
of length \(R=12!\). Space \(n=14\,153\) marks as evenly as the
remaining integer positions allow. Restoring the holes adds at
most \(F\) to the sum of any selected gaps. In this construction
the longest fifth therefore covers at most
\(0.2+0.8F/R+n/R\) of the circle. Exclusions alone would have to
remove roughly three quarters of all ranks even to have a chance
of forcing \(80\%\). Concentration also depends on where the holes
lie. The construction can use different words for different alphabets.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\hline
Restrictions retained & Forbidden share & Smallest coverage\\ \hline
X cannot come first & \(1/12\) & \(26.6619\%\) (rounded)\\
Also exclude NX, FX, WX, ZX & \(15/132\) & \(29.066\%\) to \(29.09117\%\)\\
Minimal early exclusions through P3 & \(208/1320\) & \(\le32.60639\%\)\\
Early P4 mask with 48 sector counts & & \(<37.44\%\)\\ \hline
\end{tabular}
\end{center}
These are different information sets. The last row uses a geometric
forecast of 573 to 582 words across the sectors in Section 10.8 of
the Evidence Companion. At most 624 moves suffice for the count
constraints. The constructed words need not tile any rectangle.

\medskip\noindent\textbf{Why geometry matters.}
X cannot reach a corner. After N, F, W or Z starts at the upper
left, the square needed by the left arm of a following X is already
occupied. Each exclusion is genuine. Yet even together these five
facts leave room for widely separated ranks. See Evidence CM and
CM.1 for the constructions and the difference between mandatory
marks and local counts.

\begin{center}
\begin{tikzpicture}[x=0.47cm,y=0.58cm]
\foreach \y/\n in {2/15,0/20}{
 \draw[line width=3pt,teal!50] (0,\y)--(15,\y);
 \foreach \x in {0,3,6,9,12} \fill[black!85] (\x,\y) circle(2.3pt);
 \fill[black!85] (\n,\y) circle(2.3pt);
}
\draw[line width=3pt,orange!85!black] (15,0)--(19.85,0);
\draw[<->] (12,1.5)--(15,1.5) node[midway,below]{\small 3};
\draw[<->] (12,-.5)--(20,-.5) node[midway,below]{\small 8};
\node[anchor=west] at (0,2.55){\small Five marks on 15 permitted ranks};
\node[anchor=west] at (0,.55){\small Restore five excluded ranks};
\end{tikzpicture}

\small Each line is one turn. The two endpoints are the same mark.
\end{center}
\smallskip\noindent\hyperref[v44:r77]{Next: what would suffice for the longest fifth?}
\clearpage
\pdfbookmark[0]{77. From local restrictions to a sufficient target}{v44-r77}
\section*{77. From local restrictions to a sufficient target}\label{v44:r77}
\noindent\textbf{A local saving can disappear.}
In the \(4\times15\) example of \hyperref[v44:r73]{Section 73},
freeze the first N, V and L in the positions of the first left grid.
Eight free squares on the right precede the first free square on
the left. At least two right pieces must appear first. This reduces
36 possible interleavings to at most 21 per pair of internal orders.
It excludes 151,200 ranks, or 205,920 using the top-row capacities,
within that family. On \(5\times12\) the same three pieces leave a
passage below L. The argument cannot exclude these ranks for NVL
in general.

\medskip\noindent\textbf{A check on one connected remainder.}
On the \(6\times10\) board of Evidence AR.1, ask which two pieces
can appear next, in either order. For each possible last debut
of that pair, restrict the placements on both sides of the time
limit. Checking cells and disjoint pairs already rules out eight of
ten sets. Across 143 tests the additional Hall check rules out none.
The observation concerns just these 25 free cells.

\medskip\noindent\textbf{What would suffice.}
For each alphabet, join adjacent certified empty P6 blocks, including
the circular seam. Let \(E(q)\) count the blocks in the longest \(q\)
runs with fractional last weight. Each block holds 720 ranks.
For \(n\ge14\,147\), set \(q=2829.4\). Filling every permitted rank
and then deleting the surplus gives
\[
 T_{n/5}\ge720E(q)+q.
\]
Thus it suffices to exhibit, for each alphabet, at most 2,829 disjoint
empty intervals totalling at least \textbf{532,221 whole P6 blocks}.
Evidence CM.3 gives the fractional test and explains why splitting a
long interval can cost much more than shortening it at an end.

\begin{center}
\begin{tikzpicture}[x=.49cm,y=.58cm]
\foreach \x in {0,...,12}{
 \fill[teal!40] (\x,2) rectangle ++(.94,.65);
 \ifnum\x=6 \fill[black!70] (\x,0) rectangle ++(.94,.65);
 \else \fill[teal!40] (\x,0) rectangle ++(.94,.65);\fi
}
\node[anchor=west] at (13.3,2.32){\small one run of 13};
\node[anchor=west] at (13.3,.32){\small two runs of 6};
\end{tikzpicture}

\small If only one run fits the budget, losing the middle slot costs seven.
\end{center}
\medskip
\clearpage
\pdfbookmark[0]{78. Which empty runs matter?}{v44-r78}
\section*{78. Which empty runs matter?}\label{v44:r78}
To reach 80\%, how much of the six-letter picture must geometry
explain? Keep the occupied five-letter prefixes (P5) in circle order.
Each contains seven six-letter blocks (P6), each worth 720 ranks.
Between two consecutive occupied parents, count the empty parents
\(m\), the unused slots at the right of the first parent and those
at the left of the second. Include the wrap from last to first.

\begin{center}
\begin{tikzpicture}[x=.41cm,y=.60cm]
\foreach \x in {0,...,27}{\fill[teal!25] (\x,0) rectangle ++(.93,.82);}
\foreach \x in {1,4,22,25}{\fill[black!78] (\x,0) rectangle ++(.93,.82);}
\foreach \x in {5,6,21}{\fill[orange!75] (\x,0) rectangle ++(.93,.82);}
\foreach \x in {7,14,21}{\draw[black!65] (\x-.04,-.15)--++(0,1.12);}
\draw[teal!75!black,thick] (5,1.1)--(5,1.36)--(21.93,1.36)--(21.93,1.1);
\node at (13.5,1.93){\small 2 + 14 + 1 = 17 empty slots};
\node at (3.5,-.6){\small occupied};
\node at (14,-.6){\small two empty P5 blocks};
\node at (24.5,-.6){\small occupied};
\end{tikzpicture}

\small Dark slots contain codes. The orange ends extend the same run.
\end{center}

\noindent\textbf{Discard every join with \(m=0\), and every gap inside
a parent.} The retained runs still certify \(80.0191197691\%\) for
every alphabet, given the verified prefix supports and at least
14,147 codes. The proof compares the quota with runs longer than
twelve slots. All discarded runs are shorter or equal. Even if too
few long runs remain, their combined excess above twelve suffices
(Evidence CN). This preserves the earlier guarantee without claiming
that every score stays identical.

\medskip\noindent\textbf{Why position matters.}
In \texttt{746b03a92518}, extensions of the previously selected gaps
account for about 98\% of the earlier P5-to-P6 gain at one fifth.
Selecting the longest gaps again accounts for the rest. The selection
must be allowed to change. In \hyperref[v44:r68]{Section 68},
reversing slots inside parents preserves every occupied-child count
but takes the projected score below 80\%. Even repairing that example
to respect the 3,390 early bans of Evidence Q.2 leaves a shortfall
of at least 1,860 slots in the new sufficient test.

\medskip\noindent\textbf{The remaining task.}
Derive enough empty ends from the board shapes for every alphabet.
Knowing the occupied P6 addresses already supplies those ends.
A cover by whole prefix blocks alone fails the two budgets in
\hyperref[v44:r77]{Section 77}, even with one virtual child per
occupied parent (Evidence CN.1).

\clearpage
\pdfbookmark[0]{79. What the top row can tell us}{v44-r79}
\section*{79. What the top row can tell us}\label{v44:r79}
If exactly six pieces touch the top row, a horizontal reflection
reverses their six first appearances. In the sixteen grids of
\hyperref[v44:r74]{Section 74}, for example, \texttt{NVLFXI}
pairs with \texttt{IXFLVN}. The five-letter starts alone force both
sixth letters in that family. The last six slots in each parent
are empty in \texttt{NFIVLPTUWYXZ}.

\medskip\noindent\textbf{A restriction on the row count.}
For the complete four-board list, 3,932 of 8,850 occupied parents
have no possible reflected partner of this form. No tiling beginning
with one of them can have exactly six top-row pieces. Other counts
remain possible. On the narrow \(3\times20\) board at least eight
pieces must reach the top. Six pieces span the full height but
together cover at most thirteen top cells. A seventh adds at most five.

\medskip\noindent\textbf{How far would the mirror rule get?}
Give it every parent with a partner, and leave the rest unrestricted.
In \texttt{746b03a92518} and at quota \(2\,829.4\), this optimistic
calculation reaches only \(78.8011\%\) after accounting for the final
step to each occupied rank. This is a test of the rule's reach.
The full tiling family need not obey the six-debut assumption.

\begin{center}
\begin{tabular}{@{}lr@{}}
\hline
Information used in the empty-run test & P6 units\\ \hline
Whole empty P5 blocks, fixed alphabet & \(516\,584.6\)\\
With optimistic mirror restrictions, same alphabet & \(524\,244.0\)\\
Sufficient target for 80\% & \(532\,220.2\)\\
Verified support, all alphabets, lower bound & \(532\,351.2\)\\ \hline
\end{tabular}
\end{center}

\noindent\textbf{A local check.}
On \(6\times10\), after a horizontal I opens the word, X cannot
be sixth if the first five all appear in the top row. The partial
grid in Evidence CN.4 shows exactly why the condition matters.
It passes the area test with X sixth and four top-row pieces.
No completion was tested.

\clearpage
\pdfbookmark[0]{80. Which gaps are already selected?}{v44-r80}
\section*{80. Which gaps are already selected?}\label{v44:r80}
A long empty interval has a middle and two ends. Its middle can
settle whether we count the interval. We still need the ends to
know how much of the circle it covers.

\medskip\noindent\textbf{Start with five letters.}
Between successive occupied five-letter prefixes (P5), let \(m\)
count the whole empty P5 blocks. Keep \(m>0\), including the wrap
around the circle. Each P5 has seven six-letter slots (P6).
The empty length in slots is between \(7m\) and \(7m+12\), since
each occupied neighbour can contribute at most six empty slots.
One slot spans \(6!=720\) ranks.

\medskip\noindent\textbf{Two orders, the same cutoff.}
Use the conservative quota \(14\,147/5=2\,829.4\) of
\hyperref[v44:r78]{Section 78}. For both orders below, the
2,830th largest \(m\) is seven. Even the shortest run with \(m=9\)
beats the longest with \(m=7\), since \(63>61\).
Likewise \(m=5\) cannot catch \(m=7\), since \(47<49\).
Only three groups require a new comparison.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\hline
Alphabet & Always in & Compare & Always out\\
 & \(m\ge9\) & \(6\le m\le8\) & \(m\le5\)\\ \hline
\texttt{746b03a92518} & 2,398 & 860 & 3,882\\
\texttt{0123456789ab} & 2,270 & 928 & 3,619\\ \hline
\end{tabular}
\end{center}

\noindent\textbf{Which side matters?}
For the first order, suppose we give the 431.4 remaining places
every possible extra slot. Even then the 2,398 certain runs need at
least 10,459 extra slots to reach the sufficient target in Evidence CN.
Of these, at most 5,280 can come from parents touching two certain
runs. The other 5,179 must come from 3,036 parents touching just one.
At least 864 must contribute on the side facing that run.
This is a requirement for this certificate. It is not a necessary
condition for the actual score to exceed 80\%.

\medskip\noindent
Knowing only the total number of occupied P6 slots allows zero
extension on the certain runs. Even a favourable use of the N/V
pair alone supplies at most 4,912 of the 5,179 required slots.
Evidence CO--CO.2 gives the accounting and its scope.

\clearpage
\pdfbookmark[0]{81. What survives a change of board?}{v44-r81}
\section*{81. What survives a change of board?}\label{v44:r81}
A code belongs to the union as soon as one board produces it.
A local impossibility therefore needs a separate argument on every
remaining board before we can add a single empty slot to the circle.

\medskip\noindent\textbf{Three rows.}
On \(3\times20\), the eleven pieces other than I require at least
seventeen middle-row cells. A horizontal I in that row would need
five more. Thus I is on top or appears last.
If I, L, N and Y all start on top, none reaches the bottom.
The other eight pieces can fill at most nineteen bottom cells.

Since the first eight pieces start on top, this excludes 20,160
six-letter prefixes on this board. Yet 157 occupied five-letter
prefixes in the union already contain all four letters. One is
\texttt{ILYNW}. These require at least 157 different six-letter
starts on other boards, even without naming a single sixth letter.

\medskip\noindent\textbf{Four rows, two different corners.}
Read the top row from the left. If V starts with its vertical leg on
the right, four cells below the arm form a pocket. On \(4\times15\)
the first new piece below the top must be P. On \(5\times12\)
there is room for a longer turn, leaving P, L and Z as candidates.

The word \texttt{VX} forces the opposite leg. X closes off a
different pocket, with three cells. On \(3\times20\) it has no exit.
On \(4\times15\) only F can fill it, at position six or later.
Of the 98 occupied five-letter starts beginning with \texttt{VX},
17 already contain F, including \texttt{VXIYF}. Each of those 17
therefore needs at least one of the two taller boards. The argument
does not assign any particular code to either board.

\medskip\noindent\textbf{What is still missing.}
Evidence CO.3--CO.5 separates these shape arguments from the
row-profile check. For the \hyperref[v44:r80]{one-sided ends},
we need exclusions common to every possible realization of a parent,
on the required side in the chosen alphabet. The published minimum
\(80.4431740520\%\) and balance \(19.795326\%/80.204674\%\)
remain unchanged.

\clearpage
\pdfbookmark[0]{82. Which visit defines a code?}{book-r82}
\section*{82. Which visit defines a code?}\label{book:82}
A piece has five cells. Which of those five visits should determine
its place in the word? Keep the eight physical tilings of the
\(3\times20\) board and compare three rules. Give each tiling one
mark, retaining coincident marks with zero gaps. Each rule then
has the same quota, \(8/5=1.6\) gaps.

\medskip\noindent\textbf{Change the direction of the middle row.}
First read all rows from the left. Now read the middle row from the
right, keeping the order of the rows and recording each piece at its
first visit. At least eight pieces debut on top (Section 79).
So each mark stays inside its original block of \(4!=24\) ranks,
for every alphabet. The longest fifth changes by less than
\(0.00001537\) percentage points. This also bounds the change in the
minimum over alphabets.

\medskip\noindent\textbf{Change the visit.}
Read the top row, then the bottom row, then the middle row,
each from the left. Record each piece at its \emph{last} visit.
I lies on an outside row (Section 81). Each other piece touches the
middle. I is therefore first in every word. All marks fit inside a
single block of \(11!\) ranks. Even one gap must cover more than
eleven twelfths of the circle. In the ordinary reading a single
alphabet already gives \(82.0441444454\%\) on this board.
The two minima thus differ by more than 9.62 percentage points.

\begin{center}
\begin{tabular}{@{}lll@{}}
\hline
Rule & What is fixed & Implication at \(q=1.6\)\\ \hline
Ordinary & Eight physical marks & Reference\\
Alternating & First eight letters & Change below \(0.00001537\) pp\\
Last visit & First letter I & Share above \(91\tfrac23\%\)\\ \hline
\end{tabular}
\end{center}
These comparisons concern the words assigned to one fixed family
of tilings. Removing duplicate words could change the quota.
Evidence CQ gives the bound and the adjustment for a different
number of distinct words. The four-board theorem uses ordinary
first visits and distinct codes.

\clearpage
\pdfbookmark[0]{83. Same tiles, different gaps}{book-r83}
\section*{83. Same tiles, different gaps}
Place four straight bars A, B, C, D of lengths 3, 6, 4, 5 on a
\(2\times9\) board. They must lie horizontally. A must share its
row with B, and C with D. Choose the upper pair and the left bar
of each row. The eight choices give eight different words in each
of two readings.
\begin{center}
\begin{tikzpicture}[x=.71cm,y=.67cm]
\foreach \x/\y/\len/\col/\letter in {0/1/3/teal/A,3/1/6/blue/B,0/0/4/orange/C,4/0/5/violet/D}{
 \fill[\col!17] (\x,\y) rectangle ++(\len,1);
 \draw[\col!65!black,thick] (\x,\y) rectangle ++(\len,1);
 \node at (\x+\len/2,\y+.5) {\textbf{\letter}};}
\node[anchor=west] at (9.65,1.5) {Rows: \texttt{ABCD}};
\node[anchor=west] at (9.65,.5) {Columns: \texttt{ACBD}};
\end{tikzpicture}
\end{center}
Read by rows from the left, or by columns from the top, moving
right. With row reading each first letter fixes the second. Its
two words occupy consecutive ranks. With column reading the first
two letters start different rows. The shorter of the two first bars
ends earlier, so its partner appears third. This separates the two
marks in each first-letter block.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
Share of the longest fifth & Rows & Columns\\ \hline
Alphabet ABCD & \(1/2\) & \(1/3\)\\
Minimum over 24 alphabets & \(7/15\) & \(4/15\)\\
Maximum over 24 alphabets & \(1/2\) & \(5/12\)\\ \hline
\end{tabular}
\end{center}
Even the smallest row score exceeds the largest column score.
The minima differ by 20 percentage points. The same proof works
for lengths \(3\le a<c<d<b\) with \(a+b=c+d\).
Evidence CR gives all six symmetry classes.

\medskip\noindent\textbf{When does packing help?}
Packing each block against one of its original ends transfers
internal empty space to an adjacent gap. This increases or preserves
every upper sum. Moving both ends can undo the comparison.
Evidence CS proves two sufficient tests and prices this second
movement. Neither test is assumed for the real five-letter blocks.

\medskip
\pdfbookmark[0]{Conclusion}{outline-conclusion}
\noindent\textbf{Conclusion.}
The verified P6 cover in \hyperref[release:r-lower]{Section 20} gives
\(80.0191197691\%\) with the lower count. The open question is how to
certify enough long intervals using early geometry alone. The ordinary
minimum and the question about other reading directions in
\hyperref[v44:r75]{Section 75} remain unchanged.
\end{document}